\documentclass[10pt,letterpaper]{article}

\makeatletter
\RequirePackage[OT1]{fontenc}

\RequirePackage[letterpaper,left=1.18in,right=1.18in,top=1.10in,bottom=1.10in,
            headheight=21pt,headsep=17pt,footskip=30pt]{geometry}
\RequirePackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,enumitem,xcolor,fancyhdr}
\RequirePackage[unicode]{hyperref}
\definecolor{ink}{HTML}{142F46}
\definecolor{teal}{HTML}{00675F}
\definecolor{slate}{HTML}{465E72}
\definecolor{pale}{HTML}{C3D6D9}
\hypersetup{pdfauthor={Lucas Huff},colorlinks=true,
 linkcolor=teal,citecolor=teal,urlcolor=teal,
 bookmarksnumbered=true,bookmarksopen=false}
\newcommand{\preprintinfo}[3]{%
 \hypersetup{pdftitle={#1},pdfsubject={#3}}%
 \def\shortpapertitle{#2}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{pale}\leaders\hrule height .5pt\hfill}}
\fancypagestyle{opening}{\fancyhead{}\renewcommand{\headrule}{}}
\setlist{topsep=2pt,itemsep=1.6pt,parsep=0pt,leftmargin=1.75em}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand\section{\@startsection {section}{1}{\z@}
  {-3.0ex \@plus -.8ex \@minus -.2ex}{1.0ex \@plus.2ex}
  {\normalfont\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}
  {-2.1ex \@plus -.5ex \@minus -.2ex}{.7ex \@plus.1ex}
  {\normalfont\large\bfseries\color{teal}}}
\makeatother
\newtheoremstyle{main}{6pt}{6pt}{\itshape}{}{\bfseries\color{teal}}{.}{.55em}{}
\theoremstyle{main}
\newtheoremstyle{upright}{6pt}{6pt}{\normalfont}{}{\bfseries\color{teal}}{.}{.55em}{}
\newcommand{\preprinttitle}[1]{%
  \thispagestyle{opening}
  {\raggedright\color{ink}\bfseries\fontsize{17.28}{20}\selectfont #1\par}
  \vspace{7pt}
  {\large Lucas Huff\par}
  {\small\sffamily\color{slate}January 1, 2027\par}
  \vspace{11pt}}
\renewenvironment{abstract}{%
  \leftskip=1.2em\rightskip=1.2em
  \noindent\textbf{\color{teal}Abstract.}\enspace\ignorespaces
}{%
  \par\leftskip=0pt\rightskip=0pt
  \vspace{9pt}
  {\color{pale}\hrule height .7pt}}
\newcommand{\preprintrefs}{%
  \linespread{1.0}\small\raggedright
  \setlength{\itemsep}{1pt}
  \setlength{\parsep}{0pt}
  \interlinepenalty=10000}

\makeatother
\setlist[itemize,1]{label=\(\bullet\)}
\renewcommand{\S}{\ensuremath{\mathsection}}
\preprintinfo{Universal Fault-Tolerant Quantum Computation at Optimal Depth}
  {Universal Fault-Tolerant Quantum Computation at Optimal Depth}
  {Quantum depth on fixed bounded-degree graphs under coherent adversarial faults}
\newtheorem*{installed}{Theorem A}
\newtheorem*{joint}{Theorem A.1}
\newtheorem*{firstlayer}{Theorem B}
\newtheorem*{online}{Theorem C}
\newtheorem*{lists}{Theorem D}
\newtheorem*{terminal}{Theorem E}
\newtheorem*{accuracy}{Theorem F}
\newtheorem*{entropy}{Theorem G}
\newtheorem*{lookupthm}{Lookup theorem}
\newtheorem*{hardware}{Theorem G \textup{(physical form)}}
\newtheorem*{starbound}{Corollary F\(^{\star}\)}
\newtheorem*{instruments}{Corollary H}
\newcommand{\decl}[1]{{\small\ttfamily #1}}
\newcommand{\secl}[1]{\hyperref[sec:#1]{\S\ref*{sec:#1}}}
\newcommand{\tref}[2]{\hyperref[#1]{#2}}
\newcommand{\proofend}{\unskip\nobreak\hfill\(\square\)}

\begin{document}
\preprinttitle{Universal Fault-Tolerant Quantum Computation\\[1pt]at Optimal Depth}
\begin{abstract}
We determine the optimal worst-case quantum depth of online universal
fault-tolerant computation on a fixed graph of bounded degree. For \(L\)
logical qubits and \(\Theta(Lr)\) physical qubits, the depth of \(d\)
adaptive \mbox{Clifford+T} layers is
\(\Theta(d\lceil(1+\lfloor\log_2 L\rfloor)/r\rceil)\).
The simulation is exact at every public prefix under coherent adversarial
faults of weight at most a constant fraction of the physical width at
each step. The graph is independent of the circuit and its depth.
We assume encoded input, fixed ideal decoding and instantaneous reliable
classical control. Even with the entire circuit given in advance, exact
simulation of its final channel requires \(\Omega(dL\log L)\) physical
qubit-layers in the worst case. At any fixed normalized Choi trace
distance \(0\le\epsilon<1\), permutations of the computational basis
alone require \(\Omega_\epsilon(\min\{dL\log L,L2^L\})\) qubit-layers
for sufficiently large \(L\). Lean proofs establish these bounds.
\end{abstract}

\section{Introduction}\label{sec:1}

A layer of disjoint controlled-NOT (CX) gates on \(L\) labelled qubits
can specify a bijection between two sets of \(\lfloor L/2\rfloor\)
wires. There are \(\lfloor L/2\rfloor!\) such bijections. On a fixed
graph of bounded degree with a finite gate library, the gates,
resets and outcomes in a physical layer on \(N\) qubits can be specified
by \(O(N)\) bits. With a fixed encoding and decoder, a nonzero
refined branch of an exact simulation determines the bijection. At linear width the resulting depth
bound is logarithmic, even in the absence of faults.

For positive integers \(L,r,d\), write \(\lambda(L)=1+\lfloor\log_2 L\rfloor\)
and \(b(L,r)=\lceil\lambda(L)/r\rceil\).
At width \(N=\Theta(Lr)\) and a sufficiently small constant fault fraction, the optimal worst-case online depth~is
\[
 \boxed{\quad D_Q=\Theta\bigl(d\,b(L,r)\bigr).\quad}
\]
An online strategy receives each logical layer after it has returned
the public outcomes of the preceding layer. The logical gates in a
layer may act on arbitrary disjoint sets of wires. In particular, at
width \(\Theta(L\log L)\) a layer of \(\lfloor L/3\rfloor\) Toffoli gates
takes constant quantum depth even if the triples are chosen from previous
measurement outcomes.

A permutation network of logarithmic depth has \(O(L\log L)\)
wire positions. If its successive rows are encoded separately using
\(O(L)\) sites per row, a constant fraction of the total width suffices
to corrupt any specified row for large \(L\). In the construction of Theorem A,
a single code protects the labels of an entire segment of a route. Its
two independent size parameters specify the number of addresses and
the length of the segment. A sparse system of linear equations imposes
all the transitions in a segment simultaneously.

Each CX matching is an involution. Applying each matching twice in
succession gives the identity channel, although the intermediate maps determine
the entire list. On fixed control and target registers, preceding each
matching by \(H\) and then \(T\) on the targets makes the list recoverable
from the final channel alone. Thus \(q\) successive matchings yield
\((\lfloor L/2\rfloor!)^q\) distinct channels at depth \(3q\).

At fixed positive error the number of distinguishable channels at
fixed width is bounded by compactness. For \(0<\epsilon<1\), the
logarithm of the trace-distance \(\epsilon\)-covering number of the
normalized Choi states of basis permutations
realizable in \(d\) layers has order \(\min\{dL\log L,L2^L\}\). For states prepared from zero
in \(d+1\) layers the corresponding order is
\(\min\{dL\log L,2^L\}\).

\newpage
\subsection{Physical and logical operations}\label{model}
An installation consists of a graph on \(N\) qubits, labelled ports, a
real CSS input isometry with linear coset labels, a decoder on the data
qubits and an online strategy. These are fixed before the depth and
the computation are specified. All work qubits start at zero. The width
includes idle sites and ancillas. There is no metric restriction on edge
lengths. The controller maps its current classical state and the requested
layer to a finite decision tree with public outcomes and an updated
state. Its inputs exclude future requests and the adversary's memory.

A layer resets a subset of qubits to zero, applies disjoint gates and reads a
subset in the computational basis, retaining the measured qubits. The
three supports may overlap. Logical gates are \(H,S,T,\mathrm{CX},\mathrm{CCX}\).
Physical gates are \(H,T,\mathrm{CX}\), each CX on an installed edge.
Write \(R_j=\operatorname{diag}(1,e^{2\pi i/2^j})\), \(S=R_2\), \(T=R_3\).
This logical library is universal~\cite{Boykin}. Exact simulation means
equality for circuits over this library. Quantum depth is the maximum
length of a branch, including branches of probability zero. It includes
internal state preparation, resets and recovery. Classical computation,
storage and communication are reliable and have zero cost. Encoding
the input and applying the final mathematical decoder have zero cost.
All logarithms are to base two.

\paragraph{Faults.}
At the encoded input and after the gates but before the reads of each
physical layer, allow a channel with a finite Kraus representation
\[
 K_i=\sum_{\operatorname{wt}(P)\le p}P\otimes B_{iP},
 \qquad \sum_i K_i^\dagger K_i=I .
\]
The Pauli strings \(P\) act on all \(N\) sites. The supports can differ
even within one Kraus operator. The \(B_{iP}\) act on persistent finite
memory \(E\). The channel may depend on the physical history and the
current instruction. All errors may be concentrated in one region,
as in the adversarial models of~\cite{BGV,GJ}.

\paragraph{Public prefixes.}\label{cut}
For a reset set \(S_0\), unitary \(U\) and read projector \(P_w\), the
operators of the branch with report \(w\) are
\[
 P_w U (|0\rangle\langle t|_{S_0}\otimes I_{S_0^c}).
\]
The old values \(t\) are summed over as Kraus indices. Composition of
the selected branches defines the ideal map \(\mathcal I_z\) of a
public prefix \(z\). Let \(\Phi_z\) be the physical map stopped at
\(z\), counting each accepted history once and including encoding and
the initial fault. Write \(\mathcal D\) for discarding the work qubits
and decoding the data.

\begin{samepage}\begin{installed}
There is an absolute integer \(C\ge1\) such that for all integers
\(L,r\ge1\) there is an installation of maximum degree at most \(C\)
with
\[
 Lr/C\le N\le CLr,\qquad D_Q\le C(1+d)b(L,r)
\]
for every finite adaptive logical tree of depth \(d\ge0\).
For every \(p\) with \(pC\le N\), every admissible fault process
and every public prefix \(z\), including the empty prefix and outcomes
of probability zero,
\[
 \mathcal D\circ\operatorname{Tr}_E\circ\Phi_z
      =\mathcal I_z\circ\operatorname{Tr}_E .
\]
The equality holds with an arbitrary finite reference system.
\label{tha}\end{installed}\end{samepage}

The trace of the unnormalized output gives the probability of the prefix.

\newpage
\begin{joint}
Let \(\Psi_{z,f}\) retain the final memory and a finite classical label
\(f\) of the physical history in addition to the decoded output. Assume the reset baths in Theorem A are inaccessible. For each
prefix, noise process and label function there is a trace-preserving
channel \(\mathcal E_{z,f}:E\to E\otimes T_f\) such that
\[
 \Psi_{z,f}=\mathcal I_z\otimes\mathcal E_{z,f}.
\]
The identity holds with any finite reference.
\label{thaone}\end{joint}

The label \(f\) may include all ordinary reports. The channel
\(\mathcal E_{z,f}\) may depend on \(z\). The product of maps permits
correlations between the outputs for a correlated input. A measurement
of a discarded qubit could record its old value even if the outcome
were omitted from the public reports. The physical reset in Theorem A.1
has a fresh fault slot.

\paragraph{Adaptive parity measurements.}
On \(2k\) data wires choose a perfect matching using earlier reports.
Reset one ancilla per pair. Apply CX to it from the first member, then
from the second in the next layer, and read it. For pair \(i,j\) the
data operator for answer \(z\) is
\((I+(-1)^z Z_i Z_j)/2\), preserving coherence within the selected
parity subspace. On \(L=3k\) wires, \(t\) rounds take at most
\(C(1+2t)b(3k,r)\) physical layers. The data can remain encoded throughout.

\subsection{Parallel routing}\label{route}
Conjugating each Toffoli target by \(H\) reduces a disjoint layer to
the sign \((-1)^{\sum_{(i,j,k)}x_ix_jx_k}\). A coherent isometry
loads the basis labels into three registers. Two permutations bring
the second and third entries of each triple to the address of the
first. The disjointness assumption permits both partial permutations
to be extended arbitrarily on unused positions. A masked cubic sign,
the inverse permutations and the inverse isometry implement the
diagonal operator. The registers can be entangled until the inverse
isometry is applied.

Take \(s=\Theta(r)\) invertible binary steps \(A_0,\ldots,A_{s-1}\)
on the live labels, padding with identities. For input \(x\), initialize
the trajectory registers in plus states and measure the equations
\[
 y_0+x,\qquad y_1+A_0y_0,\qquad\ldots,\qquad y_s+A_{s-1}y_{s-1}.
\]
The test has the form \(Ty+Bx\), with \(T\) triangular and invertible.
Each report \(z\) leaves exactly one trajectory for each \(x\).
Translation by \(T^{-1}z\) leaves \(Rx\), where \(R=T^{-1}B\).
Copy its final label \(Px\) to fresh output. Fourier measurements of
\(x,Rx\) with results \(u,v\) introduce the sign
\((-1)^{(u+R^\top v)\cdot x}\). The output character with label
\((P^{-1})^\top(u+R^\top v)\) cancels it. The branch amplitude is
independent of \(x\), so the calculation holds on superpositions.

The inverses occur only in classical corrections. For a segment of
\(s=\Theta(r)\) steps the sparse equations, their recovery and the
corrections use a bounded number of physical layers. Partitioning a
route of length \(O(\lambda(L))\) into such segments gives the factor
\(b(L,r)\).

\subsection{Comparison with earlier bounds}\label{compare}
Gottesman~\cite{Gottesman} established constant space overhead under
stochastic noise. Yamasaki and Koashi~\cite{YK} and Nguyen and
Pattison~\cite{NP} reduced the time overhead under stochastic noise.
For adversarial noise, Breuckmann,
Golowich and Vazirani~\cite[Thm.~1.1]{BGV} obtained a budget of
\(N^{1-o(1)}\) faults at fixed qudit dimension with subpolynomial
depth overhead. The PC-15101 submission~\cite{PC} reports almost-linear
width. A budget of order \(N^{1-o(1)}\) permits a vanishing fault fraction.

Gay and Granha Jeronimo~\cite[Thm.~12.1]{GJ} obtain a fixed
bounded-degree graph and a constant fraction of adversarial faults on
qubits. For fixed \(0<\eta\le1/2\) and sufficiently large \(L\) their
width is at most \((1+\eta)L\). A unitary circuit with \(t\) Toffoli
gates has depth \(O_\eta(L+t)\) under their simulation. For adaptive
circuits the bound is the maximum of \(O_\eta(L(1+u)+t)\) over histories,
where \(u\) counts nonempty reset and measurement stages separately.

Zhang and Liu~\cite[Thm.~O.2]{ZL} simulate parallel layers on a grid
with \(s\) fixed links. Their fault budget scales with
\(P_*=\min(N,\sqrt N+s)\) and the depth is
\(O_\eta((1+d)\log^c N\,N/P_*)\). The smaller space exponent of
their Theorem O.1 applies to serial access. For \(s=\Theta(N)\) and
fixed \(\eta>0\), this yields polylogarithmic depth at a constant fault fraction.
\begin{center}
\small\textit{Sufficient resources for a layer of \(\lfloor L/3\rfloor\) disjoint Toffoli gates}\par\smallskip
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Construction}&\textbf{Sufficient width}&\textbf{Quantum depth}\\
\midrule
Gay and Granha Jeronimo~\cite[Thm.~12.1]{GJ}&\(\le(1+\eta)L\)&\(O_\eta(L)\)\\
Zhang and Liu~\cite[Thm.~O.2]{ZL}&\(O_\eta(L^{3/2+\eta})\)&\(O_\eta(\log^c N)\)\\
Theorem A, \(r=1\)&\(\Theta(L)\)&\(O(\lambda)\)\\
Theorem A, \(r=\lambda\)&\(\Theta(L\lambda)\)&\(O(1)\)\\
\bottomrule
\end{tabular}
\end{center}

Han and Liu~\cite[Thm.~3.12]{HL} count classical time. Under their
width condition (58), local stochastic noise and classical input and
output, they obtain \(O(L)\) space and \(O(d\log(Ld/\epsilon))\)
time at error \(\epsilon\). Cao, Yu and Li~\cite[Thm.~4]{Cao} achieve
constant quantum depth per layer on a plane with immediate feedback
and \(\widetilde O(L^2)\) sites with minimum-capacity padding in their
stochastic regime.

Qian~\cite[Eq.~(1)]{Qian} constructs \((s!)^{D^2}\) distinct final
CZ channels on \(2Ds\le L\) wires. With \(s=\lfloor L/(2D)\rfloor\),
\(N=O(L)\), bounded degree and at most \(2^{O(L)}\) interface pairs,
the resulting depth bound is \(\Omega_\delta(D\log L)\) for
\(8\le D\le L^{1-\delta}\), \(0<\delta<1\) fixed, at normalized
Choi trace error \(1/16\). Qian allows free boundary permutations
and local Clifford frames. With fixed interfaces and exact public
prefixes the same order holds at every horizon, even for lists with
identity final channel (Theorem C).

\section{Lower bounds for online simulation}\label{sec:2}
\subsection{Physical histories}\label{thb}
Qian's transcript count~\cite{Qian} applies to approximate simulation.
For an exact unitary channel the Choi matrix has rank one~\cite{Choi}.
Consequently a single nonzero refined history determines the target
up to phase.

A row specifies the logical and physical libraries. Besides the
\mbox{Clifford+T} row of Theorem A, the lower bounds apply to
\(G=\{H,\mathrm{CX},\mathrm{CCX}\}\), \(G\cup\{S\}\), or
\(G\cup\{R_k\}\) with \(k\ge2\) fixed, using the same library on both
sides. Put \(a(C)=4(C+1)^2+5\).

\begin{samepage}\begin{firstlayer}
Fix an installation on \(N\) sites of maximum degree \(C\) or less and
fix a row. Suppose that at zero noise all disjoint gate-only first
requests on \(L\ge1\) wires, including the empty list, are implemented
exactly in at most \(D\) legal physical layers. Then
\[
 D\ge1,\qquad L\lambda(L)\le10\,a(C)ND.
\]
For positive integers \(B,r\) with \(N\le BLr\) we have
\(b(L,r)\le10\,a(C)BD\).
\end{firstlayer}\end{samepage}

\textit{Proof.} Split \(2h\) wires, \(h=\lfloor L/2\rfloor\), into controls and targets. Each bijection specifies a disjoint CX layer. A one-hot control input identifies its target, distinguishing all \(h!\) permutations.

Use identity noise and trivial memory. Fix a fine physical path \(i\), resolving old reset values as Kraus indices and recording read outcomes. Write \(V\) for encoding, \(M_i\) for the physical product and \(D_j\) for the fixed family of decoder and discard operators. Exactness for a target permutation \(U\) implies, on matrix units,
\[
 \sum_{i,j}(D_jM_iV)_{ax}\overline{(D_jM_iV)_{by}}=U_{ax}\overline{U_{by}}.
\]
The right side has rank one in \((a,x),(b,y)\). Testing perpendicular vectors shows every fine operator is proportional to \(U\). Some operator is nonzero. Its path fixes the entire family over \(j\), so two different permutations cannot share that witness. The witness records a single path, independently of the size of the decision tree.

In a slot, mark the set of gates by anchor, one of four kinds and at most two neighbour numbers. The incidence vector uses \(4N(C+1)^2\) bits. Disjoint gates commute. Two masks, old reset values and reports use \(4N\) more bits. Allowing blank padding gives at most \(2^{a(C)ND}\) paths. For \(L\ge32\), set \(q=\lfloor L/4\rfloor\). Then \(h!\ge(q+1)^q\), \(5q\ge L\) and \(2\log_2(q+1)\ge\lambda(L)\). Comparing counts proves the bound.

Depth zero cannot distinguish an empty list from \(H\) on the first wire. Also \(N\ge L\) by injectivity of the encoding. These facts cover \(L<32\). Substitution and rounding give the bound on \(b\).\proofend

For the installation of Theorem A the maximum \(D_*\) over all legal
first layers exists since the set of depths is nonempty and bounded in
the integers. Thus \(1\le D_*\), \(b(L,r)\le10a(C)C D_*\) and
\(D_*\le2Cb(L,r)\).

\subsection{Successive requests}\label{thc}

\begin{samepage}\begin{online}
Keep the installation, row and degree bound \(C\) of Theorem B. Assume the same online strategy emits legal physical layers and is exact at zero noise on every finite list of disjoint gate-only requests. This includes stopping after any prefix. For each \(d\ge1\) some fixed list of exactly \(d\) requests admits a nonzero fine path of length \(T\) with
\[
  T\ge d,\qquad 10a(C)NT\ge dL\lambda(L),\qquad
  10a(C)BT\ge d\,b(L,r)\quad\text{if }N\le BLr .
\]
Here \(B,r\) are positive integers. The compiled depth is at least \(T\). The same inequalities hold for some list of length \(2d\) consisting of \(d\) adjacent identical pairs of involutions. Its logical product after every pair is the identity.
\end{online}\end{samepage}

\textit{Proof.} Fix a logical prefix with unitary product \(U\), one nonzero fine history, the controller state there and its accumulated matrix \(A\) from logical input to the whole machine. Initially \(A\) is the input isometry. Keep the work qubits. Never apply the decoder between requests.

For a next instruction \(V\), let \(K_i\) be the physical products of this call from that state. Completeness gives \(\sum_i K_i^\dagger K_i=I\), so some \(K_iA\ne0\). At the longer cut the rank-one argument on the preceding page gives, for every \(i,j\),
\[
                     D_j K_i A=c_{ij} VU .
\]
This uses exactness of the \emph{whole} cut. It requires no claim that the conditional input of this call is a fresh encoding. For every nonzero \(K_i A\), some left side is nonzero by completeness of the fixed output family. Thus two requests sharing a nonzero continuation matrix agree up to phase, by right multiplication by \(U^\dagger\). The returned controller states may differ.

At most \(2^{a(C)Ns}\) matchings have even one nonzero continuation of length at most \(s\). Apply the factorial estimate of Theorem B with
\(s=\lfloor(L\lambda(L)-1)/(10a(C)N)\rfloor\) when \(L\ge32\). Some matching has no such continuation. For smaller widths the empty instruction and \(H\) cannot both cost zero on nonzero continuations, and \(N\ge L\) suffices.

Choose this request, follow one nonzero continuation, and repeat. Round the space-budget inequality at each call before adding. The resulting list is fixed once the witnesses have been chosen. No physical controller sees private indices. For the second assertion repeat each chosen involution once and follow a nonzero continuation before making the next choice.\proofend

The request chosen at each stage depends on one fine history. The
successive lower bounds therefore hold on a single path of a single
tree. In the paired construction the channel after each pair is the
identity, while the intermediate prefix determines its first member.

\subsection{Counting lists with a short execution}\label{thd}
\begin{samepage}\begin{lists}
Under the hypotheses of Theorem C, fix \(2h\le L\) and take the \(M=h!\) disjoint CX matchings from the first \(h\) wires to the next \(h\). Among the \(M^d\) ordered lists, the number admitting \emph{any} nonzero noiseless fine path with at most \(t\) physical layers satisfies
\[
  \#\{\text{lists with a short path}\}
      \ \le\ \binom{t+d}{d}\,2^{a(C)Nt}.
\]
A path is nonzero if its accumulated operator on the input space is nonzero. Neither a choice of controller states nor a probability cutoff enters the count.
\end{lists}\end{samepage}

\textit{Proof.} Choose one witness per qualifying list. Record the \(d\) call lengths, allowing zeros. Adding a slack variable for the unused part of \(t\) gives the binomial factor by stars and bars. For each vector, encode the physical operations, outcomes and hidden reset indices as in Theorem B.

These data recover the logical list. Multiply the specified matrices from the input isometry to the first boundary. The matrix there must be nonzero since the final product is nonzero. Applying the fixed output family on paper identifies the matching by the proof of Theorem C. Continue with the physical matrix before decoding and the logical product recovered so far. Each new boundary identifies the next matching. The record therefore determines the whole list, even when it does not determine the compiler's classical state.\proofend

\paragraph{Independent uniform matchings.} Suppose \(M\ge256\). Choose \(d\) matchings independently and uniformly. Use them once each, or repeat each one immediately. In either experiment, put
\[
                  t=\left\lfloor\frac{d\log_2 M}{4a(C)N}\right\rfloor .
\]
With probability at least \(1-M^{-d/4}\) over the list, \emph{every} nonzero execution takes more than \(t\) layers. Indeed the doubling map on lists is injective. Even using \(2d\) boundaries the count is at most
\(2^{2d+(1+a(C)N)t}\le M^{3d/4}\).
Each nontrivial matching also costs at least one tick on a nonzero path. A zero-length call would leave \(A\) unchanged, forcing \(VU\) and \(U\) to agree up to phase. This conclusion concerns the specified distribution on requests. It gives no lower bound for an arbitrary prescribed circuit.

Taking \(h=\lfloor L/2\rfloor\), the typical lower bound is therefore of order \(d\max\{1,L\log L/N\}\) for large \(L\), even in the experiment with identity output. The order is uniform in \(d\).

\section{Protected logical operations}\label{sec:4}

Let \(K\) be a positive integer independent of \(L,r\). A bank consists of an array with \(L\le m\le KL\) horizontal positions, \(r\le s\le Kr\) vertical positions and a bounded number of registers at each position. Its physical width is \(N=\Theta_K(ms)\). The graph, time allowance, residual radius and fault denominator are common to all operations. Each operation acts on the full correctable input span and its range lies in the allowed input span of every subsequent operation. The decoder returns the first \(L\) positions.

Two polynomial places determine the horizontal and vertical factors of a fibre over a fixed finite quotient. Evaluating sections on this fibre gives the logical labels. Translation of the evaluation points gives the displacements of a switch, and products of sections give the masked signs. Repeated visits to a vertical position and the distinct roles of a switch enlarge the vertical factor by a constant included in \(N\).

For related normalization and recovery estimates see Gay and Granha Jeronimo~\cite[Lem.~6.7 and Prop.~6.11]{GJ}. Their construction of sparse operations uses arithmetic covers~\cite[\S\S14--16]{GJ}. In the present array the tests must be uniform in two independently chosen depths.

\subsection{Correctable subspaces}\label{sec:4.1}

A CSS block~\cite{CS,Steane} is given by two binary spaces \(B\subseteq Z\subseteq\mathbb F_2^n\) and one representative \(c(x)\) of each coset of \(B\) in \(Z\). Its input columns are
\[
 C|x\rangle=|B|^{-1/2}\sum_{b\in B}|c(x)+b\rangle .
\]
For input data the map \(x\mapsto c(x)+B\) is linear. Isometries \(U\) into the label space specify smaller input subspaces. The radius \(r_0\) is correctable when all words of \(Z\) of weight at most \(2r_0\) lie in \(B\), and all such words of \(B^\perp\) lie in \(Z^\perp\).

\paragraph{Correctable error span.} For \(e=(a,b)\) put \(P_e|x\rangle=(-1)^{b\cdot x}|x+a\rangle\). Count the size of the union of the two supports. Its syndrome consists of the values of \(v\cdot a\) on \(Z^\perp\) and \(b\cdot u\) on \(B\). Choose once a minimum-weight leader \(e_s\) for each attained syndrome \(s\). For a fixed work basis and logical promise \(U\), the boundary isometry at radius \(w\) has columns
\[
 J_w(|x\rangle\otimes|s,y\rangle)=
             (P_{e_s}CU|x\rangle)\otimes |y\rangle,\qquad
             \operatorname{wt}(e_s)\le w .
\]
The wire order follows the installed ports. The work basis may include a memory basis. Distinct syndromes give orthogonal ranges because some stabilizer acts with opposite signs. If \(e\) has weight at most \(w\le r_0\), the difference from its leader has weight at most \(2r_0\) and zero syndrome. Both parts act trivially on the full code, up to one phase. Hence \(P_e C\) is a scalar times the whole corresponding column operator. Restriction by \(U\) preserves this identity. The columns are unchanged as \(w\) increases because the leaders were fixed independently of \(w\).

In these coordinates the decoder on the correctable range discards the syndrome. For example, with \(J=J_{r_0}\) on the full data labels and with no work, use the operators \((I\otimes\langle s|)J^\dagger\). Their squared sum is \(JJ^\dagger\). Complete the channel by sending its orthogonal complement to a fixed state. The extension never affects a correctable input. The fixed data decoder and a partial trace of all work give the desired terminal map even if that work is entangled with the syndrome.

\subsection{Refined paths and normalization}\label{sec:4.2}

The error-correction criterion of Knill and Laflamme~\cite{KL} concerns a channel on a fixed code. A protected operation may change the code and record a measurement outcome. For each refined path the same factorization must hold on the entire correctable input subspace.

For a physical path operator \(K\), fix an input auxiliary column \(d\) of \(J\). Let \(V\) be the intended logical operation on that path. It suffices to show
\[
 KJ_d\in\operatorname{span}_{e}\{J'_e V\}.
\]
These are matrices on the entire free logical input. Collecting expansion coefficients for all \(d\) gives one matrix \(M\) with \(KJ=J'(V\otimes M)\). For arbitrary memory matrices in the Pauli expansion, expand the successive faults in chronological order, retain the actual report path through the controller, apply the column identity to each summand, and add its coefficients in \(M\). There is no measurement of which Pauli occurred. The same rule composes across two calls, with the actual intermediate chart and its radius inclusion.

Suppose there is one logical operator \(V_z\) per report and the physical refinement is indexed by \(i\). Sum the completeness equation of the physical instrument on the input chart, allowing the output charts to depend on the fine path. Subtract completeness of the ideal instrument tensored with the identity. The result is
\[
 \sum_z V_z^\dagger V_z\otimes
       \left(\sum_i M_{zi}^\dagger M_{zi}-I\right)=0 .
\]
If the nonzero effects are linearly independent, take each auxiliary matrix entry separately to conclude that \(\sum_i M_{zi}^\dagger M_{zi}=I\) for every nonzero \(V_z\). This proves normalization for an outcome, although an individual fine path need not be normalized. For \(V_z=0\) every refined term vanishes. Conjugates of the orthogonal read projectors by a unitary meet this independence test. A reset followed by a Hadamard and a read would have two identical effects on the old input. Separating the old input and discarding it privately leaves a free post-reset register to which the test applies.

The initial fault maps every input column into the radius-\(p\) chart by the leader calculation. There is only one logical outcome, the identity. At any later cut the stopped transducer accepts precisely the paths giving the requested prefix. Continue from each actual history, allowing arbitrary subsequent noise there. The decoder identity and the normalized auxiliary maps give the required marginal by induction on the length of the requested prefix. Section~\hyperref[sec:44]{\ref*{sec:44}} proves this induction with the actual histories and memory retained.

\subsection{Uniform residual radius}\label{sec:4.3}

For a sequence of idle requests the number of fault slots is unbounded. The residual radius after a recovery must therefore depend only on the fresh errors once the incoming radius lies in the admissible range~\cite[Prop.~6.11]{GJ}.

For a binary check \(M\) suppose each attainable syndrome \(s\) has a preimage of weight at most \(F|s|\), where bars count nonzero entries. On receiving \(Mx+d\) select a nearest attainable report and then a minimum-weight preimage \(a\) of that report, breaking ties once. The true report was within \(|d|\), so
\[
     Ma=Mx+Mu,\qquad |u|\le 2F|d|,\qquad |a|\le |x|+2F|d| .
\]
Indeed the difference of the two attainable reports has weight at most \(2|d|\), hence a short lift \(u\), and \(x+u\) is a competitor for \(a\). The controller needs neither \(x\) nor \(d\). Finite minimization is part of the classical response.

Use both checks, with kernels \(Z\) and \(B^\perp\). More generally suppose the two answers satisfy \(|u|\le U|d|\), \(|a|\le X|x|+Y|d|\) in their promised ranges. On a term with incoming Pauli weight \(w\), write \(f\) for the sum of the fresh weights on the two data probes, their meters and the final correction, after propagating faults through each bounded local circuit. Write \(D\) for a spread bound of the phase check. The bit report discrepancy is the bit flip on its meter. The phase report also contains the phase check applied to the first data displacement. The sum of discrepancy weights is therefore at most \(h=(1+D)f\). Impossible reports have zero operator on this term.

Add together the incoming Pauli labels, both computed corrections and both hidden lifts. The resulting label has zero syndrome and weight at most
\[
            (1+2X)w+(Y+U)h.
\]
The factor two permits both sectors to occupy the same sites. Require this bound to be at most \(2r_0\), with the report and input sizes \(h,w+Uh\) in range. The zero-syndrome label acts trivially on the code up to phase. Only the fresh data displacements and the hidden lifts are left, of total weight at most \(f+Uh\). Within the admissible input radius the output radius depends only on the fresh errors. The actual noisy controller uses the same answer on all summands with that record.

\subsection{Linear relations on the labels}\label{sec:4.4}

For a linear test \(M\), begin with plus states, measure \(Mx\) and translate by any preimage of the result. Every attainable result leaves the same uniform kernel state. For the relation \(Mx=Ny\), the admissible \(x\)'s form the orthogonal complement of \(M^\top\ker N^\top\). This follows by testing \(Mx\) against all annihilators of \(\operatorname{im}N\). The existence of the second variable is essential.

For the special case \(y=Mx\), prepare the uniform graph \(\sum_t|t,Mt\rangle/\sqrt{|\mathrm{dom}\,M|}\). Add the live \(x\) into its first register and read that register as \(b\). The remaining label is \(M(b+x)\). Add \(Mb\) to get \(Mx\) with a common scalar for all \(x\). Add it into an occupied target, Fourier-read the temporary label with result \(z\), and apply the input character labelled by \(M^\top z\). The Fourier sign cancels exactly. This computation is valid for an arbitrary kernel of \(M\). It accounts for the old contents of the target. Sections~\hyperref[sec:26]{\ref*{sec:26}}-\hyperref[sec:28]{\ref*{sec:28}} give the joint physical tests, changes of basis and preparation calls which realize this algebra on actual encoded labels.

\subsection{Simulation of a logical layer}\label{sec:4.5}

\begin{itemize}
\item \textbf{Alignment.} Separate the reset inputs into a spare array and discard them. For Theorem A.1 this step uses a physical reset on the entire spare word with an inaccessible bath. Reading and forgetting the values would suffice only for the public marginal. Apply selected Hadamards to CNOT and Toffoli targets to diagonalize them. Disjointness permits all required partners to be two permutations, completed on the unused sites. Coherently load three equal computational labels, route two of them, apply the aligned diagonal pulse, route back and unload. The pulse uses two T calls for S, one for T and one each for pair and cubic signs. Undo the basis changes and copy out the specified retained results. The three-register loading is an isometry on computational labels. Superpositions are entangled with the temporary registers until uncomputation.
\item \textbf{Allowed displacements.} On \(a\) roles and \(m\) horizontal positions use a list of \(k\) installed permutations \(\alpha\). A local step is an invertible binary map with rows
\[
    (A_t x)_i(g)=\sum_{j,\alpha} c_{tij\alpha}(g)\,x_j(\alpha^{-1}g).
\]
\end{itemize}
Only the masks change. The supply must realize each requested pair of permutations on the padded three-role subspace in at most \(K\lambda(L)\) such steps. The inverse route may be planned separately. Intermediate roles survive piece boundaries.
\begin{itemize}
\item \textbf{Trajectory measurement.} Take a closed walk on the vertical graph, repeat the root using distinct occurrence labels, and pad at most \(s\) steps by identities. A complete trajectory \(y\) includes both endpoints. Write \(Ty+Bx\) for its test. The first equation reads \(y_0+x\), the next ones \(y_{t+1}+A_t y_t\), and the unused slots are the identity. At every destination a summand uses only a horizontal letter and the single vertical displacement of its edge. One mask for each fixed set of roles, occurrences and letters implements every occurrence at once. The diagonal and fresh initial copy complete the test.
\item \textbf{Correction on the full register.} The triangular operator \(T\) is invertible, even on the unused positions. With \(y\) initially plus, the test result \(z\) gives \(T^{-1}z+Rx\), where \(R=T^{-1}B\). Translate by \(T^{-1}z\), copy the final word \(Px\) to fresh output, and Fourier-read \(x,Rx\) with results \(u,v\). Correct on the output by the character labelled by \((P^{-1})^\top(u+R^\top v)\). The branch amplitude is independent of the unknown input. Only classical corrections use the inverses. For related measurement-based gate constructions see~\cite{GC}. The model of Folkertsma and Speelman~\cite{FS} allows unbounded fanout. The physical test constrains only the protected logical labels.
\item \textbf{Depth.} In units of \(h\) physical layers, let \(q\) bound the cost of an aligned operation and \(u\ge q\) that of a protected segment. Enlarge \(K\) to cover both the route constant and \(uh\). Use \(K b(L,r)\) pieces for each route. This is positive even when the route is empty. It covers \(K\lambda(L)\) steps since \(s\ge r\). Identity padding fills the last partial piece and any unused pieces without resetting live lanes. A layer including the private drop has slot count bounded by
\[
    (31q+2K b(L,r)u)h+1\ \le\ (32+2K)K b(L,r)
\]
\end{itemize}
The load and unload at the ends of the routed pulse cost \(2q\) together, the pulse \(5q\) and the other operations \(24q\). The extra slot resets the separated word. Section~\hyperref[sec:45]{\ref*{sec:45}} accounts for the fault in that slot. One constant covers the depth, degree, width and admissible fraction.

\paragraph{Padding.}
A list of \(s\) copies of a translation \(v\) followed by \(w\) takes two pieces. For \(s>1\) only one step of the second piece is live. Padding keeps every role intact. If the word after the first piece is \(x\), the final word is \(y\mapsto x(w^{-1}y)\).

\paragraph{Adaptive read and reset.}
On ten wires numbered from zero, request \(H_0\), \(\mathrm{CX}_{1,2}\), \(\mathrm{CCX}_{3,4,5}\) and \(T\) on \(6,7,8\). Read wire 5 as \(z\). In the next layer reset wire 1 and apply \(H_1\). In parallel request \(\mathrm{CX}_{9,3}\) for \(z=0\), or \(\mathrm{CCX}_{9,2,4}\) for \(z=1\). Read 1 and 4. On input \(x\) the first projector tests \(x_5+x_3x_4=z\). The old \(x_1\) is a hidden reset index. It must agree on the ket and bra sides.

\section{Routing on the congruence kernels}
\subsection{Factorization and switches}\label{sec:5}

The displacement of every switch belongs to a finite set fixed with the graph. Only the masks depend on the permutation. The resulting factorizations use \(O(\log |H|)\) parallel switches on the group \(H\).

Let \(k\) have \(2^j\) elements, \(A=k[t]/(t^e)\), \(c=\lceil e/2\rceil\). Project \({\rm SL}_2(A)\) by its center and let \(H\) be the image of the kernel at residue depth. The quotient by the center agrees with the image in \({\rm PGL}_2(A)\), since the commuting elementary matrices force a central matrix to be scalar. The admissible scalars are \(1+t^c A\), by squaring. At any shallower depth the representatives are compared modulo the images of these same scalars.

\paragraph{Coordinates.} Every \(g\in H\) has a unique expression \(U(u)L(v)V(w)\), where \(U,L\) are the upper and lower elementary matrices, \(u,v\in tA\), and
\[
 V(w)=\begin{pmatrix}1+w&w\\ w&1+w\end{pmatrix},
 \qquad w\in t k[t],\quad \deg w<c .
\]
For a lift with bottom row \((r,s)\), choose \(w\) so that \(s+(r+s)w\equiv1\bmod t^c\). The coefficient is a unit. Then \(gV(w)\) has lower right entry of square one. Normalize this entry to one. The off-diagonal entries give \(u,v\), and the determinant fixes the last entry. The rule gives uniqueness on projective classes.

For \(1\le i\le e\), write \(H_i\) for the image in \(H\) of the matrices congruent to identity modulo \(t^i\). Thus \(H_1=H\), \(H_e=1\) and \([H_i,H]\subseteq H_{i+1}\) for \(i<e\), by multiplying the two matrices in both orders. Agreement modulo \(H_i\) allows a final scalar adjustment to make representatives agree modulo \(t^i\). Solving for \(w\) gives agreement modulo \(t^{\min(i,c)}\). At \(i\ge c\) the chosen polynomials then coincide. Normalizing the lower right entry preserves agreement modulo \(t^i\). Consequently all three factor projections preserve agreement at every level, as do their products.

\paragraph{Fixed changes of order.} Write \(g=a(g)b(g)\) with \(a,b\) consecutive products of the factors. To move the initial segment to the end, multiply on the left by
\[
 D(g)=b(g)a(g)b(g)^{-1}a(g)^{-1}.
\]
When \(g,h\) agree modulo \(H_i\), the respective changes in \(a,b\) are central modulo \(H_{i+1}\). Thus \(D(g)\) and \(D(h)\) agree one level deeper. Factor \(D=U_D L_D V_D\). Each of the intermediate assignments
\[
 g\longmapsto V_Dg,\qquad g\longmapsto L_D V_Dg,\qquad
 g\longmapsto U_D L_D V_Dg
\]
is a permutation. Indeed, equal outputs improve agreement of the inputs one level at a time, starting at \(H_1\). Finiteness proves surjectivity. Each successive step is a permutation within right cosets of one subgroup. The same is true in reverse. This gives a deterministic schedule with a single token at every site throughout.

\paragraph{Local switches.} Write \(\beta\) for a member of a binary basis of \(k\). Use the ordered coordinates
\[
 \beta\, t^\rho(1+t)^{2h},
 \qquad \rho=1,2,\qquad 2h+\rho<e,
\]
with increasing \(2h+\rho\), and cutoff \(c\) in the third direction. The leading terms are triangular, including at an incomplete pair. In the upper subgroup these directions are conjugates of the two seeds by powers of \(\operatorname{diag}(1+t,(1+t)^{-1})\). Interchange the diagonal entries in the lower subgroup and conjugate the first frame by \(L(1)\) for the third. All three frames belong to \(H\). Between consecutive bits one either stays in the same frame or advances by one step. On the reverse list those steps are undone. Together with inverses and identity this uses \(12j+7\) installed entries. Duplicates at small depth are harmless.

A recursive permutation network of the type introduced by Bene\v{s}~\cite{Benes} within each coset takes at most four times the number of bits in that direction, simultaneously over the cosets. Color the assignment edges so that every input pair and every output pair receives opposite colors. Route the two halves recursively. This is the two-color case of regular bipartite edge decomposition. For three coordinates, successive decompositions give five passes in order \(U,L,V,L,U\). Each coordinate is brought to the front by the fixed changes of order, then restored. The bound proved for one permutation is \(32(2a+b)\), where \(a=(e-1)j\) and \(b=(c-1)j\). It applies to permutations specified after installation. For classical scheduling one may perform binary splits throughout, grouping consecutive bits of each coordinate. Only the fixed changes of order require precomputed controls.

\paragraph{Width.} The count \(m=|H|=2^{2a+b}\) is exact. A depth increment multiplies it by at most \(2^{3j}\). For the two stationary primes, independently choose the least depths above the fixed cutoffs giving \(m\ge L\) and \(s\ge r\). Thus \(m=\Theta(L)\) and \(s=\Theta(r)\) with no divisibility or relative size condition. The same list on the second group connects every site to the root, since the construction routes any transposition. A closed vertical walk is obtained by adding out-and-back excursions. Each directed departure is identified by its site and generator, with a separate occurrence for the final root.

\subsection{The walk on the joint cover}\label{sec:6}
The two projections of a walk can each mix rapidly while the joint walk preserves a proper subset. For instance, identical steps on two identical factors preserve the diagonal. The transition operator on the array is determined by reduction modulo the product of the two stationary prime powers.

The arithmetic setting is that of cubical complexes~\cite{RSV,GJcode}. The trace and multiplicity bound~\cite{DSV} for the joint modulus is uniform in both stationary depths.

For each direction choose a distinct binary walking polynomial \(p_i\) of degree \(m_i=2\nu(M+2(i+1))\), numbering from zero. Take \(2n\le M\) for \(n\) walking directions. At two further distinct binary irreducibles \(v_X,v_Y\), fix even degrees
\[
  3\sum_i m_i < j_X < j_Y .
\]
The increased separation changes the constants by a fixed factor. There are four directions on the right and a fifth on the left. All degrees are chosen before either positive depth \(e,g\). Write \(G_X,G_Y\) for the two projective groups in \hyperref[sec:5]{\S\ref*{sec:5}} and \(\Gamma=G_X\times G_Y\). There is a fixed quotient
\[
  J=\mathrm{SL}_2(k_X)\times\mathrm{SL}_2(k_Y).
\]
Indeed any scalar of square one reduces to one over a field of characteristic two. Evaluation at zero therefore descends to the projective groups. It splits by the constant matrices, and its kernel is exactly \(H_X\times H_Y\) from \hyperref[sec:5]{\S\ref*{sec:5}}. Factoring out the constant matrix on the right identifies the fibres with the same left regular action of this kernel. In particular \(|\Gamma|=|J|ms\). The choice of bases for routing is made in these two residue fields.

\subsubsection{Letters and commuting squares}\label{sec:6.1}

Take the walking polynomials monic and irreducible. All the degrees just specified are even, so each residue field admits an embedding of \(\mathbb F_4\). Put a bar over a polynomial to indicate squaring its coefficients in \(\mathbb F_4\), keeping \(X\) fixed. Use the matrices
\[
 A(a,c)=\begin{pmatrix}a&c\\X\bar c&\bar a\end{pmatrix},
 \qquad \det A=a\bar a+Xc\bar c,\qquad a,c\in\mathbb F_4[X].
\]
They are closed under products and adjugates. The determinant is binary. Its two summands have opposite degree parity when nonzero. At a binary irreducible \(p\ne X\) of even degree, vanishing of the matrix forces divisibility of both polynomials by \(p\). Indeed write the coefficients in a binary basis \(1,\omega\). Reading both a polynomial and its bar recovers both binary parts, since \(\omega+\bar\omega=1\).

The letters of direction \(i\) are the matrices of determinant \(p_i\) with \(a\) monic. For \(m_i=2d\), the degrees satisfy \(\deg a=d,\ \deg c<d\). Each line in the two-dimensional residue space is the image of one reduced letter. Requiring both columns to lie in that line puts at most \(4d\) binary linear conditions on \(4d+2\) binary coefficients with \(\deg a\le d,\deg c<d\). A nonzero solution has determinant a nonzero multiple of \(p_i\) of degree at most \(2d\), hence exactly \(p_i\). Its reduction has rank one. Right multiplication by \(A(u,0)\) with \(u\in\mathbb F_4^\times\) makes \(a\) monic. Two normalized solutions for the same line have difference of determinant divisible by \(p_i\) and degree less than \(2d\), so agree. This gives the \(2^{m_i}+1\) letters.

Reversal takes the adjugate. Its image at the walking prime is the kernel of the forward letter. A word in one direction with no adjacent reversals therefore reduces to rank one there. Its image recovers its first letter, and multiplication by the adjugate recovers the remaining product after cancelling \(p_i\). This proves injectivity for reduced words of fixed length.

For letters \(\alpha,\beta\) of two different directions \(i,j\), choose the \(j\)-letter \(\gamma\) with image \(\alpha^{-1}\operatorname{im}\beta\) at \(p_j\). Then
\[
    \delta=\beta^*\alpha\gamma/p_j
    \quad\text{is a letter of direction }i,\qquad
    \alpha\gamma=\beta\delta.
\]
The numerator vanishes at \(p_j\), so the quotient is polynomial. The determinant and leading coefficient give the claim. At \(p_i\) its image is \(\beta^{-1}\operatorname{im}\alpha\). These identities specify the right-hand square. A pointed face records one vertex, the active directions and one incident line for each. Crossing an active direction toggles its parity, reverses its letter, transports the other lines by the inverse, and updates the vertex label using the chart below. The square and its reverse show that the corner changes commute. One may describe a face at its corner with all active bits zero. The separate fifth direction acts on the left, while the four right directions use the squares above.

\subsubsection{Uniform spectral bound}\label{sec:6.2}

Fix a direction \(i\) of degree \(m\). Put \(p=p_i,\ Q=2^m\). Take any stationary depths and any subset of the other directions as frozen transverse axes. At a fixed starting parity the normalized right walk on the group and transverse lines has mean-zero norm at most \(Q^{-1/16}\). This estimate includes the whole group with no transverse axes. Inversion transfers the latter bound to inverse left multiplication. If a left label is fixed during a right walk, or the old base labels are fixed during a left walk, the assertion applies within each component. Functions constant on the components prevent such a conclusion on their union.

For rational-valued functions on this finite set the unnormalized sum \(T\) satisfies
\[
    Q\Big(\sum_x (Tf(x))^2\Big)^8
       \le (Q+1)^{16}\Big(\sum_x f(x)^2\Big)^8,\qquad\sum_x f(x)=0 .
\]
The rational inequality suffices for indicator counts and weighted incidences. The real version follows by density in the mean-zero subspace.

\paragraph{Charts.} Use the determinant-\(p\) polynomial letters \(\alpha\) of the finite alphabet, with reversal \(\alpha^*\) satisfying \(\alpha^*\alpha=pI\). Each occurrence acts on every stationary factor and every transverse line. A single choice from the \(Q+1\) letters determines all of them. At a stationary place reduce by Taylor substitution \(X\mapsto a+t\), where \(a\) is the chosen root. At parity \(\sigma\), set \(f_\sigma=\prod_i p_i^{\sigma_i}\) and \(D_\sigma=\operatorname{diag}(1/f_\sigma,1)\). The transport to the opposite corner is
\[
    D_\sigma^{-1}(\alpha/p_i^{\sigma_i})D_{\sigma'} .
\]
It has determinant one. The two transports on a reversed edge cancel. In a square the middle charts cancel and the identity for the two ordered polynomial products gives equality. At parity zero put \(h_\alpha=\alpha\operatorname{diag}(1/p,1)\). At any fixed parity the transport is conjugation of \(h_\alpha\) by \(D_\sigma^{-1}\) followed by a fixed right multiplier. This multiplier is the identity at bit zero and \(\operatorname{diag}(p,1/p)\) at bit one. Neither change affects the singular estimate.

There is a second use of this convention. If \(x,y\) are any determinant-one representatives at the two ends of a zero-corner edge, then in the entire jet ring
\[
   \alpha^*x^{-1} = p c\,\operatorname{diag}(1/p,1)y^{-1},
     \qquad c^2=1 .
\]
For the exact lift \(y=xh_\alpha\) one may take \(c=1\). A change of lift multiplies the right side by a central unit. This formula isolates the scalar that must be accounted for in a determinant on the jet space.

\paragraph{Reduction to a trace.} Work upstairs in the direct product of the determinant-one groups, adding a depth-one factor for each requested transverse direction. A group quotient with equal fibres preserves the estimate by pulling functions back. On the transverse groups one removes a fixed right multiplier relating the depth-one tag to the old determinant-one field tag. Reading the image line under the inverse matrix leaves one unit and one field coordinate free per transverse position. This gives equal fibres, and right translation projects to the actual line transport. Thus it is enough to estimate the joint sum of translates by \(h_\alpha\) upstairs.

Write \(s_0\) for the number of factors. If the estimate fails, keep a nonzero mean-zero rational function with an excessive squared norm ratio on a depth vector of least total depth. Reducing one depth is onto. The average on a last kernel and its orthogonal complement are invariant for the walk. A nonzero average retaining the ratio would descend, so one can retain a witness with average zero on every active last kernel. The successive restrictions commute. Depth zero denotes a trivial group. If all active depths are one, use the simple-prime estimate on the same factors and pass through the trivial ones. That estimate needs \(m\le 2m_j\) at each such place, ensured by the spacing above.

Otherwise set \(V=\prod v^{d_v}\) over the active factors and \(B=2^{\deg V}=Q^a\). Then \(a\ge6\), since some depth is at least two at a stationary prime. Choose the even number
\[
   L_0=2\big(\lfloor 3a/2\rfloor+1\big),\qquad
   3a\le L_0\le(10/3)a .
\]
The trace involves \(L_0\) successive pairs \(h_\alpha^{-1}h_\beta\). The sum over pairs is the positive symmetric operator \(T^*T\). Iterating Cauchy-Schwarz on its powers propagates the witness. Let \(R\) count literal returns of these pairs at the active depths and \(N_0=(Q+1)^{2L_0}\).

A last-kernel element is a product of at most four conjugates of upper shears from the last ideal. At depth at least two a lower-right entry \(1+z\) is made one by multiplying by \(V(z)=L(1)U(z)L(1)^{-1}\), since the last ideal has square zero. At depth one a preliminary shear supplies a unit pivot if needed. Choosing a conjugate that moves the output of the powered walk, differencing and translating costs at most 16 in squared output and 4 in squared input. Splitting by the commuting upper involutions retains a simultaneous sign vector with nontrivial sign on the last ideal. These operations commute with the remaining factors.

Units modulo \(t^{\lceil d_v/2\rceil}\) give distinguishable squared multipliers of the upper subgroup. Indeed the ideal generated by any nonzero difference of squares contains the last ideal. Thus the diagonal translates of the sign vector are pairwise orthogonal. Their number \(O\) satisfies \(B\le (2^{s_0}O)^2\), while the determinant-one product has order at most \(B^3\). Summing over these translates in the trace shows it suffices that
\[
   (64^{s_0} R B^3)^8 Q^{L_0}\le (O N_0)^8 .
\]

\paragraph{Counting returns.} Expand each pair into a reversed polynomial letter and a forward one. A literal return forces the polynomial product to reduce to \(p^{L_0}I\) at every factor. Cancellation of a neighbouring inverse pair divides out one \(p\). For a remaining reduced word of length \(2t>0\), write its two polynomial coordinates as \(A,C\). The first differs from \(p^t\) by a multiple of \(V\) and the second is divisible by \(V\). To see this, use both conjugate entries at every place. Taylor evaluation at a simple root detects the exact order of a binary polynomial, and separating the binary parts gives divisibility of the two original coordinates. The determinant forces the binary trace of \(A\) to be divisible by \(V^2\). It cannot be zero, since then the product would be scalar and its rank at \(p\) would contradict reduction of the word.

Write \(A=A_1+\omega A_2\) in a binary basis with \(\omega^2+\omega+1=0\). The trace just used is \(A_2\). The norm equation becomes
\[
 (A_1+p^t)^2+A_1A_2+A_2^2+XC\bar C=0 .
\]
In particular \(V^2\) divides \(A_1A_2\), and \(A_1\) is a unit modulo \(V\). If \(A_2=0\), the first and last terms have opposite valuation parity at \(X=0\) unless both vanish. That is the excluded scalar case.

For \(n=mt\) the polynomials \(A_1+p^t\) and \(A_2\) have degree less than \(n\). They are multiples of \(V,V^2\) respectively, with \(A_2\ne0\). Therefore \(2\deg V<n\) on a nonempty shell. These choices cost at most \(2^{2n}/B^3\). Given them the norm of \(C\) is fixed. For any fixed positive integer \(r_0\) the number of choices of \(C\) is at most \(C_{r_0}2^{2n/r_0}\). For a nonzero norm count divisors in \(\mathbb F_4[X]\). At a prime of degree \(d\ge r_0\), a multiplicity \(h\) contributes \(h+1\le2^{dh/r_0}\). At the finitely many smaller primes absorb the supremum of \((h+1)2^{-dh/r_0}\) and the leading unit into the constant. A zero norm has a single solution. Injectivity of the reduced word gives the same estimate for words.

Record successively whether each letter pushes onto or pops from the reduced stack. Given the reduced word of length \(2t\), the remaining freedom is the pattern of pushes and pops and at most \(L_0-t\) erased letter choices. This costs at most \(2^{2L_0}(Q+1)^{L_0-t}\). Including the empty stack uses \(B^3\le Q^{L_0}\), and summing over \(0\le t\le L_0\) costs at most \(2^{L_0}\). Thus, with \(r_0=160\),
\[
    (R B^3)^{160}
       \le (2^{3L_0}C_{160}N_0)^{160}Q^{2L_0}.
\]
Choose \(Q\) above both the simple-place cutoff and \((8C_{160}128^{s_0})^{80}\). Raising the desired trace inequality to power 20, the fixed losses use \(2L_0\) powers of \(Q\), the shell count uses \(2L_0\), and the target uses \(20L_0\). The total \(24L_0\le80a\) is absorbed by \(B^{80}\). This proves the estimate with no depth dependence. The fixed cutoff can use \(s_0=2+n\). The two stationary moves may be dependent, and \(p\) need not have a square root in a nonreduced ring.

\subsubsection{The depth-one case}\label{sec:6.3}

For completeness, take the nonempty sublist of active factors detected by the mean-zero witness when all active depths are one. Now \(B=Q^a\) with \(a\ge 1/2\). Use the symmetric walk with the determinant at each field divided out by its square root. This changes the tags by a fixed right multiplier and does not change the norm. The time \(L_1=\lfloor3a\rfloor+1\) obeys \(B^3\le Q^{L_1}\le B^5\). The same shell argument for \(2L_1\) single letters applies with \(r_0=80\).

In each factor an element with nonzero lower-left entry is an upper shear, an anti-diagonal interchange and an upper shear, in that order. Three shears give the interchange. An upper triangular element takes at most two interchanges and a shear. Thus seven shears suffice. For a function of mean zero in that factor, some left translation moves it by at least its norm, by averaging. Telescoping gives an upper or lower shear moving it by at least one seventh of the norm. Apply this to the powered output. Differencing costs at most two in input norm. A fixed interchange conjugates the lower subgroup to the upper. Splitting into signs under the upper subgroup preserves a nontrivial sign component with at most \(1024\) loss in squared ratio, since \(14^2\le1024\). These operations preserve the other active factors. The diagonal translates give at least \(B/2^{s_0}\) orthogonal witnesses since squaring is injective in each field.

Write \(N_1=(Q+1)^{2L_1}\) and let \(R_1\) count returns. By the trace argument it suffices that
\[
      1024^{s_0}R_1 B^3 Q^{L_1/8}
          \le (B/2^{s_0}) N_1 .
\]
The shell count gives \(R_1 B^3\le 8^{L_1}C_{80}N_1Q^{L_1/40}\). Choose \(Q\ge(8 C_{80}\,2048^{s_0})^{20}\). The powers used are \(L_1/8+L_1/40+L_1/20=L_1/5\), paid by \(B\). This proves the base estimate used in the depth reduction.

\subsection{Weight-eight transfer in the regular and singular charts}\label{sec:7}

On the common zero-corner values the endpoint condition is that the product of two flags of opposite orientations be a section of paired weight one (\secl{17}). The two stationary thicknesses may differ, the marks need not match, and zero thickness means a bare walking flag. The condition applies at one stationary prime at a time, after pullback to the joint cover. Over a common field \(K\) of characteristic two, the product of sections of weights \(a\) and \(b\) belongs to the space of weight \(a+b\).

\paragraph{Columns.} Regard a column \(v\) as a sequence. Write \(T v(i)=v(i+1)\), \(\partial_a=T^2-a\) and \(D(l)\) for the determinant of the initial square on a list \(l\) of columns. The walking columns at nodes \(y\) obey \(\partial_y v=0\). Their paired value is \(A=D(l)D(Tl)\). At a stationary prime of degree \(j\), let \(k\) have order \(2^j\) and let \(a_i\) be the distinct nonzero conjugates of the root, disjoint from the walking nodes. Use a fixed two-column basis \(B_i(t)\) with nonzero residue determinant \(d_i\). A label contributes its inverse in the initial basis, then coefficient Frobenius to power \(i\), fixing \(t\). Denote the resulting matrix after multiplication on the left by \(B_i\) by \(M_i\). A mark is a constant column \(u\). Its order \(s\) column is
\[
 v_{i,u,s}(b)=[t^s](a_i+t)^{\lfloor b/2\rfloor}
                       (M_i(t)u)_{b\bmod 2}.
\]
Append all orders from zero to the chosen thickness minus one. Flag zero uses \(D\), and flag one applies \(T\) to every column before taking \(D\). The ordering of columns is immaterial in characteristic two. Multiplication of a mark by a scalar jet of residue \(c\) acts triangularly with determinant \(c^s\) at thickness \(s\). Central ambiguity in a determinant-one lift has square one and hence residue one. This proves well-definedness with the actual projective quotient.

\paragraph{Two eliminations.} For simple columns \(u,v\) at \(a\), expansion of the determinant with both appended gives
\[
 D(u,v,l)=(u(0)v(1)+u(1)v(0))D(\partial_a l).
\]
Indeed subtract \(a\) times the row two places earlier in descending row order. For any block at \(y\ne a\), the resulting change on that block is triangular with diagonal \(y-a\), by \(\partial_y v_s=v_{s-1}\), with \(v_{-1}=0\). At \(a\) the remaining higher columns drop one order. Thus replacing the last column at a node by a complementary order-zero column removes two orders, with the appropriate scalar. For shifted flags the initial two-by-two determinant gains one factor of \(a\).

For the single-order contraction, the consecutive-minor identity reads
\[
 D(u,l)D(Tv,Tl)+D(v,l)D(Tu,Tl)=D(u,v,l)D(Tl).
\]
Combining the identities contracts a complementary pair at one stationary node, with scalar the two-by-two determinant times the product of all remaining node differences with multiplicities. Iterating contracts all the stationary nodes. This proof uses no ratio of walking determinants. Both eliminations hold when either or both walking flags vanish.

\paragraph{Actual fibres.} At depth \(d\), use successive right factors at orders \(q=1,\ldots,d-1\),
\[
 U_q=\begin{pmatrix}1&t^q x\\t^q y&1+t^q z+t^{2q}xy\end{pmatrix},
 \qquad x,y\in k,\quad
 z\in\begin{cases}\{0\}&q\ {\rm odd},\\ k&q\ {\rm even}.\end{cases}
\]
The determinant \(1+t^qz\) is an exact square over \(k[t]\) with square root of residue one. Divide the product by the product of these roots in the truncated ring to enter determinant one. The preceding triangular observation removes this division in every flag. Reduction drops the last factor. If normalized products agree projectively, the raw products are proportional. Induction and cancellation of the common prefix leave just two last factors. Their upper-left entries force the multiplier to be one, then the coefficient of \(t^q\) reads all the free digits. The resulting injection is a bijection by the kernel count in \hyperref[sec:5]{\S\ref*{sec:5}}. The change of initial basis is conjugation by a projective element since any nonzero field determinant has a square root. With the splitting \(g=h\,\iota(g_0)\), inversion puts \(h^{-1}\) on the right. This gives the required reindexing of each fibre of the very same left deck action.

\paragraph{Summing a digit.} Use six flags, three of each orientation. At the greatest even thickness at most \(d\), use the two basis marks in order. At the greatest odd thickness use the basis marks in either order independently at each node, followed by \((1,c_i)^t\) in orientation zero. Keep the last flag in orientation one at thickness one with mark \((1,c'_i)^t\). At each node allow either ordering of two distinct nonzero slopes for \(c_i,c'_i\). Such slopes exist for \(j\ge2\).

The last factor changes only the highest coefficients of the moving flags. At an odd order \(q\), precisely the two even-thickness flags move. At even \(q\) the three odd-thickness flags move. In the latter case sum \(z\) first. Only the third flag uses \(z\), and in that flag the change at node \(i\) is \(c_i z^{2^i}\) times the second residue column. Each of the other variables now occurs once per node across the two moving basis flags. In summing a variable on \(k\), the zero exponent gives zero in characteristic two, a proper nonempty subset of the bits gives zero by the power sums, and the full set gives one. Hence all changed columns are selected. The two-order elimination above reduces the product to the one at depth \(d-1\), times a nonzero scalar independent of the walking data and label. At odd \(q\) the same argument uses just \(x,y\). This uses multilinearity in determinant columns only.

Rescale the fibre sum separately for each choice of marks. At depth one sum over the two orderings of the slopes at each node, then over the two orderings of the basis marks. Each summation is the consecutive-minor contraction. Its scalar is fixed and nonzero. The two even flags are already bare. Thus the trace image in weight three contains \(A^3\). Multiplication by a bare pair gives a weight-four function with fibre sum \(A^4\), also for a trivial kernel. Take such functions on the two one-prime covers. On the joint cover their product \(E\) satisfies
\[
                     \sum_{(x,y)\in X\times Y} E(z,x,y)=A(z)^8 .
\]
Here \(z\) includes both residue labels as well as the walking data. No trace over a residual simple group enters this calculation.

For a fixed \(z\) with \(A(z)\ne0\), all values on the entire fibre can be prescribed in weight eight if the space is stable under deck translations. Indeed convolution by this restriction of \(E\) has no nonzero kernel. A nonzero kernel would be a nontrivial vector space stable under left translations by a finite two-group. Its cardinality is even, and orbit counting would give a nonzero fixed point besides zero. A nonzero constant is excluded by the displayed sum. This proves surjectivity by equal dimensions. The convolution selects sections by linear combinations of translates and is independent of the physical circuit.

\section{Simultaneous image tests and recovery}
\subsection{A common pivot}\label{sec:8}

The fifth direction acts on the left and commutes with the four right directions. Its list of matching labels \(s_a\) has the same image \(\bar s_a\) in the fixed quotient \(J\) for every pair of depths. This is the list from the chosen chart in \hyperref[sec:6]{\S\ref*{sec:6}}. Let \(P\) denote the kernel of the projection to \(J\).

Choose two evaluation matrices with widths \(b_0,b_1\), using distinct points at the rows of the fifth direction. Choose disjoint row sets \(I_0,I_1\) of the corresponding sizes, leaving a free row \(t\). The left differential has entries from the first matrix acting by the identity and from the second matrix acting by \(s_a\) in row \(a\). Scale the second group of entries on \(I_0\) by the same unit \(u\). A single \(u\) makes the selected square invertible simultaneously on all finite coefficient modules, independent of depth.

First work on the left regular functions on \(J\). At \(u=0\) the square is block triangular. Its two diagonal blocks are invertible evaluation minors, with one invertible action per row on the second. Write the square as \(A+uB\). Each bad nonzero \(u\) supplies a distinct eigenvalue \(-1/u\) of \(A^{-1}B\). Thus
\[
                 |K|-1>(b_0+b_1)|J|
\]
suffices. A single finite extension of the binary field can contain the finite list of constituent fields and also satisfy the evaluation and size requirements. Take an extension degree divisible by all their binary dimensions and increase it by a fixed multiple if needed.

If the selected square on a module upstairs had nonzero kernel, evaluating a suitable linear form on inverse translates would give a nonzero kernel vector on regular functions upstairs. Right translation by \(P\) preserves that kernel. Its cardinality is even, and orbit counting gives a nonzero \(P\)-fixed kernel vector. It descends to the regular functions on \(J\), which is impossible. This uses invariance on the regular functions only.

Write \(L\) for the row map, \(I=I_0\cup I_1\) for the selected rows. The operation
\[
                 v\longmapsto v-L L_I^{-1} v_I
\]
annihilates the image of \(L\), fixes lists supported off \(I\), and commutes with equivariant linear maps. Consider a common source complex \(C\), targets \(M_i\) and degree-\(k_i\) maps \(f_i\). Add the left direction to each and form the triangular differential with off-diagonal column \((f_i)_i\). To test a tuple of target classes \(y_i\), insert the representatives together in the single unselected row \(t\), with zero source component, and test for a boundary. A primitive has closed source. Apply the displayed elimination to the edge equations and inspect \(t\). The result is a single closed source \(p\) of degree zero with \(y_i=H(f_i)p\) for every \(i\). Conversely put such a \(p\) and the boundary witnesses at \(t\) to obtain a primitive. Only insertion into \(t\) is a physical map in this argument.

In the four-direction application \(k_i=2\), so the suspended source data lie in degree two and the suspended targets in degree three of five. The estimates in~\hyperref[sec:23]{\ref*{sec:23}}-\hyperref[sec:26]{\ref*{sec:26}} supply recovery for both orientations of the triangular system. The pivot inverse certifies the image equation. Only the sparse insertion acts on the physical registers.

\subsection{Recovery of the binary phase reference}\label{sec:9}

Let \(I\) be the product of the two deck address sets and put \(n_0=|I|\). The two successive phase preparations, first at the lower non-real level and then at the level of \(T\), use one binary plane. All positions in the plane, including the positions off the root row, take part in the test.

\paragraph{The character on the raw fibre.} Write \(V\) for the raw binary coordinates, \(\delta\) for their checks, \(e\) for the selected evaluation into \(\mathbb F_2^I\). Suppose that for each \(i\) there is a linear test \(T_i(v)\in\ker\delta\) with
\[
                 eT_i(v)=v_i\,{\bf e}_i .
\]
For each raw coordinate \(a\) the entire list \(T_i(v)_a\) must depend on at most \(d_0\) common binary data about \(v\), with \(d_0\) fixed. For the scalar application take the section lifting \(v\), multiply it by the lift of the unit vector at \(i\), and at the selected fibre apply a binary functional taking \(1\) to \(1\). The common data are the first lift at a single vertex. This construction requires multiplication into the actual output profile, the ordinary evaluation at that fibre and bounded charts.

On a term with true differential \(\delta o\), write \(b\) for the computational read and \(h\) for the Fourier read. The carrier needed in this step records \(e(z+o)\) for \(\delta z=\delta o\), up to an outside factor. After the raw addition and the two reads the matrix entry at output \(y\), input \(u\), is
\[
   2^{-|V|}\!\!\sum_{\substack{\delta z=\delta o,\ u+ez=b\\ e(z+o)=y}}
                      (-1)^{h\cdot z}.
\]
Translate this fibre by \(o\) and by a linear lift of \(y\) made from the tests. The sum on \(\ker\delta\cap\ker e\) vanishes unless \(h\) restricts on \(\ker\delta\) to a character \(x\cdot e\). Thus the map is a scalar times \(Z^x X^{b+eo}\). This equality includes the zero branch. No observation of the true origin \(o\) is required.

\paragraph{Finding the diagonal.} From the observed Fourier word \(\hat h\) form the binary matrix \(B\) by \((Bv)_i=\hat h\cdot T_i(v)\). On a contributing term \(B=\operatorname{diag}(x)+E\). The map \(E\) factors as a function through at most \(d_0|\hat h+h|\) binary data. For each \(i\), simultaneously test the feasibility of
\[
 v_i=(Bv)_i=1,\qquad v_j=(Bv)_j=0\quad(j<i).
\]
Set the output bit to one exactly on feasibility. At false positives the vectors \(Ev\) from witnesses have distinct first nonzero coordinates. At false negatives the corresponding columns of \(E\) are independent. Indeed, a nonempty sum of these columns equal to zero would give a witness at its first index. Each independent family gives at most \(d_0|\hat h+h|\) vectors by counting distinct images of its binary combinations. Hence the total error is bounded by twice this number. The bound is independent of the support of the errors.

For a budget \(p\), suppose the three observed strings differ from the true differential, computational read and Fourier read by at most \(ap\) each. Let the repaired differential have a lifting discrepancy at most \(Uap\) and let \(e\) have spread \(D\). Choose \(o\) retrospectively within that discrepancy of the controller's answer. The same observed correction on every term leaves a Pauli of weight at most
\[
                     H p,\qquad H=a+D U a+2ad_0 .
\]
For this step \(N\le K n_0\), \(N<(\mathrm{bad}+1)\ell\), \(a\ell\le C\), \(2HK<C\) and \(pC\le N\) suffice. These inequalities give both the repair promise and \(2Hp<n_0\).

\paragraph{Purification without independent errors.} Write \(\omega_j=\exp(2\pi i/2^j)\), \(F\) for the binary Fourier matrix. The reference and all its sign variants are the columns of
\[
                   \operatorname{diag}(\omega_{j+1}^{-|y|}) F .
\]
On column \(b\), multiplying by \(\omega_j^{|c y|}\) and then adding \(c\) has eigenvalue \(\omega_{j+1}^{|c|}(-1)^{c\cdot b}\). Here \(cy\) is entrywise multiplication. For a permutation \(g\) apply this controlled operation at all sources, transport the controls, apply the inverse at all destinations, and return the controls. The phases of equal Hamming weight cancel. Preparing the controls in plus and reading in the Fourier basis measures exactly \(b+b\circ g\). Both operations use every position once, so fixed points, two-cycles and intersecting directed paths cause no exceptional cases.

Use the installed generators on both axes, one permutation per test. The kernel of all differences consists of the two constant words by connectivity. A fixed linear solution followed by a majority choice recovers every sign word of weight less than \(n_0/2\). A Pauli supported on \(S\) acting on the reference has zero coefficient at every sign word with a nonzero coordinate outside \(S\), by orthogonality there. Consequently on an arbitrary coherent sum of the allowed terms, every observed comparison record followed by its sign correction gives the original reference tensored with an outside coefficient. This is an unnormalized operator statement. The coefficient may be zero. On the clean reference the same controlled operation applies the desired rotation to an arbitrary mask at the root.

This estimate assumes the carrier, the three report bounds and the protected lower-level operations, transport and reads. The raw carrier measurement may be faulty.

\subsection{Syndromes on the suspended image}\label{sec:10}

Count the bit and phase sectors separately. A Pauli translate has size at most twice its occupied-site weight in this convention. Replacing either component modulo its own stabilizers changes only the outside phase.

\paragraph{One sector.} For a binary check \(M\) and its stabilizer space \(S\) the contract at radius \(r_0\) is a family of responses \(v_b\), \(b\ge1\). For \(|x|+|e|\le r_0\) put \(v=v_b(Mx+e)\). Require
\[
       |v|\le C(|x|+|e|), \qquad
       x+v+z\in S,\qquad b|z|\le |x|+bC|e|
\]
for some \(z\). The radius and \(C\) must work for all \(b\). The response may take longer for larger \(b\). The assertion for \(b>r_0\) gives \(|z|\le C|e|\) by integrality when classical time is free.

Let a sweep score \(s\) count nonzero faces. Assume \(s\le|\cdot|\le C_0 s\), and a report change of weight \(d\) increases the score by at most \(d\). Let \(g\) be a scaled sum of initial possible gains. The required local inequalities are as follows.

\begin{itemize}
\item On a syndrome with a small preimage, \(s\le g\). A change of weight \(d\) decreases \(g\) by at most \(Hd\).
\item A sweep starting on any report with score \(s_i\) and ending with score \(s_{i+1}\) satisfies \(g_i\le G(s_i-s_{i+1})\). Its flip has weight at most \(C_0(s_i-s_{i+1})\).

\end{itemize}
In particular the entire sum of flip weights is at most \(C_0s_0\). A sufficiently small initial ball ensures a small preimage of the true syndrome after exactly the flips chosen by the processor on the perturbed one. The difference of the two syndromes remains \(e\). Consequently
\[
        s_i+Gs_{i+1}\le Gs_i+(H+1)|e|,\qquad
        (n+G)s_n\le Gs_0+n(H+1)|e|.
\]
The second inequality uses monotonicity and summation. With exact inputs, \(G\) sweeps halve the score. Restarting gives an exact short filling after logarithmically many sweeps even when the output is in top degree. With errors, use the second inequality with \(n=b C_0^2 G(D+1)\), where \(D\) bounds the spread of \(M\). Fill the true remaining syndrome using the short-preimage result on the preimage \(x+v\). The initial word, total flip and filling add to a small cycle, hence to a stabilizer by distance. The error coefficient can be taken to be \(1+C_0^2(H+1)+C_0\), independent of \(b\). This route also works on a degree-one input where unrestricted filling at the dual endpoint would be unjustified.

To change presentations use sparse maps \(i,j,p,h\) with \(jN=Mi\), \(pS\subseteq T\), \(x+pix+hNx\in T\). Supply the controller with \(p v_{bD^2}(jq)+hq\) at report \(q\), where \(D\ge1\) dominates these spreads and that of \(N\). The output representative is \(pz+he\). Shrink the radius by the input spread. This implements the homotopy comparison of the transpose in the response calculation.

\paragraph{A triangular pair.} Write the two arrows starting and ending at the data degree as
\[
  (a,b)\longmapsto(Ha,Kb+ta),\qquad
  (x,y)\longmapsto(Mx,Ny+gx),\qquad gH=Nt .
\]
One may group all the target summands in the second component. In the transpose switch the two components. Suppose the separate systems have linear fillings for small cycles at the required internal degrees. For a small joint cycle first solve \(Ha=x\), then \(Kb=y+ta\). The second right-hand side is a small cycle. This proves distance and linear filling on the small ball. For larger attainable syndromes the length bound gives a linear bound on the weight of any preimage.

For the promised decoder at either required arrow, solve the first report \(Mx\) using its short routine, obtaining \(v\). Fill the small cycle \(x+v=Ha\) in the proof. The computed second report is \(Ny+gx+gv=N(y+ta)\), so the second short routine applies. This construction only fills a cycle at the input of the arrow. It permits the second arrow to end in top degree.

For a noisy tuple use the same order. In the first component obtain \(x+v+z=Ha\). The second report after adding \(gv\) is \(N(y+ta)+gz+e_2\). The shift by \((Ha,ta)\) is a joint shift. The output representative is therefore \((z,q)\), with \(q\) supplied by the second contract. Neither \(a\) nor \(z\) was used to compute the correction.

Suppose \(u\) is the first residual, \(v'\) the input size for the second calculation, \(w\) its residual and \(h_0\) the error. Assume
\[
 i u\le x+i A h_0,\quad v'\le y+B x+B h_0,\quad
 j w\le v'+j K(Du+E h_0).
\]
Here \(x,y\) denote the incoming sizes. To contract by \(1/b\), choose \(i=2b(1+KD)\), \(j=2b(1+B)\). Direct addition gives
\[
 b(u+w+Fh_0)\le x+y+b\big((1+KD)A+B+KE+F\big)h_0 .
\]
In the triangular case \(B\) bounds the contribution of \(ta\) and \(D\) the spread of \(g\). All are fixed independently of \(b\). This proves the response contract on the triangular system from the component contracts. No conditioning of the class map enters the estimates.

\section{Products of sections and local tests}
\subsection{A vanishing section and recovery of the product}\label{sec:12}
The support of a product syndrome is measured on a cover whose degree grows with \(L\) and \(r\). The coefficients of its tests belong to the fixed residue cover. Related product estimates occur in~\cite{GJcode} and~\cite[Lem.~10]{KP}.

All sums over a fibre are unnormalized. Work over a finite field \(K\) of characteristic two and view the section spaces as binary spaces as needed.

\paragraph{Separation.} Let \(Z\) index the tops downstairs, \(H\) the joint deck, and \(S_j\subset K^{Z\times H}\) the scalar sections at weight \(j\). Require multiplication of sections and absence of zero divisors for products of total weight at most 40. Let \(a\) be the empty pair of weight one from \hyperref[sec:7]{\S\ref*{sec:7}}, nonzero somewhere. On every fibre with \(a(z)\ne0\), weight eight prescribes arbitrary values. Take a fixed finite list of binary linear forms \(b_i\) on \(K^Z\). Require that they distinguish every nonzero fibre sum of a weight-40 section from zero. Write
\[
                A_i(F)=b_i\left(z\mapsto\sum_{\eta\in H} F(z,\eta)\right).
\]
In the geometric application these forms must be realized by actual fixed pairs of class representatives, including field multiples for binary tests.

For each nonzero \(X\in S_{32}\), there are \(M\in S_8\) and \(i\) with \(A_i(MX)=1\). Indeed \(a^8X\ne0\), and at a nonzero position one may prescribe a single delta on its fibre. The resulting sum is nonzero. The values on the other fibres are unrestricted. Padding \(X\) with \(a^8\) or \(a^{16}\) proves by binary duality that both maps
\[
 (S_{24})^{\{i\}}\longrightarrow S_{16}^*,
 \qquad (S_{16})^{\{i\}}\longrightarrow S_{24}^*,
 \qquad (R_i)\longmapsto\left[X\mapsto\sum_i A_i(R_i X)\right]
\]
are onto. Denote them by \(E\) and \(B\), respectively.

\paragraph{Common error locator.} Let \(T\) denote the binary chart encoding of the first tuple space and let \({\rm im}\,T=\ker\delta\). Each raw coordinate has a view of at most \(d\) binary entries on \(S_8\). A zero view of \(P\) makes that coordinate of \(T(e_i P L M)\) vanish for every \(i,L,M\), where \(e_i\) inserts one component. Suppose a true read \(h\) satisfies
\[
                  h\cdot T(R)=E(R)(X)
                       \quad\text{for every }R .
\]
Only \(\hat h=h+e\) is available. If \(d|e|<|H|\), there is a nonzero \(W\in S_8\) with zero views at all erroneous coordinates. Indeed one good fibre gives binary dimension at least \(|H|\).

Solve the homogeneous binary system in \(P\in S_8,\,Y\in S_{24}\)
\[
       \hat h\cdot T(e_i P L M)=A_i(L M Y)
                        \qquad (i,\ L,M\in S_8).
\]
Testing \(L,M\) on bases suffices. The pair \((W,WX)\) is a solution. For every solution, set \(L=W\) in the tests. The error still vanishes, giving \(A_i(M W(Y-PX))=0\) for every \(i,M\). Separation at weight 32 gives \(W(Y-PX)=0\), hence \(Y=PX\). Select a solution with \(P\ne0\) and solve for the unique \(X\), with a total fallback on invalid data. Neither \(W\) nor its zero set is needed by the processor. The detection hypothesis concerns only the fixed residue cover.

\paragraph{Fourier read and centering.} Let \(J\) be the shift space of the output register, \(N\) a binary placement of \(S_{16}\), and \(U\) the sparse raw addition. Assume \(U(\ker\delta)\perp J\) and
\[
                   NX\cdot U T(R)=E(R)(X).
\]
These imply injectivity of \(N\) modulo \(J\). Prepare the Fourier transform of the uniform vector on \(J+N S_{16}\). The raw register starts uniform, is read at differential \(\delta o\), controls addition by \(Uz\) and the sign \((-1)^{g(z)}\), and is read in Fourier at \(h\). Here \(z\) is the raw computational word. For each retained input basis pair the form \(g\) is linear in \(z\) and agrees with \(E(R)(X)\) on \(z=T(R)\), where \(X\) is the product of the two logical sections.

First undo the addition and sign at a true origin \(o\). Transform the survivor by Fourier. At a coordinate \(y\) of the uniform image the remaining sum is, up to a common scalar,
\[
          \sum_{z\in\ker\delta}(-1)^{h\cdot z+(NX+y)\cdot Uz}.
\]
It vanishes unless \(h\) reads some \(X'\) and \(y\in J+N(X+X')\). On this entire coset it equals \(|\ker\delta|\). The shift by \(N\,{\rm decode}(\hat h)\) therefore gives the CSS encoding of \(X\) times a single scalar. If \(h\) reads no label, the whole matrix is zero. No probability was divided out.

For the computational report \(s\), let the actual answer be \(o+u\) with \(\delta o\) the true value and \(|u|\le U_0|s+\delta o|\). The choice of \(o,u\) precedes the input labels. Relative to the true centering there is an output phase Pauli with mask \(Uu\), the constant sign from commuting this phase through the final shift, and a sign \((-1)^{g(u)}\) on the retained coordinates. If each column of \(U\) has weight at most \(D\) and the sign at each raw bit depends on at most \(D\) retained bits, every term of the binary Fourier expansion has total error weight at most \(2D|u|\). To see this, pair inputs differing at any unused bit with a nonzero proposed frequency there. The coefficients cancel in pairs.

Thus for installed width \(n\le k|H|\), \(n<(\rho+1)\ell\) where \(\rho\) is the admitted report radius, both reports may incur \(ap\) discrepancies each under \(pC\le n\) if \(a\ell\le C\) and \(adk<C\). This allows all faults at the same tuple. The outside coefficients, possibly entangled with spectators, can be inserted after the support bound. The observed pair is common to the whole sum.

\paragraph{Using and erasing the product.} Choose a binary form \(\lambda:K\to\mathbb F_2\) with \(\lambda(1)=1\). The second surjection realizes the sum of \(\lambda\) over any specified positions of the chosen fibre on weight 24. Couple the surviving product to the third lift by that cap, measure the survivor in Fourier, and use the first surjection to cancel the character on \(X\) from the measured physical coordinate. For independent binary lifts agreeing at the selected positions the resulting sign is precisely \((-1)^{\sum a_i b_i c_i}\) there. The remaining scalar is independent of all three inputs. Unselected positions were unrestricted.

The Fourier expansion bound accounts for the centering discrepancy. The maps in~\hyperref[sec:30]{\ref*{sec:30}}-\hyperref[sec:33]{\ref*{sec:33}} supply the physical maps, include faults in the coupling and feedback, and erase the product on the relevant translates.

\subsection{Tests on the residue cover}\label{sec:13}

The separation condition in \secl{12} involves sections on the moving cover. Summation along a fibre reduces the rank condition on the testing forms to one on the residue cover.

\subsubsection{Two types in a single direction}\label{sec:13.1}

Work first with either cover. Write \(T\) for its top cubes, \(G\) for its vertex labels of a fixed type, and \(A_i\) for the direction lists. Each parity string gives a bijection \(G\times\prod_i A_i\simeq T\). At a top use a single trivialization for the whole degree vector. At the type-\(t\) chart the row in direction \(i\), keeping the other letters fixed, consists of the words
\[
        a\longmapsto \left(\prod_j c_j(a)^{m_j}\right)p(z_a),
        \qquad \deg p\le m_i,\qquad c_j(a)\ne0 .
\]
Here the \(z_a\) are distinct affine coordinates obtained from the projective list with a denominator nonzero on the list. Its powers are absorbed in \(c_i\). The coefficients include all changes of frame at the top, even a change in direction \(j\ne i\) that depends on \(a\). Coordinates and factors may vary between lines. The factors are fixed before choosing the multidegree \(m\), so multiplication adds profiles. The length is \(n_i=(Q+1)e_i+2\), with \(e_i>0\). Scalar weight \(w\) uses \(m=2we_i\).

Set \(D=4\) for the installation. For this argument any positive number \(D\) of right directions works. A sufficient numerical condition is
\[
                   Q\ \ge\ 1522(2\cdot 2^D D+8D+1).
\]
For weight at most 40, if there is a nonzero sample on a line, at most \(1/(8D)\) of its samples vanish by the univariate root bound. Within a nonzero chart start at one such sample and refresh the coordinates successively at uniform random letters. At each refresh the chance of passing from nonzero to zero is at most \(1/(8D)\). Thus at least \(7/8\) of the chart survives. Equivalently one may average over all full tuples after each refresh. Exchanging a coordinate with a spare uniform letter preserves the sum.

Choose two types related by a flip in one walking direction. A top at either endpoint has the same value at the other. Let \(s\ge t\) be the counts of vertex labels with a nonzero chart at the two types, and \(N=|G|\). For a nonzero word \(s>0\) by the bijections. With the incidence walk directed from the larger type, at least \(7/8\) of the letters at each live vertex lead to a live vertex. The mean-zero norm bound \(1/8\) from \hyperref[sec:6]{\S\ref*{sec:6}} therefore gives
\[
                        7s/8\le st/N+\sqrt{st}/8 .
\]
It follows that \(t\ge 3N/4\). No other direction is needed for this mixing estimate. Hence every nonzero section in the range has support at least \(21|T|/32\) on actual tops. Any two such supports meet, proving the domain assertion used in \hyperref[sec:12]{\S\ref*{sec:12}}.

\subsubsection{Two lists of tests on the fixed residue}\label{sec:13.2}

Let \(I\) be the two low directions. At shift \(w\) use degrees \((1441+2w)e_i\) for \(i\in I\) and \((Q-1440+2w)e_i\) otherwise. Call the two lists \(V,W\). Both are spaces of arrays on the fixed tops.

\begin{itemize}
\item In \(V\) impose the high-direction lines at shift 0, for every parity chart.
\item In \(W\) impose the annihilators of the low-direction lines at shift 40, also for every chart. Here the annihilator of the product of disjoint line spaces is in the ordinary top dot product.

\end{itemize}
For each type and direction, the lines partition \(T\). At row degree \(m\), the rank per line is exactly \(m+1\) by the root bound. Thus a high line costs \(n_i-(m+1)\) and a low line costs \(m+1\). Either cost is at most \(1522e_i\). Summing codimensions over the \(2^D D\) families gives
\[
                  {\rm codim}\,V+{\rm codim}\,W\le |T|/2 .
\]
There is no independence assumption on tests from different lines.

A diagonal multiplier by \(F\) has rank exactly \(|{\rm supp}\,F|\). If \(F V\subset W^\perp\), its rank cannot exceed the displayed codimension sum. Indeed its restriction to \(V\) lands in a space of dimension \({\rm codim}\,W\), and the remaining columns cost at most \({\rm codim}\,V\). By \hyperref[sec:13.1]{\S\ref*{sec:13.1}} every nonzero weight-40 word thus has a test
\[
                         \lambda\left(\sum_t z(t)v(t)F(t)\right)=1
\]
for \(v\in V,z\in W\). Absorb a nonzero field multiple into \(v\) to make the contraction one before applying \(\lambda\). All these pairs form a fixed list.

On a covering chart the vertex label has a residue label and a fibre index. Assume the projection of tops and the row normalizations respect these coordinates. A fibre over a fixed top may be reindexed by a permutation depending on that top. The unnormalized sum of any upper word still obeys each line condition below. For a fixed line sum the lifted lines with all possible vertex indices. At each position these enumerate each lift exactly once by the chart bijections. Conversely the constant pull of each legal line is legal. In particular the fixed list supplies exactly the detection assumption of \hyperref[sec:12]{\S\ref*{sec:12}}. Nothing is divided by the fibre order.

\subsubsection{Descent of the tests}\label{sec:13.3}

Use the unreduced complex. Write \(x(J,t)\) as an array on all tops, recording on each top its subface with active set \(J\) and endpoints given by \(t\) in the remaining directions. It ignores \(t|_J\). Impose the line tests in direction \(i\notin J\) at charts having the specified endpoint in \(i\). The identification with the geometric face spaces requires invariance of these tests under changes of other endpoints. The differential on the arrays is
\[
 (\delta x)(J,t)=\sum_{i\in J}
       \big(x(J-\{i\},t[i:=0])+x(J-\{i\},t[i:=1])\big).
\]
The two orders of distinct activations agree, and a repeated activation contributes zero. This gives \(\delta^2=0\). In degree zero a closed array is exactly one common top word satisfying the line tests. Equality of the two arrays at each flip suffices.

Put \(v\) at \(I\) with every passive parity and zero in all other components. It is legal by construction and closed because the endpoint values agree. Evaluate \(z\) at \(I\) at one specified passive parity only. It kills every incoming boundary, separately at each endpoint, by the low-axis annihilator conditions. Using all passive parities could cancel the whole test. Pull these two arrays to the cover. The same proof applies to the first. For the second, sum a proposed incoming component over the fibre and use its downstairs line constraint. Multiplication by a scalar section is pointwise on tops, commutes with \(\delta\), and adds its weight to the shift. The value of the pulled test on the multiplied word is precisely the pairing in \hyperref[sec:13.2]{\S\ref*{sec:13.2}} on the fibre sum. In particular a nonzero value proves that the multiplied class is nonzero.

For cochain-level operations set \(t_J^\epsilon\) equal to \(t\) off \(J\) and to \(\epsilon\) on \(J\). Use
\[
               (x\smile y)(J,t)=
               \sum_{B\subseteq J}x(B,t_J^0)y(J-B,t_J^1).
\]
The degrees add. In the product rule for one direction the two middle terms are identical and cancel. Summing gives Leibniz. Thus cup with a fixed closed argument is a cochain map, and a dual cycle applied to the cup gives the reversed cochain map. This proves both statements on the unreduced spaces, without requiring a splitting compatible with multiplication.

\subsubsection{Binary projections}\label{sec:13.4}

Use one binary basis of \(K\) throughout and let \(d\) denote its dimension. For each cochain space take a basis of its binary dual from the individual bit projections in the top arrays. Such a basis exists because those projections separate points. Thus a physical bit is exactly a named bit of one top sample. A raw word, including a word outside the cycles, expands uniquely to a legal cochain in this presentation. In degree zero the kernel of the binary differential consists exactly of section words, by \hyperref[sec:13.3]{\S\ref*{sec:13.3}}. A bad bit in the locator calculation costs at most the \(d\) coordinates of the sample at that top. Applying a zero sample of \(W\) kills the desired coordinate in every product containing \(W\). This supplies the chart condition of \hyperref[sec:12]{\S\ref*{sec:12}}.

A decomposition of the cochain space as a direct sum on disjoint blocks of bounded size gives a local expansion of words in the basis of cochains. A basis selected as above then restricts to a basis on each block. Independence and spanning follow by extending vectors by zero on all other blocks.

For \(i=(v_i,z_i)\) use a copy of the complex at shift 24. With \(D_{24}\) the outgoing differential at \(|I|\), use
\[
 J=\left(\bigoplus_i\ker D_{24}\right)^\perp,
 \qquad (NX)_i(y)=\lambda\, z_i(X y).
\]
Here \(z_i\) denotes the single-parity functional, pullbacks are implicit, and functionals are written in the dual bit coordinates. This definition keeps unused cohomology classes in the primal kernel. On arbitrary degree-zero words send \(r_i\) to \(r_i\smile v_i\). On section tuples the result is a cycle and its dot product with \(NX\) is \(E(R)(X)\), by the trace formula. These are precisely the two hypotheses on the product memory in \hyperref[sec:12]{\S\ref*{sec:12}}.

More generally take a primal input \(x_i=fv_i+\delta w_i\) at shift \(p\). At shift \(p+m\) take a dual word \(y_i\) equal to the functional \(y\mapsto\lambda z_i(g y)\) modulo the annihilator of all cycles. Write \(n\) for the weight of \(g\) and assume \(p+m+n=40\). The form on arbitrary raw words
\[
                   r\longmapsto\sum_i y_i\cdot(r_i\smile x_i)
\]
is binary linear. For section tuples \(R\) its value is \(\sum_i A_i(R_i f g)\). Indeed \(R_i x_i\) is closed, and \(g R_i\delta w_i=\delta(gR_i w_i)\) dies at the test. This argument uses neither a controller-selected lift nor a preferred representative of the two inputs. It supplies the phase on the raw register for \((p,m,n)=(8,24,8)\), and the cap with one fresh factor and the product survivor for \((8,16,16)\).

\subsubsection{Restriction to the binary plane}\label{sec:13.5}

Keep all field values on the specified fibre until the full-field trilinear sign is available. Given that sign and addition, the two first factors can be copies. On addresses \(j\) this gives the sign with exponent \(\sum_j\lambda(x_j^2 y_j)\). Combining it with the bilinear sign tests \(\sum_j\lambda((x_j^2+x_j)y_j)\). If some \(x_j^2+x_j\) is nonzero, use its inverse at that address and zero elsewhere. The test is then one. Hence vanishing against all field words means precisely that every \(x_j\) is binary. This order avoids a separate scalar-twisted placement for the Frobenius map. It requires ordinary full-field placement and addition before the restriction, as well as preparation of the hidden kernels. Sections~\hyperref[sec:27]{\ref*{sec:27}}-\hyperref[sec:35]{\ref*{sec:35}} construct these operations on the installed registers.

\subsection{Face coordinates and incidence bounds}\label{sec:14}

Locality of the expansion in \secl{13.4} is a statement about all input words, including those of nonzero syndrome.

\subsubsection{Evaluation of a face at an incident top}\label{sec:14.1}

Write a corner as \((t,g,x)\), with parity \(t\), label \(g\) and one letter \(x_i\) in each active direction. A change at \(i\) toggles \(t_i\), takes the indicated step at \(g\), and transports every letter through \(x_i\), including reversal at \(i\). The step may depend on all of \(t\). By the inverse and square identities of \hyperref[sec:6]{\S\ref*{sec:6}}, including those for transverse letters, each change is an involution and distinct changes commute. Setting all active bits to zero names the unpointed face. The result is unchanged under any active change. Conversely the face and any assignment of the active bits specify a unique corner.

For the top charts take \(G\times\prod_i A_i\) in the all-zero parity as the top set. Moving a corner of parity \(t\) to zero gives a bijection from that chart to the top set, since restoring \(t\) gives its inverse. To take a lower face of active set \(I\), read the top at the desired parity, forget all letters off \(I\), and pass to the face. Two choices under the same top name the same lower face exactly when the parities off \(I\) agree. One direction follows by moving on \(I\), the converse by invariance of the other bits. This argument only compares positions inside one top. Different tops can share multiple faces.

On a walking line of direction \(i\) the corners differ at most in their \(i\)-letter, before any move. Forget \(i\). The other data still coincide after setting all the other bits to arbitrary prescribed values. Hence on a line with chart parity \(p_i=t_i\), the face read at \((I,t)\) is constant as long as \(i\notin I\). It follows that masking an unreduced cochain by any subset of faces preserves every defining constraint. Within each tested line the mask is all zero or all one. This proves the direct sum statement needed for systematic coordinates, even before comparing the polynomial descriptions at different corners.

\subsubsection{A common incidence bound}\label{sec:14.2}

Use the vertex label of the zero-active corner as the address of a face. This address need not distinguish faces. Put \(A=\prod A_i\) for the letter tuples, write \(a=|A|\) and take
\[
               b=2^{2D} a,\qquad h=b d,\qquad M=b h.
\]
At a fixed address the tuple consisting of the active set, the full parity of the sample, all the letters at the zero-active corner, and the field bit index determines the projected bit. Thus at most \(h\) selected bits in any one memory use this address. The entire memory uses at most \(h|G|\) bits. Two labels are adjacent for this count if they occur at corners of a common top. This symmetric relation includes self-incidence and has at most \(b\) neighbours per label, by specifying the two parities and the letters at the first one.

For a fixed output bit, at most \(M\) input bits can occur in the differential. Indeed its top sample uses just the two endpoint arrays for each activation, each expanded from its own face. The same count applies to either argument of a cup at the output bit. The union is bounded by the number of bits at all neighbouring addresses, regardless of how many of the samples are equal. Symmetry bounds propagation from one input bit to outputs as well.

For a single raw control in the phase of \hyperref[sec:13.4]{\S\ref*{sec:13.4}} at most \(M\) dot product terms can survive. Each uses one dual bit and depends on at most \(M\) primal bits. Hence \(M^2+M\) bounds both the raw addition spread and the number of continuing inputs touched by the sign. The copies indexed by the fixed pair list use disjoint wires, so the same bound works after batching. All these constants are independent of the stationary depths.

\subsubsection{Projection of the labels}\label{sec:14.3}

Keep the first four primes for the right system and set the omitted parity to zero. Both the involution and the square restrict because toggling any retained bit commutes with that inclusion. The product of the two projective groups is the vertex group, with vertex chart \(g\mapsto(\bar g,\eta)\) of \hyperref[sec:6]{\S\ref*{sec:6}}. Left multiplication by an element of the joint kernel changes only \(\eta\), by left multiplication. Take the step downstairs to be right multiplication by the residue of the actual step at each parity. This preserves all square identities, with unchanged letters.

Projection now commutes with every step and hence every chart map. The top projection is the product projection when tops are named in the zero corner. Reading at another parity can permute the fibre, as allowed in \hyperref[sec:13.2]{\S\ref*{sec:13.2}}. For the walk, pulling a mean-zero test from the residue to all lifts multiplies both sums of squares by the common fibre size. The incidence sum commutes with pullback. This proves the required norm estimate on the residue without an additional walk input. Finally the factors and evaluations of \hyperref[sec:13.1]{\S\ref*{sec:13.1}} ignore the label. Therefore arbitrary left translations on the cover preserve the section spaces. This includes exactly the translations used to obtain arbitrary prescribed values from the joint trace.

\subsection{Endpoint coordinates for scalar memories}\label{sec:15}

For the marks of \hyperref[sec:13]{\S\ref*{sec:13}}, scalar transport depends only on the residues at the walking primes. The stationary flags depend on the full local rings.

\subsubsection{Two vectors per letter}\label{sec:15.1}

Fix a walking prime \(p_i\) with residue field \(F_i\), and write \(|F_i|=q_i^2\), \(q_i=2^{d_i}\). Against this prime each letter of colour \(i\) has a nonzero singular reduction \(A\). Write
\[
  A=v w^{\mathsf t}J,\qquad J=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The two-vector representation exists for any prescribed nonzero vector \(v\) of the image line. The second vector \(w\) is unique. Replacing \(v\) by \(s v\) replaces \(w\) by \(s^{-1}w\). Taking the adjugate interchanges the two vectors, since the characteristic is two.

Normalize a letter of another colour \(j\) in \(F_i\) by dividing by \(\sqrt{p_j}\). This is unambiguous since Frobenius is bijective there. In a square \(BD=AC\), let \(b,c\) be the normalized reductions of \(B,C\), respectively. The factorization of \(D=b^{-1}A c\) has vectors
\[
                         b^{-1}v,\quad c^{-1}w .
\]
Indeed \(Jc=c^{-\mathsf t}J\). This formula commutes with switching the endpoint, including the scale. Two transverse changes agree around a square by taking adjugates of the normalized matrix identity at the third prime. Applying a change and its reverse gives the identity. Equality of the letter and the first vector determines the full pair, so these checks give all the decorated square laws.

Choose representatives \((1,x)\) and \((0,1)\) at the zero corner. Lift any tuple there by the unique factorization with those first vectors and transport to the prescribed corner. The decorated and undecorated corner maps commute with forgetting the two vectors. Therefore this procedure assigns representatives at every corner of every top and satisfies the stated transport rules. The representatives are independent of the vertex label.

\subsubsection{A common finite grid}\label{sec:15.2}

Let \(Q=2^\nu\) and write \(d_i=\nu j_i\), where \(j_i\) is odd. Put
\[
           e_i=\frac{q_i^2-1}{Q+1}.
\]
Then \(Q+1\) divides \(q_i+1\). For any multiple \(m_i\) of \(e_i\) and \(s\in F_i^\times\),
\[
                          s^{m_i}=(s^{-q_i})^{m_i}.
\]
Use a fixed embedding of \(F_i\) at bit zero and precompose with \(q_i\)-Frobenius at bit one. Hence the change of scale for the first vector at one endpoint equals that for the second vector at the other endpoint after taking the required power.

Write \(N=|F_i|\). In a quadratic extension choose \(u^N\ne u\), possible by the root bound, and put \(c=u/(u^N+u)\). Then \(c^N=c+1\). Embed the whole quadratic extension into the common finite coefficient field \(K\). The following matrix, of determinant one, acts on the embedded first vector:
\[
         (d,n)^{\mathsf t} =
             \begin{pmatrix}c+1&1\\ c&1\end{pmatrix}v.
\]
For the standard representative \((1,x)\), the two entries are interchanged by \(N\)-Frobenius. At infinity both entries are one. Thus both are nonzero and \(z=n/d\) satisfies \(z^{N+1}=1\). Invertibility of the matrix makes this an injection of the projective line. These are all the \(N+1\) roots. Changing parity permutes the projective inputs and preserves this grid.

\subsubsection{Endpoint criterion}\label{sec:15.3}

For a tuple \(x\) in a fixed vertex chart and a profile \(m\), put
\[
                    D(x)=\prod_j d_j(x)^{m_j}.
\]
Here \(d_j(x)\) denotes the first matrix entry in \hyperref[sec:15.2]{\S\ref*{sec:15.2}}, distinct from the integer \(d_j\) specifying a field size. Test a line in direction \(i\) by asking for a polynomial \(P\) of degree at most \(m_i\) such that its top values are \(D(x)P(z_i(x))\). These are exactly the marks of \hyperref[sec:13.1]{\S\ref*{sec:13.1}}.

Change the vertex in direction \(k\ne i\). At slot \(i\) this applies one fixed invertible linear transformation to the two entries. Indeed the bare \(k\)-letter is held fixed on the line. The transformed homogeneous polynomial is obtained termwise by substituting the two linear forms into \(d^{m_i-a}n^a\), so the degree bound persists. At the other slots the bare letters are fixed, but their representatives can vary. Compare each pair with the representatives at a single reference point of this line. For \(j\ne i,k\) the same fixed linear map is applied at both points. At \(j=k\) the vectors are interchanged and the embedding is changed. The power identity in \hyperref[sec:15.2]{\S\ref*{sec:15.2}} makes the two scale ratios agree. All factors off the varying axis therefore contribute just one constant to the changed polynomial.

Starting at any parity, toggle the other nonzero bits until they are all zero. Reversing these steps proves that it suffices to test the two types \(0\) and \(\mathbf 1_i\) for each \(i\). In particular the opposite-flag calculation requires only the one opposite chart, even when the final section is required on all corners.

For recovery use the simultaneous change of entries
\[
                      h(x)\longmapsto
                h(x)\frac{\prod_j z_j(x)}{D(x)} .
\]
This is an invertible pointwise scaling. On every tested \(i\)-line the resulting word is exactly of the form \(z_i P(z_i)\), with the other grid coordinates constant. Division recovers the original test. The factor \(z_i\) removes the constant mode, which will give the primal moment conditions. This single normalization works for every subset of directions tested at the given corner.

\section{Filling bounds for the differential and its transpose}\label{sec:16}
Cubical expansion gives estimates on both cycles and cocycles~\cite{DLV}. Gay and Granha Jeronimo~\cite[Thm.~4.12]{GJcode} allow unequal directional degrees. On a fixed array the two recovery procedures use a matrix and its transpose in paired face coordinates.
Fix the walking places and the two tower depths. Let \(G\) be the entire group of moving vertex labels, including its fixed residue. Set \(d=4\) on the right and \(d=5\) after suspension. There is a constant \(C\), independent of both tower depths, with the following properties in the coefficient field.

\begin{itemize}
\item In cochain degree \(j<d\), a cycle supported on at most \(|G|/C\) faces is a boundary with a preimage of size at most \(C\) times its support. In degree zero this says that the cycle vanishes.
\item For an attainable syndrome in degree \(j+1<d\), there is a filling of support at most \(C\) times the syndrome support. Into degree \(d\) this estimate holds with the promise that some preimage has support at most \(|G|/C\).

\end{itemize}
The transpose uses reversed degrees and the transfer in \hyperref[sec:16.4]{\S\ref*{sec:16.4}}. Support here counts nonzero face blocks. Each block has bounded dimension over a fixed field. The selector is a finite minimization, with no bound on its classical running time or radius of influence.

\subsection{Paired coordinates}\label{sec:16.1}

Let \(I\) be the active directions of a face and \(t\) its bits off \(I\). Write the face value as a function on the containing tops, extended by zero to all other tops. For every \(i\notin I\) impose the test of \hyperref[sec:15]{\S\ref*{sec:15}} with bit \(t_i\). Toggling bits other than \(i\) preserves this test. Moreover an entire test line lies over one \(I\)-face at the specified inactive bits. To see this, forget the varying letter at its common endpoint and then forget the remaining unwanted directions. Thus cutting to any single face preserves the tests. Restriction to a larger face keeps precisely the tops containing the larger face.

Choose a basis in each of these spaces. To read a vector \(x\) of basis coefficients at \((I,t,z)\), take the unique \(I\)-face with those inactive bits under the top \(z\) and evaluate its function there. Conversely cut the \((I,t)\) array to each face. The two maps are inverse on the admissible arrays, including arrays with nonzero syndrome. Adding the two restrictions in each active direction becomes the differential of \hyperref[sec:13]{\S\ref*{sec:13}}. The choice of basis can be changed independently on each face.

In the suspension write an added letter as \(u\). At its zero endpoint the old top is unchanged. At its other endpoint the old top label is multiplied on the left by the step taking that endpoint back to parity zero. It commutes with every right step. Moving successively to parity zero therefore gives the very same old letters in the two descriptions. At each \(u\) the old tests are exactly the old tests on the corresponding slice, since left multiplication permutes the possible vertex labels. The added test, at each old top, applies to the list read after this endpoint translation. If the endpoint multiplier is \(a_b(u)\ne0\), include \(z_u/a_b(u)\) in the normalizing factor of \hyperref[sec:15]{\S\ref*{sec:15}}. The old normalizing factor is constant along this new line and cancels. Hence the new test is ordinary polynomial evaluation with multiplier \(a_b\). This holds for the particular multiplier selected by the pivot, with no extraction of a root.

In positive total degree \(j+1\) the two endpoint arrays \(X_b(u)\) have old degree \(j+1\), and the edge array \(Y(u)\) has old degree \(j\). The additional polynomial constraint is imposed only on the endpoint arrays. In the common top basis the differential is exactly
\[
  (X_0,X_1,Y)\longmapsto
  (\delta X_0,\delta X_1,X_0+X_1+\delta Y).
\]
The translation and multiplier enter when evaluating \(X_b\) from its polynomial coefficients. Applying either operation a second time in the differential would change the matrix.

\subsection{The two local tests}\label{sec:16.2}

Write \(q=2^\nu\), \(Q_i=|k_i|\), \(s_i=Q_i+1\), and \(v_i=\lfloor Q_i/(8q)\rfloor\). Write \(u_i=(Q_i-1)/(q+1)\). The arithmetic of the places gives \(Q_i=(q+1)u_i+1\). The only degree conditions needed here are
\[
              v_i\le m_i+1,\qquad v_i+m_i<s_i .
\]
Since \(v_i\le u_i\), all multiples \(m_i=b_i u_i\) with \(1\le b_i\le q\) work. This includes \(2j u_i\) for \(1\le j\le40\), and both \((1441+2j)u_i\) and \((q-1440+2j)u_i\) for \(0\le j\le40\). Use \(q\ge2^{18}\). The added axis uses \(m_i=\lfloor s_i/4\rfloor-1\), which satisfies both inequalities and leaves a spare row after choosing the square pivot.

In a corner the normalized line is \(zP(z)\) with \(\deg P\le m_i\). Its moment of order \(n<v_i\) is zero. The exponents \(n+1+a\) for \(0\le a\le m_i\) are strictly between zero and \(s_i\), and the grid consists of all \(s_i\)-th roots. To obtain the second local test, divide this displayed row by \(z\) before taking the annihilator. Every monomial \(z^n\) for \(n<v_i\) belongs to the resulting polynomial space, so the annihilator has the required zero moments too. This diagonal change acts on the table displaying the local spaces. It leaves the global incidence matrix fixed.

The tensor filling argument applies on a star after its active letters are fixed. It uses the same grids restricted to the remaining directions. In the notation of the grid estimate, the common partition bound is \(k=\operatorname{bins}(5,\nu)\), and one may take \(K_d=2^d k^d\) for the local filling factor. The five-place bound supplies both the required moment cutoff and \(s_i\le k(\ell+1)\) for the common interpolation parameter \(\ell\). The two tables give exactness below the top and the local filling bound for the ordinary row and the top kernel in \hyperref[sec:16.4]{\S\ref*{sec:16.4}}.

\subsection{Global selection from the corner estimates}\label{sec:16.3}

A flag specifies all bits, the current label in \(G\), and every letter. Count a nonzero \(J\)-face each time it occurs under a flag, and let \(W(x)\) be the sum over all \(J\) and flags. If \(B\) denotes the number of choices of bits and letters, then
\[
        |\operatorname{supp} x|\le W(x)\le B|\operatorname{supp} x| .
\]
An upper interval has at most \(A=2^d B\) faces. Call \(x\) minimal if subtracting the differential of any word on at most \(A\) faces does not lower \(W(x)\).

For a fixed set \(I\), sum the supported-face indicators over \(J\supseteq I\) and average the result over letters off \(I\). Denote this function on flags by \(h_I\). Cut \(x\) to the star of the specified \(I\)-face. Fill the differential of this cut inside the star. The difference from the cut is a local cycle, hence the differential of a word on at most \(A\) faces. Minimality bounds the mass of the cut by the mass of this filling. Comparing the two differentials shows that the bound on \(h_I\) is \(K_d\) times the corresponding conditional average of the syndrome count plus the following outside terms. For each \(i\), count supported \(J\) containing \(I\setminus\{i\}\) and missing \(i\) at the opposite corner in direction \(i\). When \(i\in I\), include the same count at the original corner.

Multiply by \(h_I\) and sum over flags. When \(i\in I\), the missing letter can be averaged out. The two terms together contribute at most \(2\sum h_{I\setminus\{i\}}^2\), by flip invariance and conditional averaging. When \(i\notin I\), the paired walk bound gives at most
\[
                W(x)^2/|G|+\rho\sum h_I^2 .
\]
A frozen spectator indexes separate copies of this inequality. Each moving component has at least \(|G|\) points, and the sum of the squared component masses is at most the square of their sum. Thus the mixing denominator is independent of the number of frozen coordinates. The syndrome term is at most \(2^d W(\delta x)\), since \(h_I\le 2^d\).

Set \(F=8(d+1)K_d\) and \(Y=W(x)^2/|G|+2^d W(\delta x)\). The choice of walking degrees ensures \(2K_d d\rho\le1\). Absorb the last energy term and induct on \(|I|\) to get \(\sum h_I^2\le F^{|I|+1}Y\). In degree \(j\), the functions at \(|I|=j\) are the original indicators. Summing their squares proves
\[
               W(x)\le L_d\left(W(x)^2/|G|+2^d W(\delta x)\right),
               \qquad L_d=2^d F^{d+1}.
\]
Thus for \(2L_d W(x)\le |G|\) the weight is at most \(2L_d 2^d W(\delta x)\).

For a small cycle \(x\), minimize \((A+1)W(x-\delta y)+|\operatorname{supp} y|\). An improvement of one occurrence by a permitted change would outweigh its entire support cost. The residual is therefore minimal and no larger in occurrence weight than \(x\). The estimate forces it to vanish and the objective bounds the size of \(y\). Apply this to a small attainable syndrome below the top. For a larger syndrome the total number of faces is already bounded by a constant times its support. For the last arrow instead choose a minimum-occurrence preimage of each attainable syndrome, fixing all ties in advance. Its weight is at most that of the promised witness. It is minimal and the same estimate applies. The selector sees only the syndrome.

\subsection{Transpose estimates}\label{sec:16.4}

Put a copy of coefficient \(i\) at each subface of its supporting face. Along the copy direction use the ordinary cubical coboundary. In the other direction use the transpose matrix restricted to the upper interval of the indexing face. The incidence rule makes these maps commute. In each copy column the interval contraction is exact above degree zero, where the closed lists are precisely the constant copies. In each upper interval the transpose is exact below the top by finite dimensional duality applied to the first table. At the top retain the kernel of the restricted transpose. This is exactly the row displayed by the second table in \hyperref[sec:16.2]{\S\ref*{sec:16.2}}, with the ordinary cubical coboundary on its indexing faces.

For an arrow from degree \(p+1\) down to \(p\), climb from the copied syndrome by alternating an upper-interval lift and a copy differential until the coefficient degree reaches \(d\). Fill in the top kernel and descend by the interval contraction. There are \(d-p-1\) climbing steps before the final lift. Each lift and contraction enlarges support by a bounded factor since it acts within one interval. The commuting squares make successive discrepancies closed, and reading a constant list returns the requested syndrome. For \(p>0\) the top-kernel filling is below its last degree, giving the unrestricted estimate. For distance, start with a small closed input at \(p>0\). Its obstruction in the top kernel is a small cycle of degree \(d-p\), hence a boundary by \hyperref[sec:16.3]{\S\ref*{sec:16.3}}. This gives exactness at small support.

For \(p=0\) the top-kernel filling reaches its last degree. Given a small preimage, copy it and carry its discrepancy along the climb. At each stage this is a preimage for the next discrepancy, with support charged to the original preimage by the two local fan bounds. Thus the last filling has a small witness. Only this existence argument uses that witness. The same descending algorithm uses the fixed selector of \hyperref[sec:16.3]{\S\ref*{sec:16.3}}. This distinction is essential for a corrupted measurement report.

\section{Endpoint coordinates and stationary sections}
\subsection{Complementary columns}\label{sec:17}

In the notation of \secl{7}, put \(S=T^2\). At one walking place let \(\pi\) be the binary polynomial of degree \(2d\), \(a_i=a^{2^i}\) its distinct roots in cyclic order and \(I,J\) complementary lists of indices. The letter at the old endpoint has matrix
\[
       W(X)=\begin{pmatrix}A&C\\X\bar C&\bar A\end{pmatrix},
       \quad V=\operatorname{adj} W,\quad WV=\pi\,1 .
\]
The bar squares the coefficients in the four-element field and fixes \(X\). Both diagonal entries are monic of degree \(d\) and both \(C,\bar C\) have degree less than \(d\). Use \(X=S\) on the two subsequences of even and odd entries. Row \(i\) of \(W(S)\) has last term \(x(i+2d)\) with coefficient one. The shifted orientation interchanges the two diagonal polynomials and interchanges \(C,\bar C\) while keeping the factor \(X\) in the lower left. Its rows obey the same rule, including at an odd stop.

Write \([a,v]\) for the simple column with initial pair \(v\). Factor \(W(a)=x y^{\mathsf T}\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\). Choose \(t\) with \(y_1t_2+y_2t_1=1\). Take \(p_i,q_i,r_i\) from \([a,y],[a,t],[a,x]\) respectively by raising entries to \(2^i\) and applying \(T\) once for odd \(i\). This operation commutes with \(W\) and \(V\). Thus \(W p_i=0,\ W q_i=r_i\). The initial wedge of \(p_i,q_i\) is \(b_i=1\) for even \(i\) and \(a_i\) for odd \(i\).

Let \(L\) consist of the remaining blocks, each at a node different from these \(a_i\). On \(L\) the determinant factor of applying \(P(S)\) is \(w(P)=\prod_z P(z)^{m_z}\), where \(m_z\) counts orders at \(z\). This follows from the strand recurrence in \hyperref[sec:7]{\S\ref*{sec:7}}. It remains true after a common operator commuting with \(S\), even when there are dependencies among the columns. Compute
\[
                   D(p_I,p_J,q_I,V L)
\]
in two orders. Keep the first \(2d\) rows and use the successive rows of \(W\) thereafter. This unit triangular row change gives
\[
            \gamma\, w(\pi) D(r_I,L),\qquad \gamma=D(p_I,p_J).
\]
Alternatively peel the pairs \(p_i,q_i\), \(i\in I\), by \hyperref[sec:7]{\S\ref*{sec:7}}. This gives \(C(w,b)D(p_J,V L)\), with
\[
 C(w,b)=\prod_{i\in I}\left(b_i w(X-a_i)\prod_{j\in J}(a_j-a_i)\right)
          \prod_{\{i,k\}\subset I}(a_i-a_k)^2.
\]
In particular, taking all indices in the first list and no other blocks shows \(\gamma\ne0\), since every factor of the peeled determinant is nonzero.

Write \(c_i=a_{i+1}\) for even \(i\) and \(c_i=1\) for odd \(i\). Cyclic permutation gives \(Tp_{i+1}=c_i p_i^2\) and \(p_{i+2}=p_i^4\) entrywise. Hence \(\gamma^4=\gamma\) and
\(\gamma D(Tp_I,Tp_J)=\gamma^3\prod_i c_i=\prod_i c_i\).
In the shifted computation the initial wedges are \(a_i b_i\). With a second list \(R\) of factor \(v\), multiplication now gives
\[
 D(r_I,L)D(Tr_I,TR)=
 \frac{C(w,b)C(v,ab)}{(\prod_i c_i)w(\pi)v(\pi)}
 D(p_J,VL)D(Tp_J,TVR).
\]
Every scalar outside the minors is independent of the letter and of the marks. This proves the identity also on the zero set of either walking minor.

\subsection{Degree bounds in the two charts}\label{sec:18}

Let \(q=2^\nu\), with \(q+1\mid2^d+1\), and put \(h=(2^d+1)/(q+1)\), \(g=(2^{2d}-1)/(q+1)\). For \(0\le i<d\) choose \(i+d\) if bit \(i\) of \(h-1\) is set and \(i\) otherwise. The selected list \(I\) has
\[
              \sum_{i\in I}2^i=(2^d-1)+(2^d-1)(h-1)=g .
\]
The complementary list \(J\) is exactly its half-turn. In the zero chart the old vector \(x\) has entries \(sP(z),sQ(z)\), with \(s\) the first encoded coordinate and \(P,Q\) of degree at most one, by the inverse of the fixed two-by-two chart matrix. Each selected column therefore contributes \(s^{2^i}\) and degree at most \(2^i\). In the other chart use the same argument on \(y^{2^d}\), the vector before the opposite chart matrix. Raising to \(2^{2d}\) fixes the residue entries. Thus a column indexed by the half-turn of \(i\) again costs \(2^i\), including when the index wraps. The possible shift of a column depends on its index alone.

Consequently, if the carried lists \(VL,VR\) reduce to fixed lists with determinant factors \(cB(u),d'B(u)\), where \(u\) is the varying letter, the paired value has the form
\[
          B(u)^2 s(u)^{2g} P_*(z(u)),\qquad \deg P_*\le 2g .
\]
Here the fixed multiples are absorbed in \(P_*\). The reduction may be triangular column elimination inside each list, and must remain valid with arbitrary additional columns. This formulation allows the two stationary thicknesses to differ, as required for the contractions.

\subsection{Nonvanishing of a pair of walking flags}\label{sec:19}

Take a single embedding \(\iota\) of the four-element field. Each walking chart already supplies an embedding of its residue field. If the restriction differs from \(\iota\), compose with squaring. Indeed the two restrictions so obtained differ on an element outside the prime field, and there are at most two embeddings by the dimension over the prime field. Keep the chart pole unchanged. The same adjustment works at each stationary prime.

For a place of degree \(2d\) the image \(a\) of \(X\) is nonzero. A return \(a^{2^m}=a\) with \(0<m<2d\) would make \(\prod_{i<m}(X-a^{2^i})\) fixed by coefficient squaring. Lift the coefficients from the prime field. The binary kernel condition would give a multiple of the defining polynomial of smaller degree, a contradiction. Thus every orbit has its full length. Evaluation of a mapped polynomial at \(a\) agrees with reduction followed by the chosen embedding, since both homomorphisms agree on the constants and on \(X\). At another conjugate a binary polynomial has the corresponding conjugate value. This proves separation between all the places.

Let \(s_j\) now denote the first coordinate of the encoded representative at slot \(j\). At the zero corner take the representative \((1,x)\) or \((0,1)\) used to factor the singular matrix. At the opposite corner of an \(i\)-line the new representative at \(i\) is the second vector of the factorization, by reversal. At \(j\ne i\) it is the old representative multiplied by \(V(a_j)/\sqrt{\pi_i(a_j)}\), by the square identity. In this formula \(a_j\) denotes the initial root of place \(j\). The letter at \(j\) is fixed along the opposite line, so this representative differs from a fixed initial vector by a scalar. The first encoded coordinate reads off this scalar times the fixed initial denominator \(s_j^0\), which never vanishes. The unnormalized \(V\) therefore takes the old vector to the fixed one times
\[
          \frac{\sqrt{\pi_i(a_j)}}{s_j^0}\,s_j.
\]
The bit columns raise this multiplier to the selected powers. After multiplication over the other slots the variable part of the determinant factor is precisely \(B=\prod_{j\ne i}s_j^{g_j}\) in \hyperref[sec:18]{\S\ref*{sec:18}}. On the zero line the other slots have constant representatives. Applying the two-chart criterion consequently places the paired value in the section space of degrees \(2g_j\), provided that each stationary list has the indicated fixed polynomial factors and that its transported list is equivalent to a fixed one up to a constant determinant factor.

There is an explicit nonzero bare pair. At each place take the letter with initial vector \((1,\sqrt a)\) in its residue field. Its simple column in row \(m\) is \((\sqrt a)^m\). The conjugated columns are pure power columns at the corresponding conjugate square roots, multiplied by that root for an odd bit. The shifted flag multiplies each column once more by its root. All roots are distinct and nonzero, so both determinants are nonzero by the Vandermonde formula. This works simultaneously at every label and has no parity restriction on the number of selected columns.

\subsection{Stationary columns and residue tests}\label{sec:20}

Fix the walking places, the two stationary places and the common field before choosing the thicknesses. Here \(X\) is the local variable, and a hat denotes Taylor expansion in that variable at the initial stationary root \(a\). For the conjugate \(a_j=a^{2^j}\) use the frame
\[
 B_j=\begin{cases}1&j\text{ even},\\
 \left(\begin{smallmatrix}0&1\\X+a_j&0\end{smallmatrix}\right)&j\text{ odd}.\end{cases}
\]
Its value at zero is invertible. For a walking matrix \(u\) one has
\(u(X+a_j) B_j=B_j\widehat u^{[2^j]}\), where the brackets act on coefficients alone. Indeed the action on the four-element constant field alternates between the identity and the involution. In the odd case the displayed frame interchanges the two diagonal entries and transfers the factor \(X+a_j\) to the other off-diagonal position. The strand recurrence identifies application of the row operator with left multiplication by \(u(X+a_j)\) through every retained Taylor order.

For a projective label \(g\) write \(R(g)\) for a polynomial lift of a special-linear representative of \(g^{-1}\) at thickness \(e\). Use the columns of \(B_jR(g)^{[2^j]}\) with the given mark and the first \(n\le e\) orders. At the opposite endpoint of an \(i\)-line, write \(u\) for the letter there. The old label is \(g[A]\), where \(A\) is its normalized step from the corner with just bit \(i\) set. At this corner the normalization gives exactly
\[
  \widehat u=\operatorname{diag}(1,\widehat\pi_i)A\bmod X^e .
\]
The operator carrying the old columns is the adjugate of the reverse letter, hence \(u\). It follows that
\[
 \widehat u R(g[A])=c(X)\operatorname{diag}(1,\widehat\pi_i)R(g)\bmod X^e,
 \qquad c(0)=1.
\]
The scalar comes from comparing representatives of the same projective element. Its constant term has square one in a field of characteristic two. Multiplication by each conjugate of \(c\) is unit triangular on the first \(n\) coefficients of the marked series. This elimination survives every common linear row operator and arbitrary extra columns. Thus the transported list has determinant factor one relative to a list fixed along the line. The stationary polynomial factors in \hyperref[sec:17]{\S\ref*{sec:17}} depend only on the nodes and the chosen orders.

Apply this argument separately at the two places. At each one the order and the mark can be chosen independently in the two minors. The paired flag products are sections of weight one. The bare pair \(A_0\) from \hyperref[sec:19]{\S\ref*{sec:19}} depends only on the residue top, and its pullback is a weight-one section. Using \hyperref[sec:7]{\S\ref*{sec:7}}, there is a section \(E\) of weight eight with
\[
                \sum_{h\in H}E(z,h)=A_0(z)^8 .
\]
Consequently the restriction of weight eight to any one fibre over \(A_0(z)\ne0\) is onto by the deck translation argument. The assertion concerns one chosen fibre at a time.

At every corner the two diagonal changes of frame and the inverse side unit in a normalized step commute with evaluation at zero. Their factors are units at both stationary primes. Hence the reduced tile, including its moves and reversals, is the tile obtained at thicknesses \((1,1)\). The section space on this tile and the pairs used to evaluate it are fixed. Summing sections over the fibres of the reduction and applying the separating tests of \hyperref[sec:13]{\S\ref*{sec:13}} gives the two surjections from weights 24 and 16 with the same pair indices, independently of the two thicknesses.

\newpage
\section{Cochain placements and binary recovery}
\subsection{Two placements on ordinary cochains}\label{sec:21}

Both placements admit a common suspension on ordinary cochains. No lift of the transpose through the suspension is required. Let \(N_i=|k_i|\) and write \(w_i=N_i-1=(Q+1)e_i\). For each profile \(m\) in use define \(m^\star=w-m\).

Take any representative in the chart of \hyperref[sec:15]{\S\ref*{sec:15}}, including those transported from another corner. Its first encoded coordinate \(c\) is nonzero. Raising to the power \(N_i\) fixes both entries of the residue vector and interchanges the two pole coefficients. Thus the second coordinate is \(c^{N_i}\), and \(c^{N_i-1}=z_i\). For a line in direction \(i\), the product of all scale factors at profile \(w\) consequently equals
\[
                      z_i\prod_{j\ne i}z_j .
\]
The factors other than \(z_i\) are fixed on that line. Each word sums to zero, since multiplying a polynomial of degree at most \(N_i-1\) by \(z_i\) gives exponents \(1,\ldots,N_i\) on the \(N_i+1\) roots. Multiplication adds profiles. Hence the rows at \(m\) and \(m^\star\) annihilate each other in the ordinary dot product. Their dimensions add to \(N_i+1\), giving equality with the annihilator. This also holds on each disjoint union of lines.

At shift zero for the second placement take the complement of the first profile at shift 40. Its multipliers are \(Q-1520\) on \(I\) and \(1361\) off \(I\). At shift \(n\) add \(2n\) to these. The result is complementary to the first profile at shift \(40-n\), and both satisfy \hyperref[sec:16.2]{\S\ref*{sec:16.2}}. The second fixed test \(v\) is an ordinary cocycle on \(I^c\), at every passive parity there. This follows from the annihilator identity downstairs followed by pullback. Multiply it by the section \(f\) to be placed.

To recover the prescribed transposed placement after suspension use the linear map
\[
             \Psi(y)(x)=\sum_{t\in T}(x\smile y)([D],0,t).
\]
Summation in the top degree kills boundaries at \(w\) by the line cancellation above. The Leibniz identity gives \(\Psi(y)(\delta x)=\Psi(\delta y)(x)\), including for cochains with nonzero syndrome. For the multiplied diagonal \(y=f v\) on \(I^c\), only the term indexed by \(I\) in the cubical cup survives. Its first factor uses just the all-zero passive bits. This is exactly the functional of \hyperref[sec:13.3]{\S\ref*{sec:13.3}} on \(fx\). The map uses incidences over one top at a time. The evaluation on these placements and the boundary identity hold independently of nondegeneracy of the full cup pairing.

\subsection{The suspended image and the endpoint test}\label{sec:22}

Use the order of the extra grid at parity zero. In the notation of \hyperref[sec:8]{\S\ref*{sec:8}} the two widths are \(a=\lfloor s/4\rfloor\) with \(s\) the left line length. Use the extra field-size margin \(2a|J|+1<|K|\). Denote by \(g_u\) the step from parity one back to parity zero in the left matching at letter \(u\). Reduction gives the inverse of the reduced step from zero to one. This fixes which of the two inverse lists enters the pivot.

A top is moved by left multiplication. The action on functions is \((\rho(g)x)(z)=x(g^{-1}z)\). Let \(d:M\to K^Z\) be any injective display of the old cochain space. For the endpoint \(b\) let \(G_0(u)=1\), \(G_1(u)=g_u\), and let \(m_0(u)=1\), \(m_1(u)\) be the row multiplier in \hyperref[sec:8]{\S\ref*{sec:8}}. With grid point \(z_u\ne0\), the last-axis check from \hyperref[sec:16.1]{\S\ref*{sec:16.1}} requires that for every displayed coordinate the list
\[
              \frac{z_u}{m_b(u)}\,d\!\left(\rho(G_b(u)^{-1})x_b(u)\right)
\]
be \(z_u\) times the evaluation of a polynomial of degree less than \(a\). Cancel \(z_u\). Collect the coefficients at each power into a vector in \(K^Z\). Apply any linear retraction of \(d\) to those vectors. This gives coefficients \(c_{bi}\in M\) with
\[
       x_b(u)=m_b(u)\rho(G_b(u))\sum_{i<a}z_u^i c_{bi}.
\]
This argument does not require the displayed coordinates to be independent. In particular \(x_0+x_1\) belongs to the row image used in \hyperref[sec:8]{\S\ref*{sec:8}}. Inserting an old primitive in the free row works in the reverse direction with both endpoint lists zero. The endpoint calculation therefore gives the exact class test even if only the edge equations are used in extraction.

For either of the diagonals of \hyperref[sec:21]{\S\ref*{sec:21}}, write \(v\) for the pullback from the fixed quotient. It is fixed by the kernel of reduction \(\pi\). The list \(v_j=\rho(\widetilde j)v\), \(j\in J\), is independent of the choices of lifts. Left translation carries \(v_j\) to \(v_{\pi(g)j}\). On lists of cochains use
\[
                  (\rho_J(g)y)_j=\rho(g)y_{\pi(g)^{-1}j}.
\]
Since the coboundary and cup rule are evaluated on tops, the map \(x\mapsto(x\smile v_j)_j\) is equivariant and a cochain map of the prescribed degree. The terms for \(j=1\) are the original placements. The endpoint test for lists reads the coefficient at \(\pi(G_b(u))j\) and the old top at \(G_b(u)z\). The copy index belongs to the coefficient block throughout. Counting it as a new vertex coordinate would change the denominator in \hyperref[sec:16.3]{\S\ref*{sec:16.3}}.

\subsection{Endpoint permutations of the copies}\label{sec:23}

For a face \(f\), a top \(p\) above it and a copy \(j\), read the coefficient at \(p\) in position
\[
 \sigma_{f,p}(j)=
 \begin{cases}
 j & \text{if the added direction is active in } f,\\
 \pi(G_b(u))j & \text{otherwise},
 \end{cases}
\]
where \(b\) is the passive bit and \(u\) is the added letter of \(p\). This gives an invertible change of coordinates on the space of samples supported above \(f\). The scalar condition for every reordered copy is exactly the face condition for the vector of coefficients. Indeed the left test uses the indicated frame by definition. In a right line \(u\) is fixed, so testing all copy indices is unchanged by that permutation, even on a face with active added direction. These two observations also give consistency at all changes of the other passive bits.

In the common top coordinates write \(H_b(u,j)\) for the horizontal data, \(V(u,j)\) for the edge data. In degree \(k+1\) the full space consists exactly of ordinary cochains of degrees \(k+1,k\), respectively, subject to the two displayed endpoint tests in \hyperref[sec:22]{\S\ref*{sec:22}}. To prove sufficiency, for each \(j\) form the ordinary scalar word with endpoints \(H_b(u,\pi(G_b(u))j)\) and edges \(V(u,j)\). Split it into faces and invert the permutations above. Every resulting vector lies in the corresponding face space. Its basis coefficients give the desired word. Necessity follows by performing the same steps in reverse. This proof uses no closedness assumption.

Take the differential before reordering any sample. The coefficient at an individual copy is computed by the scalar face restrictions, hence the edge component is
\[
                H_0(u,j)+H_1(u,j)+\delta V(u,j).
\]
No copy shift occurs in this formula. Both the forward and the transposed recovery estimates now follow from \hyperref[sec:16]{\S\ref*{sec:16}} with the same tensor rows and with the copy set in the common coefficient space. The change in the number of binary coordinates per face is a fixed factor.

\subsection{Binary checks on the graded space}\label{sec:24}

Fix \(B:K\simeq\mathbb F_2^d\) and a linear functional \(\lambda:K\to\mathbb F_2\) with \(\lambda(1)=1\). A nonzero coordinate of \(B(1)\) supplies one. Write \(B^\vee\) for the unique map satisfying
\[
                 B^\vee(z)\cdot B(x)=\lambda(zx).
\]
If \(z\ne0\) take \(x=z^{-1}\) to see that \(B^\vee\) is injective. Equality of finite cardinalities makes it an isomorphism. Use these bases on the coefficients of the face spaces in \hyperref[sec:16]{\S\ref*{sec:16}}.

Let \(M\) be the matrix on all grades. Store the \(B\)-coordinates of degree \(r\) only, extending them by zero to apply \(M\). The bit check is this operation with the output in the full \(B\)-coordinates. Let \(N\) take a full input to the degree \(r\) part of \(M\) applied to it. The phase check is \(N^{\mathsf T}\). In the \(B^\vee\)-coordinates it extends by zero from degree \(r\), applies \(M^{\mathsf T}\), and returns all coordinates. This follows by summing the displayed pairing on the occupied grade. It requires no choice of independent syndrome constraints. The CSS words are the kernel of the bit check, and the shifts are the range of \(N\). They are nested by \(M^2=0\). Choose a linear complement to the shifts in the word space and a binary basis there.

Let \(l\) bound the dimension of each face space, \(a\) the number of faces that share any upper face with one given face. Both are fixed by the letters and the copy count. The number of occupied faces of a field vector is at most its binary weight, which is at most \(ld\) times that count. This holds in either basis. Each output face of either differential touches an input at one of its \(a\) neighbours. Thus both row and column spreads of both checks are bounded by \(lda\). An unrestricted filling bound in face count costs an additional factor of at most \(ld\) in bits. A distance guarantee for all cycles on at most \(2R\) faces handles every binary error of weight at most \(2R\) with zero syndrome, in each direction.

The two unrestricted fillings apply for \(2\le r\le\dim-2\), including the target degree two in four and five dimensions. In the reversed argument the estimate on degree \(r-1\) fills the syndromes, and the one on degree \(r\) gives the distance. These calls use different numbers of steps in the staircase. A single positive fraction of the group size suffices for both distances. Data and padded check positions together cost at most twice the product of the binary field dimension, maximum face rank and number of faces. The raw degree-zero register uses just the forward filling and the separate degree-one estimate when needed.

\subsection{Physical measurement coordinates}\label{sec:25}

The coordinates of \secl{24} and the bits selected in \secl{13.4} are related by a local change of basis. To construct it, extend a degree-\(r\) coefficient vector by zeros, assemble on the tops and read the selected bits. By the face realization theorem and completeness of the selected projections, this is a binary isomorphism \(U_r\) on \emph{all} words. Each read depends only on the coefficients of its own face. Equivalently, selecting the coordinates of any one face commutes with this change of basis. The same identity holds for the inverse, and the masks are self-adjoint. All four linear maps are thus confined to individual faces. The number of selected bits on a face is bounded by the size of the index set of \hyperref[sec:14.2]{\S\ref*{sec:14.2}} since their home is fixed and the index distinguishes them. On the coefficient side use the rank bound in \hyperref[sec:24]{\S\ref*{sec:24}}. Let \(b\) dominate the two bounds.

If the coefficient checks are \(P,Q\), use \(PU_r^{-1},QU_r^{\mathsf T}\) on the measured positions. They test the transported word space and annihilator of the transported shift space. The four spreads and two filling constants grow by at most \(b\), and the radius can be divided by \(b\), rounding down. The word space is exactly the kernel of the displayed outgoing differential and the shift space is the range of its displayed predecessor. For the raw test we also change \emph{output} coordinates by \(U_{r+1}\), removing zero rows. This costs at most one more factor \(b\) in the filling estimate.

Apply each measurement to the full stack of tests. The total weight is the sum of the row weights. A filling constructed row by row has the same linear estimate, and the single bound on total weight puts every row within the required distance. In particular the entire error weight may lie in one row.

\subsection{Kernel of the simultaneous test}\label{sec:26}

For the suspension we may retain just the adjacent grades in each check of \hyperref[sec:24]{\S\ref*{sec:24}}. Put the bit and phase results on disjoint padded rows. Dropping the rows that are identically zero changes neither the kernels nor the filling estimates. Call the differential immediately below the data \(H\) and the one above \(M\). Keep also the preceding and following arrows \(P,Q\) for the recovery proof. The four short filling estimates occur at the middle grades of
\[
 (H,M),\quad (M,Q),\quad (M^{\mathsf T},H^{\mathsf T}),\quad
 (H^{\mathsf T},P^{\mathsf T}).
\]
All four grades are interior for degree two and degree three on the five directions. The estimate at the output grade is sufficient for unrestricted filling. Beyond the short range we can take the original input, whose weight is at most the installed length.

Let \(v_j\) be closed cochains of degree two, indexed by a fixed set of copies with the indicated translation action. On an arbitrary horizontal or edge slice \(x\) use \(x\smile v_j\). This is a linear operation on arrays whether or not they meet the local tests. Reading the two kinds of slices commutes with the differential by the triangular formula, so this operation is a cochain map on the suspended space. To check the endpoint test, label the output in the moving order and make the same change of top chart in both factors. The entries of \(v_j\) are now constant along the extra line by equivariance. What remains in each output coordinate is a fixed linear combination of the tested input coordinates. Degree zero is included by setting the edge component to zero.

Reconstruct each output in its actual face basis. A nonzero matrix entry joins two faces of one top. Indeed a one-bit input has zero samples away from tops containing its face. At any such missing top every output sample is zero. If all the samples above a given output face vanish, injectivity of its local basis forces its entire coefficient vector to vanish. In particular we obtain the row and column bounds of \hyperref[sec:24]{\S\ref*{sec:24}} on each of these maps, for the same neighbourhood and with the larger face rank.

To collect the two profiles take a direct sum. To adjoin the scalar source use the triangular differential of \hyperref[sec:10]{\S\ref*{sec:10}}. Only three squares need to commute. They begin in grades zero, one and two of the source. A column or row bound is needed for the two middle cross maps only. For an explicit common bound let \(D,F\) be the initial spread and small filling constants. A triangular step replaces them by \(2D\) and \(F'=F+F(1+DF)\), with radius divided by \(1+DF\). Using this even for the direct sum, followed by the scalar triangle, gives spread \(4D\), filling constant \(F'+F'(1+2DF')\) and radius loss \((1+DF)(1+2DF')\). Apply the same calculation in reverse component order on the transpose. Only the final conversion to unrestricted filling uses the length bound.

For each target insert the degree-two vector on the free edge \(t\). Give the source zero data. Belonging to the physical shift space means precisely that some suspended source \(X\) of degree one is closed and, in both targets, the inserted vector equals the cup of \(X\) with the chosen list plus a boundary. Write \(y\) for the edge part of \(X\). Applying the projection of \hyperref[sec:8]{\S\ref*{sec:8}} to \(y\) and taking entry \(t\) gives a closed degree-zero cochain \(x\). The projection commutes with the two cup maps and with the old differentials. Thus the two original vectors must be the prescribed placements of the same \(x\), up to independent ordinary boundaries. Conversely insert \(x\) and both ordinary correcting cochains on edge \(t\), with all horizontal components zero. Their joint boundary is exactly the required data.

\section{Physical registers and interactions}
\subsection{Preparation of a linear image}\label{sec:27}
The triangular check has a single source variable and two independent boundary variables. Its kernel therefore imposes equality of the two section labels without choosing a common representative of their boundary classes. Measuring the check on a uniform superposition prepares this kernel up to translation.

A live block has a physical CSS isometry \(C\), a check matrix in each basis and a promised isometry \(E\) into the full label space. Its exposed encoding is \(CE\). Count one slot per data bit and one per padded check bit, reusing check slots between bases. Products use the tensor of the actual promises. Unused qubits, including work qubits that held reports, are part of the system on which the error argument must hold.

\paragraph{Changing the partition.} Fix the injection of the live sites into the physical bank. The order of the remaining sites may change, as may the grouping of the data registers. To change from \(C,E\) to \(C',E'\) by a logical map \(V\), require that for every old work string \(a\) there is a new work string \(b\) such that
\[
      P_a CE=P'_b C'E' V .
\]
Here \(P_a\) inserts the data into the specified sites and sets the other bits to \(a\). For a permutation of the wires this equality holds coordinatewise. A translate of the left side by an error of weight \(w\) on the old data is obtained by extending that Pauli to the bank. On the right its restriction to the new data has weight at most \(w\). The remaining action changes \(b\) and contributes a scalar. Expanding the two work spaces and memory in bases proves the change for the entire input syndrome span. It can be composed on either side of a real program with no slot, measurement or increase of error radius.

\paragraph{Fixed graph.} A circuit on a subset of the data lifts by the injection of those sites. Hadamard, controlled addition and rotation preserve every value of the other bits. A circuit on a selected block therefore works beside arbitrary retained inputs, including coherent superpositions with the work. Each requested family specifies a single graph before a mask or report is chosen. For a finite list of families take the union of their graphs, adding the degree bounds. A change of port order does not add edges. The recovery patch of a product has degree at most \(4D\) for a row and column bound \(D\). In particular, zero, plus and both destructive reads of one new full block can all use that same patch while refreshing any retained blocks.

\paragraph{The simultaneous equation.} Let a physical map \(H\) respect words and shifts, from a full source code to a full target code. Write \(M\) for its induced map on the chosen binary labels. Its value is the target class of \(H\) applied to any source representative. Additivity follows by discarding the shift in the sum of the two representatives. In particular
\[
      Mx=0\quad\Longleftrightarrow\quad H\operatorname{rep}(x)
                               \text{ is a target shift}.
\]
A circuit of at most \(2d+1\) layers realizes the shear if both spreads of \(H\) are at most \(d\). Applying the shear to a zero target and reading it implements the diagonal indicator of \(Mx=b\) for each report \(b\). On a plus source, translating by any preimage of \(b\) therefore gives the uniform kernel vector times the single factor \(2^{-\dim(\text{source})/2}\) when the report is attainable. Otherwise the vector is zero. The kernel vector here has coefficient one on its support. The identity is tensored with the identity of the retained logical register.

These are five protected intervals, including preparation of the source and the target. The sum of the widths of the source, target and retained data cannot exceed the installed width. The degree allowance \(16D+2d+11\) includes each required patch, even when a repeated patch could be shared. Section~\hyperref[sec:26]{\ref*{sec:26}} supplies precisely this kind of map.

\paragraph{Fault allowance.} For a family allowance \(k\) choose the short circuit depth \(d_0=2D+13+k\). If the unrestricted filling factor is \(C\), take the entrance reserve corresponding to \((1+2C+k)\operatorname{budget}(d_0,1,1)\). With reserve \(B\), common correction radius \(R\), installed width \(n\), choose a positive integer \(\ell\) with \(Bn\le R\ell\). Use incoming cap \(\lfloor n/\ell\rfloor\), one accounting slot per interval and denominator \((b+1)\ell\) for the refresh gain \(b\). The reserve is applied to the entire bank at every interval. No division by the number of live registers or assumption of independent errors is used.

\subsection{The joint register}\label{sec:28}

Suppose the two input blocks of \hyperref[sec:26]{\S\ref*{sec:26}} have binary labels \(A,B\), and let \(M\) be the induced linear map of \hyperref[sec:27]{\S\ref*{sec:27}}. Use \(\ker M\) as the space of words of a second CSS code on \(A\oplus B\), with zero shift space. Concatenating the promises takes the preimage of each of these two spaces under the old class map. In particular a pair of physical words is accepted precisely when both entries are words and their placements admit one common section. The shifts are precisely the original pairs of shifts. The chosen coordinates on the accepted space at this stage are immaterial. The zero preparation is the old zero, and the plus preparation is the output of \hyperref[sec:27]{\S\ref*{sec:27}}. Reading in either basis still works. For each reported full label the restriction of its bra to the promise is proportional to the corresponding restricted bra, possibly with zero scalar. Group those reports by their restricted outcomes. For a single list use the map \(x\mapsto H(x,0)\), whose two spreads are bounded by those of \(H\). The second list uses no input sites.

Two further operations use a bilinear interaction. Write \(F(x,y)=y\cdot Mx\), where \(x\) is a label in the current register and \(y\) ranges over the labels of a probe. The \(i\)-th coordinate of \(Mx\) is \(F(x,e_i)\). Prepare both registers in plus, apply the sign \((-1)^{F(x,y)}\), and read the probe in the Fourier basis. For report \(b\) the multiplier of each \(x\) is
\[
   |Y|^{-1}\sum_{y\in Y}(-1)^{y\cdot(Mx+b)}
    ={\bf1}_{Mx=b}.
\]
The same translation as in \hyperref[sec:27]{\S\ref*{sec:27}} gives the uniform vector on \(\ker M\). The probe may itself be a previously restricted register. No postselection is used.

\begin{itemize}
\item To impose equations, use this vector for plus, and retain zero and the old shifts. The remaining labels are exactly the common zero set of the tests \(F(-,y)\).
\item To expose a value, let \(P\) be a surjective linear map to the prescribed binary coordinates. Require \(\ker P=\ker M\). Use all the old labels as words and \(\ker P\) as shifts. Now the vector just prepared is zero in the new presentation. Its plus is the old plus. The physical class map is exactly \(P\) applied to the previous class, regardless of the choice of representatives.

\end{itemize}
Using the first operation twice would select one fibre instead of encoding the value of the fibre. Both procedures preserve the physical data sites, checks and correction radius. Their work requirement is bounded by the sum of the bounds for the two preparations and the sign, plus the retained area. Their graph and interval allowance is at most the sum of the three allowances plus \(8D+12\). These statements require a protected realization of the bilinear interaction on the two actual promises. The pairing may be degenerate on the ambient spaces.

\subsection{Widths of the scalar registers}\label{sec:29}

Fix the residue group \(G_0\), the two letter systems \(P,Q\) (four directions and the extension by the left direction), the common coefficient field with binary dimension \(d\), and the pivot plan. The width includes the redundant checks. In these bounds \(Q\) denotes the system of letters. Write \(H\) for the moving fibre, so each vertex group has order \(N=|G_0||H|\). At a fixed active set \(I\) of size two, let \(A\) consist of all pairs of the two fixed test spaces of \hyperref[sec:13]{\S\ref*{sec:13}}. Index the simultaneous lists by \(J=G_0\times A\), using addition on \(A\) and writing \(j=|J|\).

For every test pair, choose its two diagonal cocycles at the identity as in \hyperref[sec:21]{\S\ref*{sec:21}}. Translate each by lifts of the first coordinate in \(J\). The kernel of the residue map fixes those initial cocycles. Thus all lifts give the same result, and a walking element acts by left multiplication on the first coordinate of \(J\) alone. This last assertion holds on cochains. It supplies the two equivariance laws in \hyperref[sec:26]{\S\ref*{sec:26}}. Use exactly the same second list in the one-input preparation.

Let \(d_E\) and \(c_E\) denote the incidence and rank bounds called fan and cap for a letter system \(E\). Put
\[
        V_E(a)=2(c_E a)c_E d,\qquad D_E(a)=c_E a d\,d_E.
\]
A single grade with \(a\) coefficient copies has at most \(V_E(a)N\) binary positions by \hyperref[sec:24]{\S\ref*{sec:24}}. In an ordinary list there are \(j\) independent copies and the checks use the two adjacent grades. Thus a list with its work has at most \(3jV_P(1)N\) positions. In the suspended complex each grade uses at most \((V_Q(1)+2V_Q(j))N\) positions. Taking three such grades and two ordinary lists gives
\[
           \big[3(V_Q(1)+2V_Q(j))+6jV_P(1)\big]N.
\]
There is no factor for the number of tests run in succession. The two preparations are each bounded by this expression apart from any retained data.

To see the uniformity of the radius, let \(B_E(q)\) be the sum of the two consecutive reserve coefficients of \hyperref[sec:24]{\S\ref*{sec:24}} at \(q,q+1\), including the local recovery parameters of that system. In the ordinary band take \(q=1\). In the suspended bands take \(q=2\) at the source and \(q=1\) at both targets. Use the sum of the two resulting filling bounds for the suspended bands and use \(D_Q(j)\) for all three spreads. Write \(L\) for the radius loss of \hyperref[sec:26]{\S\ref*{sec:26}} at these two bounds. One sufficient choice is
\[
      \alpha=2\big[B_P(1)+(B_Q(1)+B_Q(2))L+1\big],\qquad
      \alpha R\le |H|\le b(2R+1).
\]
The first inequality supplies every reserve after the loss \(L\), including the distance margin \(2R\). The second permits replacing \(N\) by \(|G_0|b(2R+1)\) both in the work estimate and when converting small-set fillings to unrestricted ones. The explicit degree and filling bounds in the proof depend on the chosen data and \(b\) alone. For example, setting \(R=\lfloor|H|/\alpha\rfloor\) permits \(b=\alpha\). For \(|H|\ge 2\alpha\) this radius is at least \(|H|/(2\alpha)\). Both letter systems, including their distinguished seeds, agree with those used at walk depths one and one. No cost is chosen after observing an input or a fault.

For the resulting ordinary coefficient lists denote by \(P_8(f)\) and \(N_8(f)\) the two literal products of \(f\) with the chosen cocycles. Define \(N_{16}\) by the same rule. Let \(B_8^+,B_8^-,B_{16}^-\) be the respective incoming boundary spaces. The prepared registers have word spaces
\[
\begin{split}
  &\{(P_8(f)+v,N_8(f)+w): f\in S_8,\ v\in B_8^+,\ w\in B_8^-\},\\
  &\{N_{16}(h)+w: h\in S_{16},\ w\in B_{16}^-\}.
\end{split}
\]
Their shift spaces are respectively \(B_8^+\times B_8^-\) and \(B_{16}^-\). Indeed the coefficients are in linear bijection with the admitted arrays. A closed array of degree zero comes from one section. Its cup with a placement is pointwise multiplication. The test of \hyperref[sec:26]{\S\ref*{sec:26}} gives equality up to the displayed boundaries. Conversely a boundary plus such a product is closed, so requiring the ordinary input to be a word removes none of these representatives.

These resource bounds do not require injectivity of the displayed descriptions.

\subsection{Trilinear forms on the physical words}\label{sec:30}

A top sum evaluates a product of labels on codewords and is a sum of local terms on arbitrary physical inputs. The latter property fixes the graph independently of the desired sign. Related evaluation maps on top cycles occur in~\cite[\S\S15--16]{GJ}.

Use the original copy of each test pair in \hyperref[sec:29]{\S\ref*{sec:29}} for the local reads. Write \(Y_i,V_i\) for the two placement cocycles in that copy and \(X_i,Y'_i\) for the cochains read from the two physical lists. On binary words these reads are linear. For a tuple \(z\) of unprotected scalar words, write \(z_i\) for its grade-zero cochain. Define a bit on all the binary coordinates by
\[
  F(z,X,Y')=\sum_i \varphi\,\operatorname{Tr}\big((z_i\smile X_i)\smile Y'_i\big).
\]
Here \(\operatorname{Tr}\) is the full top sum with the orientation used for the fixed probes, and \(\varphi\) is the binary functional taking one to one. There are two instances.
\begin{itemize}
\item For weights \(24,8,8\), the first physical read is from the positive half of one input and the second from the negative half of the other. The same input may supply both reads.
\item For weights \(16,8,16\), use the positive half of the input and the negative product memory.

\end{itemize}
If \(z\) represents a tuple \(W\) of sections, this bit is respectively \(\operatorname{erase}(W)(fg)\) or \(\operatorname{cap}(W)(fh)\) on every representative of the indicated labels. Indeed both physical cochains are closed. Peel off an incoming boundary in the right factor using adjointness against the closed product on its left. For a boundary in the middle factor first pull the grade-zero section into its primitive, then use adjointness against the closed right factor. All these pairings use complementary degrees, since the three scalar weights sum to forty. Evaluating the remaining pointwise products gives the original test on \(Y_i,V_i\). The probe theorem of \hyperref[sec:13]{\S\ref*{sec:13}} and \hyperref[sec:20]{\S\ref*{sec:20}} gives both surjections on this very list.

The pairing is nondegenerate on the section labels. A positive placement of \(f\) that is a boundary pairs to zero against every tuple and every negative placement. Take the other input to be the nonzero anchor and apply separation to the product. The domain property implies \(f=0\). Similarly, at weight sixteen the linear interaction obtained by replacing the first read with the fixed cocycle \(Y_i\) detects every nonzero label. Thus each prepared memory admits a linear bijection from the section space to the binary CSS labels. The physical representative of the image differs from the literal placement by exactly an allowed shift.

The linear interaction defines the translation \(A z\) by transposing in the second physical argument, including for words outside the grade-zero kernel. On the kernel it annihilates the shifts and its pairing against a placed \(h\) is \(\operatorname{erase}(W)(h)\). These are precisely the two requirements of the survivor calculation. For locality, let a raw bit affect at most \(a\) tops, and a memory bit at most \(c\) tops. Let a top use at most \(b\) raw and \(d'\) memory bits, including their respective copies. A nonzero matrix entry of \(A\) requires a common top. Its two spreads are therefore at most \(ad'\) and \(cb\). The same argument bounds the set of memory coordinates that can affect the response to one raw bit of the trilinear sign, using the combined memory incidence. It applies before any restriction to valid cochains. This last point is necessary for the coherent error expansion.

\subsection{A bounded-degree graph for the signs}\label{sec:31}

The top incidence of \hyperref[sec:30]{\S\ref*{sec:30}} gives a direct compilation argument. For the chosen union of registers let a bit meet at most \(a\) tops and a top meet at most \(b\) bits. Keep the ordered triples of bits sharing a top, with repetitions allowed. A bit lies in at most \(D_3=ab^3\) distinct triples, since each incident top contributes at most \(b^3\). Count a triple only once even when its three bits share several tops.

For a trilinear bit function evaluate on the three basis words to obtain the coefficient of a triple. In the expansion on the input word all omitted coefficients are zero. Indeed a nonzero sum over tests and tops has a nonzero summand. Each of the three local reads there must be nonzero and hence incident. With the raw word frozen to any chosen mask, write the second argument of the remaining bilinear function as the pointwise product of two words. This is trilinear and has the same diagonal since a binary bit squares to itself. The two coordinates of the repeated argument must coincide for its basis product to be nonzero. This proves locality in both cases.

Join the distinct sites of each retained triple by all its internal edges. The degree is at most \(3D_3\). The overlap colouring uses at most \(3D_3+1\) colours. The earlier Clifford+T synthesis of a triple, including repeated sites, costs at most 71 slots. Thus the bound
\[
                       71(3D_3+1)
\]
applies simultaneously to all masks. A zero coefficient needs no gate. This construction allows the coefficients to be computed after the graph is fixed.

For a fixed-mask sign on one or two memories, compare each nonzero matrix entry of the encoding to the corresponding physical phase. The identities of \hyperref[sec:30]{\S\ref*{sec:30}} give the same bit on every contributing word. The resulting matrix equality tensored with the identity of an arbitrary retained block is the input required by the physical interval theorem. This realizes, for every binary linear functional of the output profile, the sign on \(f^2\), \(fg\), or \(fh\). For the raw product keep the third input quantum. Both the controlled sign and the full family of signs used for correcting the reported origin are available. Here the latter family is defined on every raw word, since recovery may return a nonsection.

\section{Measurement, feedback and product evaluation}
\subsection{Coherent feedback}\label{sec:32}

Correcting the measured origin of a product requires both a sign on the two inputs and a Pauli on the target. Omitting the sign leaves an input-dependent phase.

Let \(C,D\) be the two promised encoding matrices on the same live sites. Let \(U\) be a depth-\(a\) circuit on the live sites and the auxiliary register, initialized to zero. Let \(U_z\) be the matrix obtained by fixing the outgoing auxiliary word to \(z\). A report \(s\) selects one depth-\(b\) response \(W_s\) on the live sites. The desired transformation is \(V\). Write
\[
    \mathcal E_r(M)=\operatorname{span}_{\mathbb C}
               \{P_e M:\operatorname{wt}(e)\le r\}.
\]
Use a single matrix in this span for the whole input space, with the same expansion for all columns. Put \(q\) equal to the bank cap and set
\[
    t=q+3^a(2q+aq).
\]
The local calculation required of the implementation is
\[
   W_s U_z C\in\mathcal E_{kt}(D V)
      \qquad\text{whenever}\qquad |s+z|\le t .
\]
This includes zero branches. It suffices to prove the statement for every integer \(t\) with \(kt\le R\), where \(R\) is the correction radius of the full output presentation.

Indeed the original reset, propagation and read calculation gives a Pauli of weight at most \(t\) immediately before the read, term by term with arbitrary memory coefficients. Move that Pauli to immediately after the read. This changes its true report by the bit-flip component on the auxiliary sites. The response is indexed by the observed report, held fixed throughout the expansion. Propagation through its actual gates, including all new faults, leaves Pauli weight at most \(3^b(t+bq)\) after the ideal corrected branch. Multiplying the two Pauli expansions therefore costs at most
\[
                       3^b(t+bq)+kt.
\]
All auxiliary words and all memory matrices can now enter the syndrome factor. The subsequent refresh uses the original estimates. The extra operation allowance \(a+b+3^b(1+b)+k\), together with the ordinary cost of mounting the output checks, suffices for the two circuit depths, the comparison above and the condition \(kt\le R\). This follows from \(q\le t\) and monotonicity of the installed budget. The refresh reserve includes its usual margin.

Two points matter for simultaneous use. Additional idle work coordinates are measured in the computational basis. A nonzero ideal outgoing value there gives a zero branch, and projecting the observed word to the named raw sites cannot increase the discrepancy. For a retained block tensor the entire matrix relation with its encoding, extending each displaced Pauli by the identity. The physical propagation estimate still charges faults on that block. A sufficient total area is the output block with its checks, the raw sites and the area of the retained block. The read and refresh can reuse auxiliary coordinates.

The response uses instantaneous classical control. Appendix~\ref{supp} gives conditional radius bounds for a delayed response.

\subsection{Product evaluation with noisy readout}\label{sec:33}

Let \(x\) denote the input coordinates, \(y\) the prepared product memory and \(z\) the raw weight-24 word. Put \(M=\delta\) on this tuple of binary charts, \(A\) as in \hyperref[sec:30]{\S\ref*{sec:30}}, and \(g_x(z)=F(z,X,Y')\). The input to the product memory is the encoded logical plus state. By the equality of the ambient word spaces it is proportional to the image state of the product calculation. This proportionality holds for the whole input matrix.

Conjugation removes both Fourier transforms on the output memory. Conjugate the addition of \(Az\) by its binary Fourier transform. The resulting sign is \((-1)^{\langle y,Az\rangle}\), even when \(z\) is outside the kernel. In the original memory coordinates, prepare the raw word in the plus state, write \(Mz\) into zero work, apply the sign with exponent
\[
                          g_x(z)+\langle y,Az\rangle ,
\]
Fourier transform the raw word and read it and the work. At true record \((h,\sigma)\) the multiplier of entry \((y,x)\) is
\[
   \sum_{Mz=\sigma} H_{hz}H_{z0}
       (-1)^{g_x(z)+\langle y,Az\rangle}.
\]
Here \(H\) is the normalized binary Fourier matrix. An empty fibre contributes zero. At observed record \((o,s)\) take the recovered origin \(u\) of \(s\), apply the product Pauli with translation given by the placed decoded \(o\) and phase word \(Au\), and apply the frozen sign \(g_x(u)\). This order evaluates the phase word on the coordinate before translation. The resulting matrix agrees entry by entry with the corrected output of the product calculation, after the evident order change of the two live registers.

For completeness take \(d\) to be the number of binary field coordinates, \(D_*\) a common bound on the two spreads of \(A\) and on the support in \hyperref[sec:30]{\S\ref*{sec:30}}, and \(U\) the raw recovery constant. A sufficient feedback factor is
\[
                         k=d+2D_* U+1.
\]
If \(kt\le R<|H_{\rm mov}|\), where \(H_{\rm mov}\) is the moving group, at most \(dt\) labels can be hidden by the raw Fourier discrepancy. This is strictly below the erasure limit. The origin discrepancy contributes displacement at most \(2D_*Ut\) in the joint coordinates. The common expansion over all input columns therefore meets \hyperref[sec:32]{\S\ref*{sec:32}}. The forward filling applied to the actual differential at weight 24 supplies the decoder for every report. The transposed differential has the same spread estimate as the differential since dependence within the top neighbourhood rules out matrix entries outside that neighbourhood in either direction.

The charge consists of the ordinary preparation cost, the mounted feedback allowance of \hyperref[sec:32]{\S\ref*{sec:32}} and one additional unit to dominate the interval count. The raw work is at most twice the number of tests times the number of walking vertices times the number of local binary coordinates per vertex. It has no dependence on the choice of reported branch. For two weight-eight inputs the surviving state carries the label \(fg\) together with both original labels. Reading the two halves of a single input instead gives \(f^2\), with the same uniform cost bound. In both cases arbitrary other live registers remain protected.

\subsection{Erasure of the product register}\label{sec:34}

Suppose a protected computation appends \(F(x)\) in a separate word and preserves \(x\). Allow \(x\) to include arbitrary other inputs on which \(F\) does not depend. Apply the available sign \(G(y,x)\) and read \(y\) in the Fourier basis. The byproduct of report \(b\) is the sign with exponent \(\langle b,F(x)\rangle\). Applying it again leaves
\[
                 |\mathbb F_2^L|^{-1/2}(-1)^{G(F(x),x)}
\]
on each column, where \(L\) indexes the temporary word. The same scalar multiplies every column. The physical byproduct graph is fixed before the reported word is known.

Take \(F\) to be the named product of two weight-eight sections and \(G\) to be the second interaction of \hyperref[sec:30]{\S\ref*{sec:30}} with a third weight-eight section. Its binary linear functional on weight 24 is arbitrary. The byproduct is a linear functional of the weight-sixteen product, supplied by the first interaction. When the two multiplied inputs coincide, use the single-input computation of \hyperref[sec:33]{\S\ref*{sec:33}} and its square sign for correction. This gives the protected signs of \(fgh\) and \(fg^2\) on all field sections. The measured product no longer occupies a register.

The order of these registers is part of the assertion. Each rearrangement identifies two frames by a permutation of labels and the inverse permutation of physical site names. The corresponding encoded columns agree exactly. Relabelling leaves all site values unchanged. Displacing the values within an array requires a physical circuit.

\subsection{Binary data and the carrier on a common fibre}\label{sec:35}

Choose one top \(z\) with nonzero anchor from \hyperref[sec:20]{\S\ref*{sec:20}}. Write \(E\) for evaluation of a weight-eight label at \(\{z\}\times H\), where \(H\) is the product of the two moving groups. This map is onto \(K^H\). Let \(\varphi:K\to\mathbb F_2\) be the fixed linear cut with \(\varphi(1)=1\).

First impose the kernel, in the second label \(x\), of the sign
\[
         \sum_{i\in H}\varphi\!\left((E(x)_i^2+E(x)_i)E(y)_i\right)
\]
against an unrestricted first label \(y\). This is a binary bilinear form. It is the sum of the mixed sign of \hyperref[sec:34]{\S\ref*{sec:34}} and the pair sign of \hyperref[sec:31]{\S\ref*{sec:31}}, both taken with the cut of the sum on this fibre. Its kernel is exactly the set of \(x\) with binary values at every selected coordinate. Indeed a nonzero coefficient at \(i\) is detected by putting its inverse at \(i\) and zero elsewhere. Apply the same argument to the pair sign alone on the restricted space to forget just the kernel of \(E\). Every binary array occurs, by surjectivity before restriction. The result is a protected register with exactly the displayed \(H\) bits. Its physical words are all original words with binary evaluation, and its shifts are all original words with zero evaluation.

Suppose \(W'\subseteq W\) and \(B\subseteq B'\) for two CSS presentations with words \(W,W'\) and shifts \(B,B'\). Expand an encoded column of the second in the first basis. The coefficient at label \(a\) is the second column's entry at the first representative of \(a\), divided by the first normalization. It works at every physical word by constancy on \(B\), including vanishing off \(W\). These coefficients form an isometry. Thus a sign descends if it is constant on the contributing labels of each column. This argument tensors, so the lifts in different registers can be chosen independently. Restricting the cut sums to any subset \(S\subseteq H\) yields
\[
                 \sum_{i\in S}x_i y_i,\qquad
                 \sum_{i\in S}x_i(y_i z_i).
\]
No condition is needed on evaluations away from the selected fibre.

For the phase carrier keep all words of the complementary weight-sixteen memory. Display just the cut \(\varphi\) of its evaluation at each of the same positions. This map is onto since the square of a section realizing a binary word has that same evaluation. Its pairing with the binary register follows from \hyperref[sec:30]{\S\ref*{sec:30}} by taking the cut of the product, since the first factor is now binary. The quotient preparation and the transfer of all masked signs follow as before. The carrier therefore has the same binary labels and a full pairing with the data register. It has no independent recovery requirement.

For an explicit upper bound let \(A\) be the fixed seat coefficient in \hyperref[sec:29]{\S\ref*{sec:29}}, \(T\) the size of the test list, \(J_0\) the number of local bit indices per vertex, and \(u(2R+1)\) the common upper bound on the vertex count. The sum of the two preparation spaces, the pair and triple spaces, the bridge space and the raw weight-sixteen sites is at most
\[
                   64\bigl(A+(2T+2)J_0\bigr)u(2R+1).
\]
This estimate allows separate workspaces. Sections~\hyperref[sec:40]{\ref*{sec:40}}-\hyperref[sec:43]{\ref*{sec:43}} implement the raw input and protected entrance. Further live blocks are charged separately.

\subsection{Displacement and controlled addition}\label{sec:36}

Fix a deck element \(a\). For the second weight-eight placement change the view of the incoming word by the top-cell permutation extending \((z,i)\mapsto(z,ai)\). The section that this word displays in the new view is the old one pulled back by the inverse permutation. Indeed multiplication by each fixed cocycle commutes with the permutation, as these cocycles have no moving coordinate. Thus the old shifts still suffice and the class read by the first placement is unchanged. Composition of the query table with a bijection preserves both incidence bounds. Apply the same product identity, erasure and restriction to get the exponent
\[
                   \sum_{i\in S} x_i y_{a^{-1}i}.
\]
No physical permutation of an encoded word has occurred. All masks \(S\) use the same graph for that \(a\). The number of different \(a\)'s installed together will matter.

For the logical Fourier transform introduce an identical plus register in front of the input. Apply the undisplaced full sign and exchange the two registers by three transversal additions. Read the front register in the Fourier basis with result \(h\), then add \(h\) to the back. If \(x\) is the input and \(y\) the corrected output, the two phases contribute \(h\cdot x+(y+h)\cdot x=y\cdot x\). Each branch is the Fourier transform times \(|\mathbb F_2^H|^{-1/2}\), tensored with the identity on every other live register. The physical argument uses the termwise path rule before any normalization. It works for a CSS subquotient because the transversal addition acts on the displayed additive labels of two copies of that same presentation.

Conjugate a sign \( (-1)^{f(x)\cdot y}\) by the Fourier transform of the target. The result adds \(f(x)\) into the target. With the arguments of the displaced sign reversed and mask the support of \(z\), this is precisely \(y_i\gets y_i+z_i x_{a^{-1}i}\), the summand of the trajectory equation in \hyperref[sec:5]{\S\ref*{sec:5}}. It also gives addition from the phase carrier into binary data by \hyperref[sec:35]{\S\ref*{sec:35}}. Only the data need a Fourier transform for this second use.

\section{Embedding the routing array}
\subsection{The enlarged fibre}\label{sec:37}

The trajectory has addresses \(((h,y),(i,x))\) with \(h\) a tour row, \(y\) a vertical point, \(i\) one of three roles, and \(x\) a horizontal point. The route works on the original pair of towers at depths \(e,g\). Build the physical memory at depths \(e,g+4\). It is enough to fit the rows and roles inside each fibre of the latter projection.

Reduction from \(g+4\) to \(g\) is onto on determinant-one lifts. Thus central elements reduce to central elements. The inverse image of the depth-one congruence condition on such lifts is the same depth-one condition upstairs. These two facts give a surjection of the projective principal kernels. Write \(j\) for the vertical residue degree. The two wide arguments of the normal form gain four coefficients each, and the narrow argument gains two, for both parities of \(g\). The kernel of the projection has order
\[
                       B=2^{10j}\ge3(12j+8).
\]
Independently number every fibre and assign one point to each row and role. For a fixed horizontal and vertical letter pair consider any target and source cells whose projected coordinates follow these letters. The left multiplier between their assigned points has the prescribed horizontal component. Its vertical component projects to the prescribed letter. Therefore it is one of \(B\) possibilities, independent of the size of the grid. This argument allows the two row and role choices to differ. It requires no homomorphic section.

Embed the tape along the root and one fixed row, and the input in role zero of that tape. Use a separate copy of the same word for the grid. For an injection \(i\) into the moving set, prepare a plus state on its image by imposing zero on the complement with the bilinear test of \hyperref[sec:28]{\S\ref*{sec:28}}. The new inner CSS code has zero shifts and the literal zero-padding map as encoder. This preserves the physical read rule on the entire displayed register. A local addition from one such slice to another has, at each target, either a zero row or a specified source with a binary coefficient. Partition the mask according to the left multiplier just found. Extend each part by zero and apply \hyperref[sec:36]{\S\ref*{sec:36}} to the full words. Their sum stays in the two padded subspaces and induces exactly the requested addition. The required graph is the union over this bounded list. In particular this proves the fork, first-role extraction, trajectory entry and exit, and every variable summand of the trajectory equation.

For the aligned nonlinear sign, copy roles one and two into separate blank input registers. At the selected positions, the unrestricted trilinear sign on copy, tape and copy is the requested cubic sign. Read the copies in the Fourier basis and apply their characters to the corresponding roles. This is two applications of the same erasure rule as in \hyperref[sec:34]{\S\ref*{sec:34}}. The pair sign needs one copy. All registers can be entangled with the other live inputs. A masked eighth-root phase, when available on the large word, restricts directly to role zero.

The horizontal size and tour length refer to the smaller deck. Memory, refresh and error allowances must all be calculated at the enlarged size.

\subsection{Placement on numbered qubits}\label{sec:38}

Embed three disjoint site sets of the ambient register in a common numbered set. Choose the data port on the input view, with the unused sites as workspace. The compiler requires the distance statement for the displayed CSS code at this port. Write the displayed encoder as the ambient encoder times the inclusion. Every displayed word occurs with a nonzero amplitude, so it lies in the ambient word space. Translation by any ambient shift fixes the displayed zero column, so the ambient shifts are displayed shifts. The two containments pass both correction tests to the displayed code. Numbering permutes the dot product and preserves the weight bound. The resulting port and the original input view have identical boundary maps in both directions.

Write \(F\) for the fork and \(G\) for the first-role readout, so \(GF=1\). A blank tape, a forward addition and the reverse addition load the input and clear its source. In the other direction form the pair
\[
                          (Gv,\ v+F(Gv)).
\]
It determines \(v\) uniquely. Reading the second component gives a complete instrument with orthogonal alternatives on its input, even off the image of the fork. After loading, the only possible residual value is zero and the composition is the identity. This gives the full return interface required by the compiler.

The trajectory uses a tape, a grid and a third register. At the end, take the two Fourier readings of the old tape and grid, retaining both labels. Their ordered product is exactly the erasure matrix in the trajectory calculation. Exchange the output with a fresh zero at the original tape position using three additions. All residual correction characters act on those same sites. To fix the graph, take unions for the bounded row and letter indices in \hyperref[sec:37]{\S\ref*{sec:37}}. Each such choice supplies all masks. After this union a closed tour beginning over the root selects its entry and exit rows and its variable summands. The tour length contributes no degree factor.

Fix the strategy and the standard decoder at the bank radius once for all adaptive requests.

\subsection{Uniform choice of constants}\label{sec:39}

Choose the odd spacing parameter above the mixing bound, then the common scale above the stationary return cutoff. Fix both places, one field for the sections, a binary basis, a linear functional carrying one to one and a pair of the four directions. These choices fix the insertion plan and the list of tests. Write \(n\) for the installed width and \(N\) for the order of the enlarged moving group. Let \(J\) be the number of translated tests and \(d\) the field dimension. Set
\[
         a=3+\operatorname{slope}(J,d),\qquad
         u=|\text{fixed group}|\,a,\qquad R=\lfloor N/a\rfloor .
\]
The spread bound is fixed by \(J,d\), and the recovery constant uses \(J,d,u\). We may raise the minimum horizontal depth to ensure \(N\ge a\). Then
\[
        2R<N,\qquad (a-3)R\le N\le a(2R+1),\qquad N\le 2aR .
\]
The middle bounds are exactly those needed for the lifted recovery estimates. They give both installed registers and a storage bound \(A(2R+1)\), where \(A\) is fixed. The first bound leaves room for strict majority on the moving group. The last inequality bounds the global fault allowance.

Suppose the masked eighth-root diagonal on this register has fixed charge \(j\) and uses at most \(v\) times that storage. The ordinary operations and the diagonal then fit within \(WN\) sites for \(W=3(3+v)A\). Write \(m,s\) for the smaller horizontal and vertical orders and \(B\) for the extra fibre size in \hyperref[sec:37]{\S\ref*{sec:37}}. Since \(N=Bms\), take \(n=(183WB+1)ms\). This accommodates three copies and the ancillas used in the views of \hyperref[sec:37]{\S\ref*{sec:37}}. If \(\rho\) is the reserve rate for the combined menu and period, choose the fixed loss factor
\[
                          \rho(183WB+1)\,2a+1.
\]
Its product with \(R\) dominates \(\rho n\). Only now choose the bank cap, slots and fault denominator. This gives a uniform positive fraction against concentrated faults on the entire installation. The constants do not depend on the two truncation depths or the request sequence.

For the Toffoli layer of \S\ref{route}, a switch instruction chooses a mask from the installed translations. A trajectory check consists of additions between the corresponding roles. The two partner routes put each triple at one address, where the local product gives the desired cubic sign. Reversing the routes uses the same edges. Only the masks depend on the triples chosen after a report.

\section{Preparation of the phase reference}
\subsection{Coherent alternatives}\label{sec:40}
In a preparation of the \(T\) resource, distinct terms of the same observed branch may interfere. A termwise correction with a coefficient depending on the logical input would change the relative phases of a superposition.

Li et al.~\cite{LL} and Hsin and Zhu~\cite{HZ} construct addressable phases on high-rate codes. The carrier here uses the binary labelling fixed by the addition and routing operations.

The controller observes the measurement record. A separate summation index \(p\) labels possible logical errors compatible with that record and is inaccessible to the controller. For charts \(J,J'\), ideal alternatives \(V_p\) and a physical path operator \(K\), require for each incoming syndrome and work column \(d\)
\[
         (KJ)_d\in\operatorname{span}_{\mathbb C}
             \{J'_e V_p : e,p\}.
\]
Each summand is a matrix on all logical input columns. The arbitrary memory is included in the chart. This rule follows from the raw read and response calculation of \hyperref[sec:32]{\S\ref*{sec:32}} if, for each nearby true and observed report pair, the resulting operator is a span of small physical translates of one \(V_p\). The choice of \(p\) can vary across those pairs. The ordinary recovery path preserves the span by linearity.

Append a protected computation whose ideal operator at record \(y\) is \(W_y\). Expanding once more gives the generators \(J''_f W_y V_p\). If each \(W_yV_p\) is a scalar multiple of the same \(U\), the result satisfies the ordinary path condition for \(U\). The scalar can vanish or depend on either index. Composition is conditional on the observed history. The sum over \(p\) is coherent and unnormalized at the intermediate boundary.

Take \(V_p=P_p\chi\), where \(\chi\) is the all-plus sign column at the required phase level and \(P_p\) a Pauli of weight at most \(R\). Transfer the carrier by adding its label to a zero in the data presentation. Read the carrier in Fourier and apply the corresponding character to the data. At a fixed readout the two characters cancel on every basis vector. The result is the identity times the Fourier amplitude even on the erroneous columns. The sign expansion of each such column has weight at most \(R\), since at any untouched position its minus component vanishes.

For a connected list of permutations use one complete comparison per permutation, retaining the word of outcomes. Induct on a list without repetitions. Each new outcome sets its coordinate without changing any previously used coordinate. Correct the recovered relative sign pattern by the lighter of the two complementary choices. By \(2R<N\) this gives the all-plus column on every nonzero term of the indicated span. The identity on an arbitrary spectator factors through the entire calculation. Finally a controlled forward operation on the pure column returns the column and puts the desired phase on the controls. A computational reading can remove the returned column since its amplitude is independent of the controls.

\subsection{Phase comparisons}\label{sec:41}

Write \(\omega_j=\exp(2\pi i/2^j)\) and \(w_j(x)=\prod_i\omega_j^{x_i}\), using the integer representatives zero and one. Fourier conjugation of the cubic sign on the first register gives
\[
             (a,c,x)\longmapsto(a+cx,c,x).
\]
All operations inside a bit string are coordinatewise. Starting from \(a=0\), compute the product, apply the available level-\(j\) phase on a mask \(S\) of the work register and repeat the involution. The register returns to zero and the multiplier is \(w_j(1_Scx)\). Adding \(1_Sc\) into \(x\) gives the controlled forward operation of \hyperref[sec:40]{\S\ref*{sec:40}}. For the full inverse apply the addition first and the full multiplier three times. This works for both \(j=1\) and \(j=2\) because \(\omega_j^4=1\).

For the comparison with a left shift \(g\), add \(gc\) to a zero register and add the inverse shift of the result back into \(c\). Exchange the two registers. This permutes the controls while clearing the auxiliary register. Use the full forward operation, shift the controls, apply the inverse operation and undo the shift. This realizes the comparison with the reference register stationary. All the additions are available from the moved masks on the enlarged group.

The tours of the two factors supply a generating list of size
\((12w_x+7)+(12w_y+7)\), where the two widths are those of the stationary construction. Indeed, reachable indices are closed under every step of the respective tour. Reach first the desired horizontal coordinate and then the vertical coordinate. This proof applies at the enlarged depths themselves, so it accounts for the extra fibre used by the masks.

Begin with binary characters at level one. At each of the next two levels, admit a raw column, filter it by the comparisons just constructed and use the same lower-level forward operation to imprint the phase. If \(w\) bounds ordinary workspace, \(b\) bounds raw admission and \(v\) is the previous level's bound, \(25w+b+2v\) suffices for this step. Starting with at most \(w\), the two steps cost at most \(79w+3b\) sites. With \(w=3\) and \(b=2\) in units of the storage from \hyperref[sec:39]{\S\ref*{sec:39}}, this gives \(243\). The charge is fixed before either truncation depth is selected.

\subsection{Perturbations of the raw measurement}\label{sec:42}

Let \(V,J,L,T\) index the vertex bits, syndrome bits, logical positions and carrier sites. Let \(\delta:V\to J\), \(e:V\to L\) and \(M:V\to T\) denote binary linear maps between the corresponding word spaces. Bound the spread of the three maps and their transposes by \(D\). With \(E\) the carrier encoding, require
\[
     \delta z=0\quad\Longrightarrow\quad
       Mz+\operatorname{rep}(ez)\in\operatorname{shifts}(E).
\]
This condition concerns differences of possible origins. A single origin can have nonzero syndrome, and its physical translate need not preserve the code.

Begin with the encoded zero. Prepare a uniform superposition on \(V\), the zero on \(J\), and \(\chi_j=\operatorname{diag}(w_j^{-1})H_L|0\rangle\) on \(L\). The last preparation uses one Fourier layer and six or seven parallel physical \(T\) layers for \(j=2,3\), respectively. From \(z\) add \((\delta z,ez)\) to the last two raw registers and \(Mz\) to the carrier. Apply the vertex Fourier transform and read the three raw registers. For a true outcome \((h,\tau,b)\) outside the syndrome image the operator vanishes. Otherwise choose any \(o\) with \(\delta o=\tau\). In each contributing term,
\(X^{Mz}E|0\rangle=X^{Mo}E|e(z+o)\rangle\).
Consequently the conditional column equals
\[
             X^{Mo} E\,\mathcal R_{h,o,b}\,\chi_j,
  \qquad
  (\mathcal R_{h,o,b})_{y,u}=2^{-|V|}
   \sum_{\substack{\delta z=\tau,\ u+ez=b\\e(z+o)=y}}(-1)^{h\cdot z}.
\]
Both Fourier amplitudes are included.

Suppose the observed outcome \((a,\sigma,b')\) differs in at most \(i\) bits. The controller forms \(q=\operatorname{answer}(\sigma)\). Apply \(X^{Mq}\) and then a physical lift of the logical Pauli with labels \(b'+eq\) and the diagonal estimate from \(a\). Such lifts exist for every label by translation of representatives and extension of a binary functional off the codeword space. Their weights may be large. Each is a parallel one-site operation of bounded depth.

The filling estimate gives a choice of true origin with \(|q+o|\le Ui\). Commute the lifted Pauli past \(X^{M(q+o)}\), absorbing the sign in the scalar. The raw diagonal estimate then leaves logical weight at most \(i+DUi+2id\) and physical weight at most \(DUi\). Thus, whenever \((1+DU+2d)i\le R\), every contribution has the form required in \hyperref[sec:40]{\S\ref*{sec:40}}. This accounts for the ideal response to a corrupted report. The physical response lemma of \hyperref[sec:32]{\S\ref*{sec:32}} charges faults during the entire interval, including the response itself and all spectator sites.

\subsection{Realization on the carrier}\label{sec:43}

Use the very weight-sixteen zero- and one-cochain charts of the assembly. Write \(Y_j\) for its complementary two-forms, \(F\) for the binary basis, \(z\) for the chosen top, and \(\ell\) for the binary functional with \(\ell(1)=1\). The three maps of \hyperref[sec:42]{\S\ref*{sec:42}} are the vertex differential, evaluation on \((z,i)\) followed by \(\ell\), and
\[
       Mv=\operatorname{encode}_{F}\big((v\smile Y_j)_j\big)
\]
in the complementary memory. In the last formula, first restore the whole zero-cochain from its chart. This defines a physical map on every syndrome. The evaluation of an arbitrary zero-cochain uses the empty face at the all-false corner. On a section it gives its value at the top. The degree-eight lift supplies the product probes of the diagonal estimate because evaluation commutes with multiplication and \(\ell\) fixes binary scalars.

To see locality, take one input bit. Away from its accessible tops its zero-cochain is zero in every face and corner coordinate. The cup formula uses the same top on both factors, so the product is zero there as well. Any nonzero output coefficient is detected at some top accessible to that coefficient. Thus any nonzero matrix entry has a common incident top. The forward spread is bounded by the number of tops at the input times the number of output coefficients per top. Interchanging the roles gives the transpose bound. The evaluation map has the same proof with a single output bit per chosen top. For the differential the neighbouring-face bounds apply directly. All these numbers are fixed before the truncations. The nearest-report rule uses the weight-sixteen filling estimate on the single vertex chart.

If the differential vanishes, the cochain is a section \(f\). Then \(Mv\) is precisely the original placement of \(f\) in the complementary memory. Its class there is the label of \(f\) under the installed dictionary. Passing to the carrier quotient reads \((\ell(f(z,i)))_i\), which is \(ev\). Therefore \(Mv+\operatorname{rep}(ev)\) belongs to the carrier shifts. This verifies the last compatibility equation without choosing a second basis of cohomology.

The vertex and syndrome charts are already counted in the storage. The cardinality of the logical index set is bounded by that of the physical carrier since distinct labels have distinct binary representatives. The carrier lies within the import allocation. Its area plus the three raw registers therefore fits in twice the storage. Both admissions in \hyperref[sec:41]{\S\ref*{sec:41}} use these same counts, spreads and filling estimate. This supplies the phase hypothesis in \hyperref[sec:39]{\S\ref*{sec:39}}.

\section{Joint output and private reset}
\subsection{The joint channel}\label{sec:44}

A measurement of the separated block can disclose the old word in the physical history even when the public report omits it. A reset of its physical sites transfers the old contents to an inaccessible bath.

Write \(J:A\otimes D\to P\) for a boundary isometry. The auxiliary space \(D\) includes the syndrome, unused work and current adversary memory. For a suffix at a fixed public outcome let \(F\) be its physical process including the decoder, adversary output and a label for the physical history. Let \(G\) be its requested logical operation. The factorization for a channel \(H\) on the auxiliary input is
\[
          F\big(J(x\otimes y)J^\dagger\big)=G(x)\otimes H(y)
\]
for every pair of matrices \(x,y\). Matrix units span, so the equality extends to arbitrary correlations and remains true after adjoining any reference.

Suppose the ideal instrument has one operator \(V_z\) per report and linearly independent nonzero effects. On the incoming chart the actual operators factor as \(J'(V_z\otimes M_{zi})\). Completeness and independence give \(\sum_i M_{zi}^\dagger M_{zi}=I\) for \(V_z\ne 0\). After actual path \(i\), the continuation channel can be any \(H_i\) supplied by the inductive hypothesis at the physical history of that path. The new auxiliary channel is
\[
          y\longmapsto\sum_i H_i(M_{zi}y M_{zi}^\dagger).
\]
If \(V_z=0\) both operations vanish and a constant channel works. Independence is checked at the free input of each such instrument, before pulling it back through any preparation. This permits equal effects on the original logical input after a reset.

At the terminal cut, the decoder together with the identity on memory and the recorded history has the identity logical marginal on the chart. For each auxiliary basis input, the sum of outer products of the vectorized logical Kraus matrices equals the rank-one outer product of the vectorized identity. Every term lies on the same line. Combining coefficients across auxiliary inputs gives the factorization. Testing off-diagonal matrix units gives trace preservation on the auxiliary factor. Initial faults enter by the one-outcome normalization. Induction over the public cut uses only histories up to that boundary. One can label the physical past by a member of the finite set of possible histories of the compiled cut. This set is specified before choosing the noise.

For the special reset step let the incoming chart have domain \((A\otimes B)\otimes D\) and the outgoing one \(L:A\otimes E\to Q\). Write \(K_z\) for the reset Kraus operators. Their index \(z\) is hidden. It suffices to find an isometry \(U:B\otimes S\to Z\) into the hidden index space and operators \(H_i:D\to E\) such that
\[
 K_zJ=\sum_{b,i}U_{z,(b,i)}L\big((I_A\otimes\langle b|)\otimes H_i\big).
\]
Multiplying the two amplitudes and summing over \(z\) eliminates mixed indices by \(U^\dagger U=I\). The result is the logical partial trace over \(B\) tensored with \(y\mapsto\sum_i H_i y H_i^\dagger\), embedded by \(L\). Testing a single trace-one matrix on \(A\otimes B\) and every auxiliary matrix proves that this last map is trace preserving.

The last test permits the phase and syndrome pair to depend on the input syndrome. The isometry on the hidden index must be common to every column.

\subsection{Reset of one register of a pair}\label{sec:45}

Place two full CSS blocks on \(I\sqcup J\), with possibly smaller input promises represented by isometries \(A\to L_I\) and \(B\to L_J\). Denote the remaining physical sites by \(P\). At the erasure boundary reset every site of \(J\sqcup P\) with no gates and an empty read mask. A fresh fault still occurs. This leaves the data ports of the first block fixed.

First omit that fresh fault. A basis column of the auxiliary space consists of a syndrome of the joint block, a word \(y\) on \(P\) and a memory basis vector. Its minimum Pauli representative restricts to two errors, each of weight at most the incoming radius. Translate them using the distance of the two full blocks. The resulting column factors as a phase times the two syndrome columns with labels \(i,j\), together with the unchanged word and memory vector. This follows by splitting the Pauli character across the disjoint sites and multiplying the CSS entries. It uses no product assumption on the syndrome state. In particular, the two chosen representatives need not be the restrictions of the joint leader.

In \hyperref[sec:44]{\S\ref*{sec:44}} use \(S\) consisting of the right syndrome and the spectator word. For \(U\), take the right syndrome embedding restricted by its input promise, carry \(y\) unchanged, and permute coordinates to the physical reset indices. This is an isometry on the whole space of the right logical word, right syndrome and spectator. The surviving auxiliary label consists of \(i\), zero on \(J\sqcup P\), and the original memory vector. The phase enters the auxiliary map. Evaluating at the old physical string extracts exactly the column of \(U\) labelled by the right logical input and \((j,y)\). Thus the column test of \hyperref[sec:44]{\S\ref*{sec:44}} holds for all columns at once.

The fresh fault is handled separately. Every Pauli term sends a spectator word to another spectator word with a phase. The left displacement has weight at most \(p\), hence the new left radius is at most \(w+p\) from any incoming radius \(w\). Span closure permits arbitrary matrix coefficients on memory. Regrouping the work positions and restoring the original label dictionary cost no slot and no radius. The history now includes one empty report.

For an arbitrary layer, first separate the old values into the right logical word and perform the above drop. For a selected Hadamard, a different use of the pair returns the unused right word in a known state. Its ordinary read can be kept, since each contraction is a scalar times the selected Hadamard. A retained read follows a selected copy. Each full word read there is either the zero operator or the required logical projector. These calculations keep the individual histories through the logical gate program. The post-reset logical operators \(P_zU\) have independent effects by orthogonality and completeness.

The three-role loader, padded routing pieces, masked phases and inverse route are unchanged. On the returned loaded subspace each unloading report acts by a scalar times the inverse. Consequently the complete operation on that port, before the last retained read, factors path by path. The identity also holds for a single vertical position, a partially occupied last segment or an empty routing list. The installed array, label convention and recovery constant are common to all the calls.

Let \(s_0\ge1\) be the bank's slot allowance and \(b_0\) its residual multiplier. Put \(w=b_0s_0p\). Require the bank admission inequality at \(2p\), which gives \(w+p+s_0p\le\mathrm{cap}\). This includes the fault slot between separation and the next protected operation. With cost \(q\) for the aligned operations and total diagonal cost \(k\), the layer uses at most \(24q+k\) units and one physical slot. The original uniform allowance absorbs the doubled denominator and this extra slot. The admissible fraction is independent of the circuit length.

\subsection{Proof of Theorems A and A.1}\label{sec:46}

The spacing, fields, tests and local operations are independent of the two truncation depths and the logical circuit.

\paragraph{Uniform parameters.} Choose an odd spacing \(M=2(8\mu+5)+1\), where \(\mu\) is the mixing constant for five directions. For the field scale choose \(\nu\ge18\) so large that \(2^\nu\) reaches the return cutoff for five walking and two stationary places. Use \hyperref[sec:6]{\S\ref*{sec:6}} to obtain one system of places. Fix the common extension field with the plan of \S\S\hyperref[sec:17]{\ref*{sec:17}}-\hyperref[sec:22]{\ref*{sec:22}}, a binary basis, a functional \(\ell\) with \(\ell(1)=1\), and the pair of active directions \(\{0,1\}\). Choose the tests of \hyperref[sec:13]{\S\ref*{sec:13}} once. Their lifts, the fixed active pair and the two placements are independent of depth.

\paragraph{Physical realization.} For positive horizontal and vertical depths \(e,g\), the live rectangle uses the two groups at \(e,g\). The code uses the group at \(e,g+4\). This surplus is exactly the room used in \hyperref[sec:37]{\S\ref*{sec:37}}. Raise the minimum horizontal depth so the latter group has order at least \(a\) in \hyperref[sec:39]{\S\ref*{sec:39}}. Choose \(R\) by that section. The construction in \S\S\hyperref[sec:23]{\ref*{sec:23}}-\hyperref[sec:36]{\ref*{sec:36}} gives data and carrier registers on this group. By \hyperref[sec:43]{\S\ref*{sec:43}} the raw map uses their complementary word and their quotient dictionary. Apply the two admissions of \hyperref[sec:42]{\S\ref*{sec:42}}, the controlled comparisons of \hyperref[sec:41]{\S\ref*{sec:41}} and the coherent composition in \hyperref[sec:40]{\S\ref*{sec:40}}. This gives the phase operation on the required data register, at a cost independent of both depths. The three views of \hyperref[sec:38]{\S\ref*{sec:38}} therefore refer to the same data, including the same binary coordinates at the root.

The width and global allowance follow from \hyperref[sec:39]{\S\ref*{sec:39}}. Use the strengthened reset in \hyperref[sec:45]{\S\ref*{sec:45}} on that hardware and retain the ordinary reports of every other operation. Sections~\ref{sec:4} and~\ref{sec:5} give a protected response to each requested layer. The incoming span, outgoing span, cost and graph of the response hold for every actual history. Thus it can be supplied to the induction of \hyperref[sec:44]{\S\ref*{sec:44}} even when the next instruction depends on a retained read and changes every partner.

\paragraph{Selecting the width.} For \(L,r\ge1\), take the first admissible depths reaching horizontal size \(m\ge L\) and vertical size \(s\ge r\). By \hyperref[sec:5]{\S\ref*{sec:5}} the two overshoots are bounded by constants. Choose one integer \(K\) covering both overshoots, the operation cost, the degree, the depth constant for the horizontal route, the ratio of installed width to \(ms\) and the bank's fault denominator. We have
\[
 Lr\le ms\le N\le Kms\le K^3Lr .
\]
The choice \(C=K+K^3+(32+2K)K\), after the fixed enlargement needed for routing, covers this width bound, the physical layer cost of \hyperref[sec:4]{\S\ref*{sec:4}}, and twice the original fault denominator. Since \(K\) was bounded in terms of the fixed family, this \(C\) can be chosen before \(L,r\).

\paragraph{Restricting the ports.} Embed the \(L\) labels as the first \(L\) of the \(m\) positions. Prepare the others at zero, extend every request by idles there and use the fixed decoder followed by dropping those extra logical positions. This is again a CSS input with all work in zero. For each selected prefix the extended ideal operation on this input returns zero on the unused labels. Composition with the fixed drop thus recovers the desired operation. This argument applies with every record label and memory channel left in place. The graph, physical fault bound and physical reports are unchanged.

The construction satisfies Theorems A and A.1 with the same \(C\). For \(d\ge1\), Theorem C and \(N\le CLr\) give the matching lower bound \(D_Q\ge d\,b(L,r)/(10a(C)C)\) in the worst case.\proofend

\section{Exact simulation of the final channel}\label{the}

For a list of adjacent equal pairs of CX matchings the identity circuit
has the correct final channel at zero noise. For a list of arbitrary
matchings interleaved with \(H\) and \(T\), the final channel can
determine the entire ordered list.

\begin{samepage}\begin{terminal}
Fix \(L\ge1\), the Clifford+T row and an installation on \(N\) sites of maximum degree at most \(C\). The encoding, ports and decoder are fixed. For each length-\(d\) list of disjoint gate-only layers allow a separately chosen legal adaptive physical program of depth at most \(t\). At zero noise require only its final decoded channel, averaged over private outcomes, to equal the target on arbitrary logical inputs. No common strategy or intermediate correctness is required. If all such lists are attainable, then for \(d\ge1\) and \(2h\le L\),
\[
  (h!)^{\max\{1,\lfloor d/3\rfloor\}}\le 2^{a(C)Nt},
  \qquad dL\lambda(L)\le50\,a(C)Nt\quad(L\ge32).
\]
The second bound uses the largest allowed \(h\). All constants are independent of the horizon.
\end{terminal}\end{samepage}

\textit{Proof.} Reserve \(h\) controls \(c_i\) and \(h\) data wires \(y_j\). A letter \(\sigma\) is a permutation. Apply \(H\) to all data wires, then \(T\) to all data wires, then the disjoint gates
\[
                    \mathrm{CX}(c_{\sigma(j)},y_j),\qquad 1\le j\le h .
\]

Set control \(i\) to one and all other wires to zero. On this input the controls are unchanged and the data remain a product. Wire \(j\) experiences \(X^b T H\) with \(b=1\) precisely when \(\sigma(j)=i\). The strings of these bits over the rounds, for all \(i,j\), specify all the permutation matrices.

Start the Bloch vector at \((0,0,1)\). Use the usual \(Y\) convention and \(T=\mathrm{diag}(1,e^{i\pi/4})\). After \(k\) rounds scale the vector by \((\sqrt2)^k\). A Hadamard sends \((x,y,z)\) to \((z,-y,x)\), the phase rotates through \(\pi/4\), and \(X\) changes the signs of the last two coordinates. Including the next scale factor gives
\[
        S_b(x,y,z)=\big(z+y,\;(-1)^b(z-y),\;(-1)^b\sqrt2\,x\big).
\]

In \(\mathbb Z[\sqrt2]\) reduce \(a+b\sqrt2\) to \(a\bmod 2\). The initial residue is \((0,0,1)\). Either step gives \((1,1,0)\) and either step preserves that residue thereafter. If \(S_0v=S_1w\), the first two coordinates give
\[
                 v_z+v_y=w_z+w_y,\qquad v_z-v_y=w_y-w_z.
\]
Thus \(v_y=w_z\), impossible for predecessors of the same length, including length zero. Each \(S_b\) is invertible. Removing the common last bit inductively recovers the whole word. Thus equality of channels implies equality of the permutations in every round.

In the column for the chosen input, hold all output bits except \(j\) fixed and write the two amplitudes as \(u,v\). For \(s=(\sqrt2)^k\) every such pair obeys
\[
          \begin{pmatrix}z&x-iy\\x+iy&-z\end{pmatrix}
          \binom{u}{v}=s\binom{u}{v}.
\]
Here \(i\) in the matrix denotes the imaginary unit. Zero pairs satisfy the equation. Gates on other data wires take linear combinations of pairs. The unchanged controls select the stated CX action on every supported row. The three gates on the observed wire give the recurrence above. Some pair is nonzero by unitarity. Two candidate vectors at the same scale would give a difference matrix killing this pair, with determinant minus the squared distance between the vectors. Hence they coincide. Multiplying the column by any nonzero complex scalar preserves the test.

There are consequently \((h!)^q\) distinct channels for \(q\) rounds.
For \(d\ge3\) take \(q=\lfloor d/3\rfloor\) and append empty layers.
For \(d=1,2\) use a single CX matching, padded if necessary.
For each target pick a nonzero fine execution. By the rank-one argument of Theorem B, its product on the encoded input, followed by any one decoder operator, is a scalar times the target unitary. At least one scalar is nonzero by completeness. The physical path fixes all these products even if the program choosing it changes. Sharing a path would thus give identical final channels. The path count in Theorem B proves the first inequality. No logical boundary has to be located in the path. Now take \(h=\lfloor L/2\rfloor\) and use \(\log_2(h!)\ge L\lambda(L)/10\) for \(L\ge32\) and \(d\le5\max\{1,\lfloor d/3\rfloor\}\).\proofend

At \(N=\Theta(Lr)\), \(1\le r\le\lambda(L)\), worst-case depth is \(\Theta(d\lambda(L)/r)\) for \(L\ge32\). The installation of Theorem A attains this order under the full fault budget by discarding the intermediate outputs. When \(r/\lambda(L)\) grows without bound, Theorem E alone gives no uniform lower bound proportional to \(d\).

\paragraph{Short paths.} Call a word exceptional if some exact program for it has some nonzero fine path of length at most \(t\). Its other paths have no length restriction. The same injection bounds the number of exceptional words among the \(M^q\) full words by \(2^{a(C)Nt}\), where \(M=h!\). For \(M\ge2\) and \(t=\lfloor q\log_2 M/(2a(C)N)\rfloor\), the exceptional fraction is at most \(M^{-q/2}\).

\subsection{Separation of the rotation words}\label{shrinking}
Single-qubit normal forms for \mbox{Clifford+T} also use reduction
modulo an ideal in the coefficient ring~\cite{MA,GS}.
Li~\cite[\S IV]{LiExact} treats complexity growth for a discrete
universal gate set. The recurrence for the matchings gives \(h!\)
choices per round at fixed width \(2h\).

For any fixed width, compactness prevents an infinite sequence of
channels with fixed positive pairwise separation. The loss of separation
already occurs on four wires. Write 0 for the identity matching and
1 for the exchange. Take the chronological word
\(00011010101011000\) and its complement. Form their one-wire products
\(A,B\) of \(X^bTH\). Two control sectors give identical outputs and
the other two interchange \(A,B\). Thus the normalized Choi overlap is
\[
   \frac{1+\lvert\operatorname{tr}(A^\dagger B)/2\rvert^2}{2}
       =\frac{65529}{65536}.
\]
The trace distance \(\sqrt{1-(65529/65536)^2}\) is less than \(1/16\).

\paragraph{Quantitative separation.}
Distance means half the trace norm on normalized Choi states.
For \(q\ge1\) rounds any two different words have distance at least
\(2^{-q-5/2}\). The count \((h!)^q\le2^{a(C)Nt}\) therefore persists
at error at most \(2^{-2q-8}\) with the same fixed interfaces.

Choose a data wire and a round in which the controls differ between the two words. For half the computational basis inputs those two control bits differ. On each such input the observed wire sees different bit strings. Its initial vector is \(e_z\) or \(-e_z\), so the parity proof still applies by linearity. A differing scaled coordinate has difference \(\alpha\in\mathbb Z[\sqrt2]\). Conjugating \(\sqrt2\) to \(-\sqrt2\) leaves both step matrices orthogonal up to a factor \(\sqrt2\). Thus
\[
      |\overline\alpha|\le 2(\sqrt2)^q,\qquad
      |\alpha\,\overline\alpha|\ge1 ,
\]
where the bar denotes this algebraic conjugation and the product is a nonzero integer. After undoing the scale, the Bloch distance is at least \(2^{-q-1}\). The pure-state trace distance is half that distance and can only increase on including the other wires. For unitaries \(U,V\), Cauchy--Schwarz bounds \(|2^{-L}\mathrm{tr}(U^\dagger V)|^2\) by the mean squared column overlap. Its deficit from one is at least \(2^{-2q-5}\), as claimed.

As in Qian's proof~\cite{Qian}, test the averaged Choi state with the pure target projector. At error \(\epsilon\) some normalized transcript must pass with probability at least \(1-\epsilon\), hence has distance at most \(\sqrt\epsilon\) from the target~\cite{FvdG}. Two such radii sum to less than the separation. The transcript fixes this state, giving one witness per target. There is no guarantee about every nonzero branch under approximation.

\section{Approximation at constant error}\label{thf}
The CZ construction of Qian~\cite[Eq.~(1)]{Qian} has constant separation
with \(2ds\le L\) wires allocated to \(d\) layers of matchings on sets
of size \(s\). An address register allows independent choices of a
block of matchings at each address. Two resulting channels can agree on
most addresses. The number of tables agreeing on a specified fraction
of the addresses is bounded by a binomial count.

\begin{samepage}\begin{accuracy}
In Theorem E allow normalized Choi trace distance at most \(1/16\) at the final output. For every \(L\ge1024\) and \(1\le d\le 2^{\lfloor L/8\rfloor}\), the worst physical depth satisfies
\[
                      dL\lambda(L)\le32768\,a(C)Nt.
\]
\end{accuracy}\end{samepage}
In particular the same constant works for every fixed polynomial range. For integer \(A\ge0\) it suffices to take \(d\le L^A\) and \(L\ge\max(1024,2^{16A})\). Theorem A still supplies the upper bound. The order is therefore sharp through \(N=\Theta(L\log L)\) in this depth range.

\subsection{Decoded Choi states}\label{effect}
Write \(n_0=2^L\). Use half the trace norm on Choi states of trace one. For a target basis permutation \(f\) and an operator \(K\) write
\[
  P_f(K)=\left|\sum_x K_{f(x),x}\right|^2,\qquad W(K)=\sum_{x,y}|K_{y,x}|^2 .
\]

With \(v_K(x,y)=K_{y,x}\), the decoded Choi matrix is
\(\rho=n_0^{-1}\sum_{ij}v_{K_{ij}}v_{K_{ij}}^\dagger\).
The encoder is isometric, all physical alternatives together are
trace preserving and the fixed decoder includes discarding the work.
Hence \(\operatorname{tr}\rho=1\). For a Hermitian difference of two
states, the projection onto its positive eigenspace attains half its
trace norm. Thus the trace-distance hypothesis controls every binary
test.

Resolve the execution as in Theorem B, writing \(K_{ij}=D_jM_iV\). The projector onto the ideal Choi vector passes with probability \(\sum_{ij}P_f(K_{ij})/n_0^2\). Hence this probability is at least \(15/16\), and \(\sum_{ij} W(K_{ij})=n_0\). Following Qian~\cite{Qian}, keep one good physical transcript \(i\). Since \(119/128<15/16\), we may require
\[
          128\sum_j P_f(K_{ij})>119\, n_0\sum_j W(K_{ij}).
\]
The physical record determines the whole family indexed by \(j\),
so that no decoder index enters the transcript count.

If \(f,g\) agree on \(H\) inputs, then \(P_f(K)+P_g(K)\le(n_0+H)W(K)\). Indeed the two vectorized permutation matrices have squared norm \(n_0\) and inner product \(H\). Their two-by-two Gram matrix has largest eigenvalue \(n_0+H\). Thus two targets sharing a good record agree on \emph{more} than \(55/64\) of the basis inputs. Tiny, unrepresentative branches need never be selected.

\subsection{Reversible evaluation with borrowed registers}\label{shorttable}
Use \(h\) positions in each of five banks, an \(m\)-bit address, \(m+1\) temporary bits and two tag bits. This takes \(5h+2m+3\) wires. Other wires stay idle. Index each bank cyclically modulo \(h\). For \(1\le b\le h\) choose distinct shifts \(s_1,\ldots,s_b\). A block \(W\) consists of \(b\) independent permutations \(\sigma_i\). On the two input banks \(X,Z\) define
\[
          Q_W(X,Z)_j=\sum_{i=1}^b X_{s_i+j}Z_{\sigma_i(j)}\pmod 2 .
\]
A single Toffoli layer per shift adds this block to a third bank \(B\). The triples are disjoint within each layer. This is already the target circuit for short depths.

\paragraph{Longer circuits.} Put \(q=2^m\). A table \(T\) assigns a block to each address. Write \(A\) for the input address and \(\tau\) for the OR of the two tag bits. For each possible address \(u\), let \(v_u=\tau\,{\bf1}_{A=u}\). The update at \(u\) adds \(v_u Q_{T(u)}\) to a fourth bank \(Y\) and restores all other registers. Summing these updates leaves exactly \(\tau Q_{T(A)}\) added to \(Y\).

\paragraph{Selecting an address.} The fifth bank \(F\) holds arbitrary bits. The following circuit adds \(v_u\) to all of them. First define a reversible sweep on temporary bits \(w_0,\ldots,w_m\). For \(k=m-1,\ldots,0\) add \({\bf1}_{A_k=u_k}w_{k+1}\) to \(w_k\). Equality to one costs a Toffoli. Equality to zero costs that gate and a CX from \(w_{k+1}\). Add the resulting \(w_0\) to all \(h\) flags by successive CX gates and undo the sweep. This costs at most \(4m+h\) layers.

Changing just the initial \(w_m\) by a bit \(z\) changes the distributed value by \(z\,{\bf1}_{A=u}\), by following the difference down the sweep. Toggle \(w_m\) by \(\tau\), run the sweep with distribution and reversal, undo the toggle and run the same procedure again. Each toggle costs three gates since the OR of \(a,c\) is \(a+c+ac\) in the binary field. The unknown initial values cancel. The cost is at most \(8m+2h+6\).

\paragraph{Using the flags.} In \(b\) layers add \(Q_{T(u)}\) to \(B\). Add the coordinatewise product \(F B\) to \(Y\) by one Toffoli layer. Repeat these two operations. The net addition is \(FQ_{T(u)}\). Now use this subroutine twice, once with \(v_u\) added to the flags and once with the original flags, restoring them between uses. The cost per address is at most
\[
        2(8m+2h+6)+2(2b+2)=16m+4h+4b+16 .
\]

These operations permute basis states without relative phases, so the
calculation holds on superpositions and with entangled spectators.

In the normalized Choi state the fraction of basis inputs with \(k\)
specified zero bits is \(2^{-k}\). The two cancellations give the same
update for every initial value of the temporary registers.

\subsection{Agreement of quadratic tables}\label{separation}
\paragraph{Separation.} If two blocks differ, choose \(i,j\) with \(\sigma_i(j)\ne\sigma'_i(j)\). The coefficient of \(X_{s_i+j} Z_{\sigma_i(j)}\) in the difference at output \(j\) is one. A different row cannot cancel it because the shifts are distinct. Fix every other input. Over the four settings of these two bits, the parity of the four differences is one. At least a quarter of the inputs therefore distinguish the two blocks. This is the degree-two case of the binary Reed--Muller distance bound~\cite[Prop.~1.2]{RM}.

Suppose two tables differ at \(r_0\) addresses. The tags activate on three quarters of all inputs, independently of the address. The output permutations thus disagree on at least \(3r_0/(16q)\) of the computational basis. The same estimate holds with \(q=1\) for the unconditional short circuit. Sharing a good record forces \(4r_0<3q\).

\paragraph{Multiplicity.} Set \(M=(h!)^b\). Assign each of the \(M^q\) tables a good record. Within each nonempty class choose a representative table. A table can be specified by the record, a \(q\)-bit mask of changes from its representative, and at most \(\lfloor 3q/4\rfloor\) replacement blocks in known order. Pad the replacements if needed. Theorem B counts the records, giving
\[
                M^{\,q-\lfloor3q/4\rfloor}\le 2^{a(C)Nt+q}.
\]

\paragraph{Depth bound.} Set \(h=\lfloor L/8\rfloor\). For \(d<32h\) use \(m=0\) and \(b=\min(d,h)\), with the short circuit. Otherwise put
\[
        b=h,\qquad m=\left\lfloor\log_2\left\lfloor d/(32h)\right\rfloor\right\rfloor .
\]
Then \(m\le h\), there is room for the registers and each address costs at most \(32h\). The circuit fits in \(d\) layers. Pad it with empty layers. In both cases \(d\le64qb\).

With \(E=(\lfloor\log_2(2h)\rfloor-2)\lfloor 2h/4\rfloor\), the factorial estimate gives \(\log_2(h!)\ge E\ge8\). Also \(L\lambda(L)\le64E\), since \(L\le9h\), \(h\ge128\) and \(\lambda(L)\le2(\lfloor\log_2(2h)\rfloor-2)\). Absorb \(q\) into \(qbE/4\) to get \(qbE\le8a(C)Nt\). Hence \(dL\lambda(L)\le32768a(C)Nt\). For its polynomial specialization let \(k=\lfloor\log_2 L\rfloor\ge16A\). Then \(8(k+1)A\le k^2\le2^k\le L\).\proofend

\paragraph{Other interfaces.}
The same two-projector estimate works with Qian's wider transcript
count~\cite[Eq.~(1)]{Qian}. Substituting
\(O(Nt\log(2+\Delta))+\log_2 B+2\log_2(L!)+2L\log_2 24\)
for \(a(C)Nt\) charges degree \(\Delta\), a menu of \(B\) interfaces
and the free boundary frames. For bounded \(d\), the two permutation
terms alone are of order \(L\log L\).

\section{Covering numbers for states and permutations}\label{thg}
Consider the unitary logical library \(H,S,T,\mathrm{CX},\mathrm{CCX}\) with
unrestricted logical connectivity. Let \(S_{d+1}\) consist of the output states of circuits of depth at most \(d+1\) on \(|0^L\rangle\). Let \(R_d\) consist of the normalized Choi states of circuits of depth at most \(d\) whose unitaries permute the \(2^L\) computational basis strings. The reference register is retained.

Let \(H_\epsilon\) be the base-two logarithm of the least number of
trace-distance balls of radius \(\epsilon\) covering a family.
Centers may be arbitrary density matrices.

\begin{samepage}\begin{entropy}

Fix \(0<\epsilon<1\). For sufficiently large \(L\), uniformly over
all integers \(d\ge1\),
\[
\begin{aligned}
 H_\epsilon(S_{d+1})&=\Theta_\epsilon(K_S),&
 K_S&=\min\{dL\log L,\,2^L\},\\
 H_\epsilon(R_d)&=\Theta_\epsilon(K_R),&
 K_R&=\min\{dL\log L,\,L2^L\}.
\end{aligned}
\]
\end{entropy}\end{samepage}

On the zero input one layer can only put a subset of the wires in
\(|+\rangle\), so the logarithm of the number of one-layer outputs
is at most \(L\). One additional layer suffices to prepare a uniform
superposition of the input addresses to a reversible table.

\paragraph{Upper bounds.}
A list of \(d\) layers has a description of length \(O(dL\log L)\)
in the finite logical library. The synthesis bounds of~\cite{YZZ}
allow continuous one-qubit operations. For states, take a maximal
\(\epsilon\)-separated set in Euclidean norm on the complex unit sphere.
Disjoint balls of radius \(\epsilon/2\) in real dimension \(2\cdot2^L\)
give at most \((1+2/\epsilon)^{2\cdot2^L}\) points. The net covers
pure states since vector distance bounds trace distance. For \(R_d\)
there are at most \((2^L)!\) permutations.

\subsection{Projector tests on graphs of functions}\label{test}
Put \(\eta=1-\epsilon\) and choose an integer \(p\ge0\) with \(a=2^{-p}\le\eta\). The ideal vectors are uniform superpositions over graphs of functions
\[
       |f\rangle=|X|^{-1/2}\sum_{x\in X}|x,f(x)\rangle .
\]
The overlap of two such vectors is their fraction of agreeing inputs. A reversible XOR computation \(y\mapsto y+f(x)\) has the same overlap between normalized Choi vectors. Include the original target and all borrowed bits as additional uniform input labels. Matching labels and outputs is equivalent to matching increments. Fixed duplicate labels can be added by an isometry.

A density matrix \(\rho\) at distance at most \(1-a\) from the target has \(\langle f|\rho|f\rangle\ge a\), by testing the target projector. Here distance means half the trace norm. Purify \(\rho\) and store real and imaginary parts under an extra hidden index \(r\). For a nonzero unnormalized real array \(v\) the acceptance probability is
\[
 P_f(v)=\frac{\sum_r(\sum_x v(x,f(x),r))^2}
 {|X|\sum_{x,y,r}v(x,y,r)^2}.
\]

We may project onto the fixed span of the allowed basis labels and
renormalize. This only increases acceptance. A zero projection cannot
pass. In the XOR Choi test we retain the original labels and subtract
the original target from the new target. The unchanged wires merely
duplicate input labels. This fixed isometry exposes the increment
without using the function being tested.

\paragraph{Multiplicity of a center.} Suppose each target in a family of size \(T\) has at most \(B\) neighbors with overlap strictly larger than \(a/4\), counting itself. For every fixed \(\rho\), at most \(4B/a\) targets have expectation at least \(a/2\). Indeed let \(S\) be the passing set, \(s=|S|\), and let \(q(x,y)\) be the square root of the corresponding diagonal entry of \(\rho\). By the triangle inequality applied to the hidden vectors, \(\langle f|q\rangle\ge\sqrt{a/2}\) for every passing target. Thus
\[
       s^2 a/2\le\left\|\sum_{f\in S}|f\rangle\right\|^2
                    \le s B+s^2 a/4 .
\]
Here \(\|q\|=1\) and the upper bound counts the ordered pairs with large overlap separately. The inequality uses only nonnegativity of the graph amplitudes and allows repetitions in the indexed family.

\paragraph{Moment bound.}
Choose a positive integer \(k\) such that
\begin{equation}\label{budget}
               4B/a\le T(a/2)^{2k}.
\end{equation}
Every mixed center covers at most a \(2^{-2k}\) fraction of the
indices, so \(H_\epsilon\ge 2k\).
For any normalized candidate, at most \(4B/a\) scores exceed \(a/2\)
and none exceeds one. Splitting the sum at that threshold gives
\begin{equation}\label{moment}
                    \sum_f P_f^{2k}\le 2T(a/2)^{2k}.
\end{equation}

Uniform sampling of indices allows repeated outputs. In random circuit growth~\cite{Chen,LiRandom} the gate process induces the distribution. For a packing argument with a gate budget see
Zhao et al.~\cite[proof of Prop.~6]{Zhao}.

\subsection{Products of independent blocks}\label{banks}
\paragraph{Independent table entries.} Suppose \(q_0\) addresses independently choose from \(M\) blocks, distinct blocks having overlap at most \(a/8\). For overlap above \(a/4\), two tables must coincide on more than \(a q_0/8\) addresses. With \(r=\lfloor a q_0/8\rfloor+1\), a mask of matching places gives
\[
             B/T\le 2^{q_0}M^{-r},\qquad T=M^{q_0}.
\]
Choose \(\mu\) with \(M\ge2^\mu\) and set
\[
 F_p=4\cdot2^{p+3}(p+2),\qquad k=\lfloor q_0\mu/F_p\rfloor .
\]
For \(\mu\ge F_p\), we have
\(q_0+2+p+2k(p+1)\le\mu r\).
Indeed \(r>q_0/2^{p+3}\) and
\(q_0+2+p\le (p+3)q_0\).
This proves~\eqref{budget} even for a single address.

\paragraph{Block agreement.}
The quadratic block \(Q_W\) of \S\ref{shorttable} stores \(b\)
permutations on \(h\) positions at depth \(b\le h\).
Distinct blocks agree on at most \(3/4\) of the inputs by
\S\ref{separation}.
Take \(s=3(p+3)\) disjoint copies with the same block and independent data. Agreement is at most \((3/4)^s\le a/8\). Share a single \(2m\)-bit address among the copies. Conditional on that address the bank inputs are independent.

\paragraph{Address test with borrowed bits.} Split the key into halves of \(m\) bits. Test one half by borrowing the other and a spare as \(w_0,\ldots,w_m\). For \(i=m-1,\ldots,0\) add \(w_{i+1}\) to \(w_i\) when bit \(i\) matches. A zero control takes one CX and one CCX. Copy \(w_0\) by CX to a flag and undo the sweep. Invert \(w_m\) before the first sweep and invert it back before repeating the whole sweep procedure. Only a complete match propagates this difference. Each half test costs at most \(8m+10\), using \(X=HS^2H\). Toggle the left flag, add the product of both flags to a mark, toggle the right flag, and add the product again. Repeat these four operations. The net addition to the mark is the product of both match bits. Both flags and the spare return unchanged.

\paragraph{Controlled block evaluation.} Add the block to an arbitrary temporary bank. Add that bank times the mark to the output using \(sh\) successive CCXs. Repeat to cancel the temporary data. Do this once after toggling the mark and once after restoring it. The sole effect is the block increment on a matching address. With four extra bits, this gives
\[
  L_{\rm used}=2m+4+4sh,\quad
  d_{\rm used}\le 4^m(64m+88+4b+4sh).
\]
For \(m=0\) the basic block alone costs \(b\). Preparing the uniform superposition over the graph uses one initial layer of Hadamards on the address and data. All other logical bits begin at zero.

For initial mark \(v\), temporary data \(u\) and desired block \(Q\),
a visit with mark \(c\) adds \(c(u+Q)+cu=cQ\).
If \(e\) is the address match, the two visits add
\((v+e)Q+vQ=eQ\). The \(sh\) transfers are serial because they use
the same mark. In the logical circuit, every borrowed bit is restored.

\section{Reversible table lookup}\label{lookup}
\begin{samepage}\begin{lookupthm}

Every table \(f:\{0,1\}^n\to\{0,1\}^w\) admits the exact update
\((x,y)\mapsto(x,y\oplus f(x))\) with five borrowed bits, restored
on every input. For \(n\ge1024,\ w\ge1\) the required depth is at most
\[
      D(n,w)=\frac{2^{26}w2^n}{n\lfloor\log n\rfloor}.
\]
The order is worst-case optimal for \(1\le w=O(n)\) with a linear
number of wires and the finite logical gate library.
\end{lookupthm}\end{samepage}

Dedicating a fraction \(\alpha>0\) of \(L\) wires to workspace
reduces the number of addresses by a factor of at least
\(2^{\alpha L}\). On the subspace where an address has a prescribed
prefix, the prefix bits are known and can be used as workspace.
Conditional reuse occurs in~\cite{Barenco,KG}. Two injections into a
common set of labels permit parallel access to the required copies.

For \(n\ge1024\) let \(t=\lfloor\log n\rfloor-6,\ u=\lfloor\log t\rfloor,\ h=2^t,\ \ell=2^u\). Split the input as \((z,a',b',r)\) of lengths \(2m,t,t,u\), padding with one ignored borrowed bit if necessary. Thus \(64h\le n\le128h\), \(\lfloor\log n\rfloor\le4\ell\) and \(14h\le2m\). Fix one prefix \(z_0\) and one output bit \(f\). Write \(I=\{0,1\}^t\), and use binary addition throughout.

\paragraph{Two injections.} Form the \(h\times h\) array of \(\ell\)-bit words
\[
             D_{ij}=(f(z_0,i+j,j,r))_{r\in\{0,1\}^u}.
\]
Pad each word with zeros to a label in \(J=\{0,1\}^{t+1}\). For each \(i\) there exist two injections \(P_i,Q_i:I\to J\) with \(P_i(j)+Q_i(j)=D_{ij}\). Choose \(Q_i(j)\) successively, avoiding previously used \(Q\)'s and previously used \(P\)'s translated by \(D_{ij}\). At most \(2(h-1)\) of the \(2h\) labels are forbidden. Repetition of a word causes no collision.

\paragraph{Computing a bit.} Flip the positions where \(z_0\) has ones. On a match all prefix bits are now zero. Use fresh slots there to prepare the indicator arrays \(A,B\) of \(a',b'\) and the indicators of \(r\). Grow each binary tree from a constant one by multiplying parents by a bit or its complement. Form all subset sums of the \(\ell\) indicators of \(r\) by successively copying or adding a new indicator. These give \(Z_c=c_r\) for every label \(c\), using its first \(\ell\) bits. The three trees and sums need at most \(4h+2\ell+2\cdot2^\ell\le8h\) slots. Copy \(A,B,Z\) to \(4h\) separate slots, even for repeated functions. Use \(h\) lanes and one parity bit, within \(14h\) slots altogether. Compute
\[
 S_j=\sum_{i\in I} A_{i+j}\big(Z_{P_i(j)}+Z_{Q_i(j)}\big),
 \qquad \sum_{j\in I}B_j S_j=f(z_0,a',b',r).
\]
For each \(i\) use two layers of disjoint CCXs, one per injection. Accumulate parity serially in \(h\) further gates. Only \(j=b'\), \(i=a'+b'\) survives.

\paragraph{Restoration.}
Use the \tref{banks}{two-half test} to toggle the mark for \(z_0\).
Compute the parity, add its product with the mark to the output and
reverse the computation, including the initial flips. Reuse the
slots for each output. Repeat after the second toggle. Off the
selected prefix, the parity may be arbitrary but is identical on both
visits since it uses neither the mark nor the output. On the selected
prefix, the marks differ by one. The two visits restore all other bits.
Serially visit every prefix.

\subsection{Depth of the lookup circuit}\label{lookupcost}
The implementation uses four borrowed bits for the address test
and at most one to make the prefix length even. For the latter,
extend the table to be independent of the padding bit. The two
permutations, with padding zero and one, consequently act in exactly
the same way on the other registers.

\paragraph{Elementary realization.} A fresh zero wire costs at most four steps to set to zero, one, a copy, an XOR, an AND or a product with one negated input. Use \(HS^2H\) for one and CX plus CCX for a negative control. Repeated physical operands reduce by \(x+x=0\) and \(x^2=x\). The construction can pick any representative of a function on matching inputs. Distinct copies are made before parallel use. Reverse each elementary Boolean operation by itself, realizing the inverse of \(X\) again by \(HS^2H\). Thus unwanted branches acquire no relative phase.

Prefix flips cost at most \(8m\) layers. Allow \(32h\) layers for preparation, \(4h\) for copying, \(2h\) for the injective accesses and \(h\) for parity. Including toggles, the depth per prefix is at most
\[
        C=2(32m+44)+2w\big(2(8m+39h)+1\big)\le512wn.
\]

Since \(n^2\lfloor\log n\rfloor\le65536\cdot 2^{2t+u}\) and
\(2m+2t+u\le n+1\), the cost over \(4^m\) prefixes is at most
\(D(n,w)\). Each Boolean step implements a basis permutation with no
relative phase. The identity on the borrowed bits therefore holds even
for entangled inputs. For smaller \(n\), testing each address separately
suffices after enlarging the asymptotic constant. The gate count is
\(O(wn^2)\) per prefix, hence \(O(w2^n/\log n)\) overall.

\paragraph{Matching lower bound.}
A layer of bounded-arity gates from a finite alphabet on \(O(n)\) wires
has \(2^{O(n\log n)}\) descriptions. Empty layers allow padding to a
common depth. Distinct functions require distinct permutations on the
fixed wires. Counting the \(2^{w2^n}\) functions gives the lower bound
\(\Omega(w2^n/(n\log n))\).\proofend

\paragraph{Comparison with reversible synthesis.}
For earlier depth and size results see Zakablukov~\cite{Zak} and Wu
and Li~\cite{WuLi}. For total oracles with \(m\) ancillas in their
range, Nie and Zi~\cite[Thm.~1]{NZ} give size
\(O(w2^n/\log(n+m))\) and depth \(O(w2^n/(n+m))\).
For \(m=O(1)\) their depth estimate is \(O(w2^n/n)\), compared with
\(O(w2^n/(n\log n))\) with five borrowed bits. Their estimates also
apply to larger ancillary budgets and other classes of oracles.

\paragraph{Synthesis of basis permutations.}
Soeken, Abdessaied and Drechsler~\cite[Cor.~1]{SAD} decompose any
\(n\)-bit permutation into at most \(2n-1\) single-target updates.
Apply lookup on \(n-1\) controls to each, reusing the five borrowed
bits. The worst-case depth is \(\Theta(2^n/\log n)\), since counting
\((2^n)!\) targets gives the reverse inequality.

\section{Saturation of the covering bounds}\label{sat}
For fixed \(\epsilon\) the integer \(p\) in \S\ref{test} is independent
of \(L\) and \(d\). The lower bound \(H_\epsilon\ge2k\) applies whenever
\eqref{budget} holds.

\paragraph{Shallow and intermediate depths.}
Take \(d\le2^{L/2}\), \(s=3(p+3)\),
\(n=\lfloor L/(32s)\rfloor\) and \(h=2n\) in the
\tref{banks}{repeated block}. For \(d<128L\) use \(m=0\) and
\(b=\min(d,2n)\). Otherwise take \(4^m\) to be the largest power of
four at most \(d/(128L)\), and \(b=2n\).
Since \(2m\le L-4-8sn\) at large \(L\), the wires fit. The per-address
cost is at most \(128L\). In both cases \(512L\,4^m b\ge dn\).
Use \(q_0=4^m,\ M=(h!)^b\) and
\(\mu=bn\lfloor\log n\rfloor\). This gives
\(k=\Omega_\epsilon(dL\log L)\) in both experiments.

\paragraph{The state ceiling.}
Fix \(w=F_p\). For \(d\ge2^{L/2}\) take the largest integer
\(n\in[\lfloor L/3\rfloor,L-w-5]\) with \(D(n,w)\le d\).
The first index fits for large \(L\). Give every address a fresh
uniform \(w\)-bit word and perform lookup, preparing a uniform
superposition of addresses in the extra state layer. Distinct symbols
are orthogonal, so \(q_0=2^n\), \(\mu=w\) and \(k=2^n\).
At the last index \(2^n=\Omega_\epsilon(2^L)\). Otherwise
\(D(n+1,w)>d\) gives \(2^n=\Omega_\epsilon(dL\log L)\).
The XOR Choi family attains this scale as well.

\paragraph{The reversible ceiling.}
Set \(n=L-5,\ N_0=2^n\) and
\(j=\min(n,\lfloor d/D(n-1,1)\rfloor)\).
In round \(i\le j\), XOR a fresh uniform Boolean function of the
other \(n-1\) current bits into bit \(i\). Each round leaves its target
bit final. To agree with a fixed member on a subset \(S\) of input
strings, every round must give the prescribed bits on \(S\).
Conditioned on earlier rounds, the strings are distinct, so they
use at least \(|S|/2\) control strings. The conditional probability
of agreement is at most \(2^{-|S|/2}\) per round. A union bound over
subsets of size greater than \(aN_0/4\) gives, for \(j\ge16/a\),
\[
       B/T\le 2^{N_0-ajN_0/8}\le2^{-ajN_0/16}.
\]
The five restored wires multiply the agreement count and the domain
size equally. We can take \(k=\Theta_a(jN_0)\) in~\eqref{budget},
and \(jN_0=\Theta(\min\{dL\log L,L2^L\})\) here. For smaller \(j\),
\(dL\log L=O_a(2^L)\), so the preceding constructions suffice.
\proofend

\section{Physical programs with conditional output}\label{physG}

The program may depend on the complete target. The source, auxiliary
state, labelled interface and quantum readout are fixed independently
of it. Programs have finite adaptive branching, free reliable classical
control and independent classical coins. Preparation, filters and
recovery contribute to the depth. The decoder receives no additional
target-dependent information through timing or free messages.

\begin{samepage}\begin{hardware}

Fix \(0\le\epsilon<1\). For all sufficiently large \(L\) and all
\(d\ge1\), choose the two ensembles above before fixing the hardware.
For either ensemble, with \(K=K_S\) or \(K_R\), and each bounded-degree
machine with a fixed finite menu of bounded-range operations and outcomes,
all but a \(2^{-\Omega_\epsilon(K)}\) fraction of indices have the
following property. Every program of positive success probability
whose conditional output has trace error at most \(\epsilon\) puts
at least
\[
                         \frac{1-\epsilon}{1+\epsilon}
\]
of its conditional weight on paths whose quantum length \(t\) obeys
\(Nt>cK\). The positive constant \(c\) may depend on the accuracy
and fixed local parameters. The exceptional set may depend on the
machine, but is fixed before choosing programs.
\end{hardware}\end{samepage}

\textit{Proof.}
In the adaptive transcript count~\cite{Qian} take
\(k=\Theta_\epsilon(K)\) from~\eqref{budget}. A fine record
determines one conditional output, including the sum over hidden
decoder alternatives. Each site contributes only a bounded number of
bits per tick, including idles. Pad terminated records with stops.
By taking \(c\) small enough, at most \(2^k\) records satisfy \(Nt\le cK\).
The counting lemma bounds the fraction of targets on which even one
of them scores at least \(a/2\) by \(2^k(a/2)^{2k}\le2^{-k}\).
Independent coins can change weights but do not enlarge this set.

For a remaining target put \(\eta=1-\epsilon\), and let \(w\) be the
conditional weight on the longer paths. The short paths each score
at most \(a/2\le\eta/2\), whereas the mixture scores at least \(\eta\).
Therefore
\[
             \eta\le(1-w)\eta/2+w,\qquad
             w\ge\frac{\eta}{2-\eta}.
\]
This inequality holds for every positive success probability.\proofend

\subsection{Terminal depth at fixed error}\label{thstar}
With a maximally entangled input and all outcomes accepted, the
conditional output is the normalized Choi state of the averaged channel.

\begin{samepage}\begin{starbound}

For every \(0\le\epsilon<1\) there are positive constants \(B_\epsilon\)
and \(L_0\) with the following property for \(L\ge L_0,\ d\ge1\).
Fix any installation as in Theorem E on \(N\ge1\) sites of maximum
degree at most \(C\), and put \(a(C)=4(C+1)^2+5\).
For every depth-\(d\) list of unitary logical layers implementing
a permutation of basis strings, allow a separately chosen legal
adaptive physical program of depth at most \(t\). Suppose its decoded
final channel at zero noise has normalized Choi trace error at most
\(\epsilon\). Then
\[
\boxed{\ \min\{dL\lfloor\log L\rfloor,L2^L\}
             \ \le\ B_\epsilon\,a(C)Nt.\ }
\]
\end{starbound}\end{samepage}

\textit{Proof.}
Use the permutation ensemble in Theorem G. Pad each of its shorter
lists with empty logical layers to length \(d\). The padding preserves
the target matrix. For a physical program write \(M_i\) for a fine
branch and \(K_{ij}=D_jM_iV\) as in Theorem B. Put
\[
       |K\rangle\!\rangle=2^{-L/2}\sum_x |x\rangle\otimes K|x\rangle .
\]
Trace preservation gives
\(\sum_{ij}K_{ij}^\dagger K_{ij}=I\). Thus the conditional mixture
with all paths accepted has weight one and is precisely the Choi state
\(\sum_{ij}|K_{ij}\rangle\!\rangle\langle\!\langle K_{ij}|\).
In particular the readout of \(M_i\) is fixed even when the program
choosing that branch depends on the target.

The exceptional fraction is strictly less than one. Choose an index
outside it. The positive weight on long paths gives a branch of length
at most \(t\) exceeding the cost threshold. For this physical library
the path description uses \(a(C)N\) bits per tick. Absorbing the
ensemble constant gives the displayed inequality.\proofend

Every program family covering all unitary lists satisfies the same
bound. For \(N=\Theta(Lr)\), \(1\le r\le\lambda(L)\) and
\(1\le d\le 2^L/\lfloor\log L\rfloor\), Theorem A and Corollary
F\(^{\star}\) give worst-case terminal depth
\(\Theta_\epsilon(d\,b(L,r))\). For instance at
\(r=\lambda(L)\) and \(d=2^{\lfloor L/2\rfloor}\), the terminal depth
is \(\Theta_\epsilon(d)\) for every fixed \(0\le\epsilon<1\).
The constants and width threshold depend on \(\epsilon\).
The cap \(L2^L\) concerns permutations of basis strings. It gives
no upper bound of this order for all unitary channels. When
\(r/\lambda(L)\to\infty\), the volume inequality alone does not imply
\(t=\Omega(d)\). The online condition still implies \(t\ge d\)
in the worst case.

\subsection{Continuous local instruments}\label{thh}
For continuously parametrized instruments a support list need not
determine a conditional output. On a fixed list the unnormalized
amplitudes are multilinear functions of the local matrix entries.
Related polynomial bounds for circuits occur in Caro and
Datta~\cite{CD}. For complexity under postselection see Suzuki
et al.~\cite{Suzuki}.

\begin{samepage}\begin{instruments}

Fix \(0\le\epsilon<1\), a polynomial bound on the number of sites
and constant local dimension and arity. Allow arbitrary local
instruments in finite adaptive programs with a fixed source and
readout. For sufficiently large \(L\) and every \(d\ge1\), use the
same two target distributions as in the physical form of Theorem G.
For each distribution, outside a possibly different fraction
\(2^{-\Omega_\epsilon(K)}\) of its indices, every program with
positive success probability and conditional trace error at most
\(\epsilon\) satisfies
\[
                g\log(2+Lg)=\Omega_\epsilon(K).
\]
Here \(g\) is the largest number of operations on a successful
positive-weight path. Constants also depend on the fixed model
parameters. For \(d\le L^A\) with \(A\) fixed, this gives
\(g=\Omega_{\epsilon,A}(dL)\).
\end{instruments}\end{samepage}

\textit{Proof.}
Refine each success branch to Kraus products and purify the fixed
source and readout. One nonzero product scores at least \(a\) on the
target, however rare success is. Pad to \(g\) operations with identities.
There are \(U=2^{O(g\log L)}\) possible support lists. On a fixed list
the unnormalized amplitude array is real multilinear in \(g\) slots
of \(D=O(1)\) real coordinates each. Include the fixed projection from
the graph test.

For that list consider the rows \(v=(P_f^k)_f\) as the local matrices vary. The normalization denominator is a scalar common to all columns. In each numerator term, a slot contributes one coordinate on each side of each squared amplitude. After taking the power, group the choices on each side by histograms of multiplicities from \(0\) to \(k\). Thus all rows lie in a single subspace of dimension at most \(F=(k+1)^{2gD}\), independent of the hidden dimension. Zero arrays give a zero row.

Let \(\lambda_f\) be the diagonal of the orthogonal projection onto
this space. Then \(v_f^2\le\lambda_f\|v\|^2\) and
\(\sum_f\lambda_f\le F\). By~\eqref{moment}, a score of at least
\(a\) forces \(\lambda_f\ge4^k/(2T)\). Summing the diagonals over
all lists bounds the attainable fraction by \(2^{1-k}\) whenever
\(UF\le2^k\).
For \(k=\Theta_\epsilon(K)\), a sufficiently small multiple of
\(k/\log(2+Lk)\) operations fits this budget. Since
\(k=\Omega_\epsilon(L\log L)\), this cutoff exceeds \(\sqrt{k}\)
at large \(L\). It follows that \(g\log(2+Lg)=\Omega_\epsilon(K)\).
For polynomial \(d\), either \(g\ge dL\) already or the logarithm
is \(O_A(\log L)\).\proofend

\appendix
\section{Conditional recovery bounds for delayed feedback}\label{supp}
\label{sec:11}
Theorems A and A.1 assume instantaneous classical control. During a
delay between the measurement of a corrupted differential and the
corresponding correction, the registers may lie outside the ordinary
code. The bounds on the residual radius are conditional on the extraction, response and removal operations specified here.
\paragraph{Measured differential.} For a fixed origin \(o\), let \(M\) denote multiplication by \(o\) from a cochain block to the complex whose dual stores the second register. Use binary trace-dual coordinates. The stored operator includes the diagonal
\[
                 D_M|x,y\rangle=(-1)^{y\cdot Mx}|x,y\rangle.
\]
For bit translations \(v,w\), moving them through \(D_M\) adds phases \(M^t w,Mv\) and a constant sign \((-1)^{w\cdot Mv}\). In adjacent degrees cup multiplication obeys
\[
                   \delta' m_o+m_o\delta=m_{\delta o}.
\]
For a first-block shift \(X a\) by a coboundary, attach the second-block phase \(\ell a\) computed by the right side. Then \(\ell a+M X a\) is a coboundary, a phase stabilizer on the second block. For a second-block shift \(Y b\) use the transpose identity one degree higher, attaching \(r b\), so \(r b+M^tY b\) is a phase stabilizer on the first. Each attachment is on the opposite block from its shift. In particular the checks have positive eigenvalue on the stored code.

On an untwisted translate with bit parts \(x,y\) and phases \(z,t\), the two signs have exponents
\[
 z\cdot X a+(\ell a+M X a)\cdot y,\qquad
 (r b+M^t Y b)\cdot x+t\cdot Y b .
\]
The extra terms vanish on shifts and are a linear map of bounded spread on the residual bit part. Both properties matter. A dense change of representative can otherwise affect the estimate.

\paragraph{One period.} Use the ordinary bit measurements and the bit response first. Account for its additional phase using the spread of \(M,M^t\). The phase report now has an additional error bounded by the spread of the displayed extra map times the remaining bit weight. Apply the phase response. Use the inequality in \hyperref[sec:10]{\S\ref*{sec:10}} with \(b=2\), counting both report differences and direct data changes before and after the second extraction. The result on each term is a scalar times the same encoded operator with another translate in the same true frame. Its two-part size satisfies
\[
                        2r'\le r+2K h .
\]
Here \(h\) covers all direct changes and report differences at this period, excluding the extra term already handled by the first contraction. This calculation does not assume that two nearby reports cause nearby corrections.

At a fixed fine history, compare the physical schedule with the true extraction on the union of the allowed placements, padding unused locations with identities. Differences in local choices caused by the stored report discrepancy can be charged as gate changes and expanded in Paulis, along with actual faults. This requires a bound on changed gates and on propagation through that schedule. For an impossible report the changed checks may fail to commute, precluding simultaneous diagonalization.

\paragraph{Repeated periods and concentration.} Sum over all continuing blocks. At most \(p\) fresh sites per tick over the entire device give at most \(hp\) over \(h\) ticks, including idles. Absorb fixed spread factors in the constants. Let \(d\) bound the contribution from the fixed report discrepancy and set \(H=hp+d\). For a period guard \(r_i+H\le R\), it suffices to enter with \(r_0+(2K+1)H\le R\). Induction proves both admission at every step and
\[
                   2^n r_n+2KH\le r_0+2^n(2KH)
\]
for arbitrary finite \(n\). In particular the discrepancy costs at most \(2Kd\) regardless of the length of the wait.

Suppose a short piece starting at size \(w\) enters the wait at size at most \(A(w+p)\), with \(d\le B(w+p)\). After the controller answers, assume removal gives size at most \(U(r_n+H)\). Put
\[
 J=A+(2K+1)(h+B),\qquad Q=U(J+h+B),\qquad
 P=J+Q+(2K+1)h .
\]
A sufficient common condition is \(P(w+p)\le R\). The removal leaves at most \(Q(w+p)\). Follow it by \(m\) ordinary periods with \(2^m\ge 2Q\) and no standing discrepancy. Then \(2w_{\rm out}\le w+(1+4Kh)p\).

Write \(b_0 s_0p\) for the compiler's incoming cap. With \(b_0s_0\ge1+4Kh\), \(N<\ell(R+1)\), and \(\ell P(b_0s_0+1)\le C\), the single condition \(pC\le N\) propagates that cap through any finite sequence of such pieces. This calculation uses the full installed width. It does not distribute a fixed share of the fault allowance to each block.

A bound on total elapsed time would also require a bounded-incidence
implementation of extraction and removal, a comparison of schedules
and bounds on the classical time for the instruction, repair and masks.

\clearpage
\section{Scope of the formal proofs}\label{verify}

\paragraph{The installed family.}
The theorem \decl{FTQC.Flagship.Unified.installed} quantifies the
width and fault constant before \(L,r\). For each pair the same graph,
encoding, ports, decoder and strategy witness Theorem A and the terminal
upper bounds for every finite depth. The predicate
\decl{Installation.Simulates} includes the fault at the encoded input,
all subsequent fault slots and the exact prefix maps with a finite
reference. Theorem A.1 is the joint assertion in
\decl{FTQC.Joint.PrivateAt.all\_records}. Its memory channel can
depend on the public prefix. The old contents of the reset qubits
are inaccessible.

\paragraph{Online and terminal simulation.}
In \decl{FTQC.Flagship.Converse}, the first-layer bound is
\decl{lower\_all}. Theorems C and D use
\decl{Online.all\_depths}, \decl{Online.identity\_pairs} and
\decl{Online.rare\_short}. The length in Theorem C is attained on
one nonzero history. Theorem E uses \decl{Offline.all\_depths}
and \decl{Offline.rare\_short}. For Theorem F,
\decl{FTQC.Outputs.F\_close} gives the implication from trace
distance to the projector test. In \decl{FTQC.Monograph},
\decl{decoded\_complete} proves completeness after decoding and
\decl{trace\_exponential} gives the bound with error \(1/16\).

\paragraph{Reversible circuits and covering numbers.}
In \decl{FTQC.Lowering}, \decl{numberTable} realizes the XOR permutation
on numbered wires and \decl{optimalFive} includes the matching depth
bound with five borrowed bits. The theorem
\decl{FTQCParallel.Entropy.saturation\_laws} allows arbitrary mixed
centers and uses depths \(d+1\) for states and \(d\) for permutations.
The theorem \decl{FTQC.Outputs.physical\_G} bounds the conditional
weight on long paths for finite local menus. In
\decl{FTQC.Monograph}, \decl{PermutationCoverage} restricts the
test to logical lists whose matrices permute the \(2^L\) computational
basis strings. The theorem \decl{trace\_saturation} proves Corollary
F\(^{\star}\) under this restriction.

\paragraph{Local instruments.}
The theorem \decl{FTQC.Instruments.corollaryH} bounds the maximum
number of operations on a successful path of positive weight.
The theorem \decl{FTQC.Monograph.same\_ensembles} gives common
ensembles for the physical form of Theorem G and Corollary H.
Their exceptional sets may differ.

\paragraph{Additional arguments.}
The adaptive parity example, probability estimates deduced from
the counts in D and E, decreasing-error estimate for rotation words,
comparison with larger interface menus, lookup gate count and
application of the single-target decomposition~\cite{SAD} are
arguments in the paper. Appendix~\ref{supp} is conditional and
does not establish a bound on classical latency.

\paragraph{Verification.}
The proofs use Lean~4.35.0~\cite{lean} and Mathlib~\cite{mathlib}
at commit \href{https://github.com/leanprover-community/mathlib4/commit/56a005855ea17e0b0958f73ec801ae140b0a1679}{\texttt{56a005855ea1}}.
The library contains 110 modules. The library and supplementary
audits cover 5,729 and 11 declarations, respectively. The only axioms
reported are \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The supplement includes the Lean sources,
theorem correspondence, printed statements and verification report.

\subsection*{Author contributions and AI use}
Lucas Huff directed the research. OpenAI models assisted with
mathematical development, proof review, Lean formalization,
computational verification, literature checks and manuscript
preparation. The accompanying verification report specifies the scope
of the machine-checked results.

\clearpage
\phantomsection\label{refs}

\end{document}